%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,array}
\usepackage[hyphens]{url}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,pdfauthor={Santiago Pineda Montoya},bookmarksnumbered=true]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 13, 2026}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\dens}{\operatorname{dens}}
\newcommand{\Logdens}{\operatorname{dens}_{\log}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Mcal}{\mathcal M}
\hypersetup{pdftitle={How small can the digit sum of a multiple be?}}
\title[Digit sums of multiples]{How small can the digit sum\\ of a multiple be?}
\subjclass[2020]{Primary 11A63, 11N37. Secondary 11B05, 11B13, 11L07, 11N25}
\keywords{Minimal Hamming weight, sum of digits, multiplicative order, smooth numbers, sets of multiples, natural density}
\input{diagrams/styles}
\hypersetup{bookmarksdepth=2}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{example}{Example}{Examples}
\begin{document}
\begin{abstract}
For a fixed integer base $b\ge2$, let $M_b(n)$ be the least digit sum
of a positive multiple of $n$. We prove that the proportion of integers
$n\le X$ with $M_b(n)>z$ is at most
$C_b\exp(-c_b\sqrt{z\log(2z)})$ for all $X,z\ge1$.
Thus every positive moment is bounded uniformly in $X$. In base two
this answers the boundedness question of Ionascu, Luca and Merino.
Their odd dyadic means are nonmonotone. For each positive moment,
the ordinary and odd dyadic lower limits equal the logarithmic mean,
which exceeds $3.24078$ for the first moment.

In every fixed base, convergence of any one positive moment is
equivalent to the existence of the natural density of
$\{n:M_b(n)>3\}$. In base two the density exists at every other integer threshold.
Every exact minimum at least six in base two, and at least seven in
any fixed base, occurs with positive natural density.
The proof lifts sums of powers through prescribed multiplicative
cosets and controls common factors of the orders at successive primes.
Under the generalized Riemann hypothesis we obtain an asymptotic
expansion for the binary means. Its leading correction has order
$(\log X)^{-2/3}$ and comes entirely from multiples of weight two.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\tableofcontents
\input{sections/s01}
\input{sections/s02}
\input{sections/s03}
\input{sections/s04}
\input{sections/s05}
\input{sections/s06}
\input{sections/s07}
\input{sections/s08}
\input{sections/s09}

\input{sections/s10}

\input{sections/s11}
\input{sections/s12}

\input{sections/s13}

\input{sections/s14}

\input{sections/s15}
\input{sections/s16}

\end{document}

%% file: diagrams/styles.tex
\newcommand{\mapref}[2]{\hyperref[#2]{\textcolor{linkred}{#1~\ref*{#2}}}}
\newcommand{\maploc}[2]{\hyperref[#2]{\textcolor{linkred}{#1}}}
\tikzset{
  block/.style={rectangle,draw=black!78,rounded corners=1.1pt,line width=.53pt,
    align=center,text=black,fill=white,inner xsep=3pt,inner ysep=4pt,
    text width=4.27cm,minimum height=1.23cm,outer sep=1pt,
    font=\footnotesize},
  goal/.style={block,fill=black!9,draw=black!83,line width=.88pt},
  finite/.style={block,fill=black!2,draw=black!80,dash pattern=on 3pt off 1.45pt,line width=.77pt},
  proofedge/.style={-{Stealth[length=2mm,width=1.65mm]},draw=black!84,line width=.56pt,
   line cap=round,line join=round,rounded corners=2.2pt},
  topic/.style={font=\scshape\footnotesize,text=black,align=center}
}
\newcommand{\maphead}[1]{{\bfseries\fontsize{8.8}{10.4}\selectfont #1}}
\newcommand{\proofheading}[1]{\par\smallskip\noindent{\bfseries #1.}\enspace}
\makeatletter
\newcommand{\startmap}{\begin{figure}[htbp]\centering
  \def\@captype{figure}\begin{tikzpicture}[x=5cm,y=-2.04cm]}
\newcommand{\finishmap}[2]{\end{tikzpicture}\caption{#1}\label{#2}\end{figure}}
\makeatother

%% file: sections/s01.tex
\section{Introduction}\label{sec:intro}
The binary expansion of $13$ has three ones. Its multiple
$65=(1000001)_2$ has only two, and no positive multiple of $13$
has just one. How many ones do we need if the integer to be
multiplied is chosen at random?

The first difficulty already appears with two prime factors. Both
$3$ and $5$ divide a number of the form $1+2^a$. For $3$ the exponent
must be odd, whereas for $5$ it must be $2$ modulo $4$. Thus the
two representations cannot be combined. In fact a multiple of
$15=2^4-1$ needs at least four ones. As more primes enter the
modulus, how often do such incompatibilities force the minimum
to increase?

\subsection{The averaging problem and its origins}
Let $\N=\{1,2,\ldots\}$ and fix an integer base $b\ge2$.
For $u\in\N$ let $s_b(u)$ be the sum of its base-$b$ digits. Write
\[
 M_b(n)=\min_{a\in\N}s_b(an),\qquad M(n)=M_2(n).
\]
In base two this is the least Hamming weight of a positive multiple.
In every base, $d\mid n$ implies $M_b(d)\le M_b(n)$, since a
multiple of $n$ is also a multiple of $d$. A large minimum at a
single divisor can therefore affect a positive proportion of all
integers.

Stolarsky \cite{Stolarsky} studied integers for which multiplication
cannot decrease the digit sum. The geometric sums considered by
Schinzel \cite{Schinzel} provide an infinite family. In particular,
$M(2^j-1)=j$ for $j\ge2$ (see \cref{lem:binarymersenne}). At the other
extreme $M(2^j)=1$. Clokie, Lidbetter, Molina Lovett, Shallit and
Witzman \cite{Clokie} gave algorithms for finding the minimum at a
specified integer. Here we study the contribution of each possible
minimum to averages over growing intervals.

There is a related question on primes. Ska\l ba
\cite[Conjecture~1]{Skalba} asked whether almost every prime divides
some $1+2^a+2^c$. For odd primes this is equivalent to asking for
$M(p)\le3$ (see \cref{sec:lift}). Elsholtz
\cite[Theorem~3.1 and Corollary~3.2]{Elsholtz} proved that
$M(p)\le7$ for almost all primes. The example of $15$ explains why
even a sharp theorem for primes would leave a compatibility problem
over the integers.

For real $X\ge1$, let $\Prob_X$ denote the uniform probability on
$\{1,\ldots,\lfloor X\rfloor\}$ and let $\E_X$ be its expectation.
For $r>0$ and integer $j\ge2$ define
\[
 A_r(X)=\E_X M(n)^r,\qquad
 O_r(j)=\frac1{2^{j-2}}\!
 \sum_{\substack{2^{j-1}\le n<2^j\\2\nmid n}}M(n)^r .
\]
The second mean gives each odd integer with exactly $j$ binary
digits the same weight. Since $M(2n)=M(n)$, these are precisely the
new values needed in passing from one full dyadic block to the next.
We discuss the normalization in \cref{sec:finite}.

Ionascu, Luca and Merino \cite[Theorem~1.2]{ILM} proved
$A_1(X)\ll(\log\log X)^3$ as $X\to\infty$. Their
Conjecture~4.1 asks whether the odd means are bounded and monotone
and whether they tend to the same limit as the ordinary means.
We separate these questions. The boundedness problem concerns
rare large values. Once they have been controlled, ordinary
convergence turns out to depend on a single small value of the
weight.

\subsection{A uniform bound for large minima}
All unmarked logarithms are natural. Implied constants may depend
on parameters displayed as subscripts. Our first result applies to
each fixed base, including composite bases.

\begin{theorem}[Uniform tail bound]\label{thm:tail}
For each integer $b\ge2$ there are constants $c_b,C_b>0$ such that
\begin{equation}\label{eq:tail}
 \Prob_X\{M_b(n)>z\}\le C_b\exp\bigl(-c_b\sqrt{z\log(2z)}\bigr)
 \qquad (X\ge1,\ z\ge1).
\end{equation}
In particular, for some $\lambda_b>0$,
\[
 \sup_{X\ge1}\E_X\exp\!\left(\lambda_b
            \sqrt{M_b(n)\log(2M_b(n))}\right)<\infty.
\]
Every fixed positive moment is uniformly bounded. In base two these bounds
also hold on the odd dyadic blocks.
\end{theorem}

The estimate replaces the growing upper bound for the binary mean
by a constant. Its uniformity in $X$ is important even for the
first moment. With $\ind_S$ denoting the indicator of $S$, a fixed cutoff $K$ discards a contribution
$\E_X[M_b(n)^r\ind_{\{M_b(n)>K\}}]$ that tends to zero as
$K\to\infty$, uniformly over the averaging interval. We can thus study finitely
many divisibility events before letting the cutoff grow. This is
the step that allows one argument for densities to handle every
real $r>0$.

\subsection{A common lower limit}
For $E\subseteq\N$ write $\dens E$ and $\Logdens E$ for the limits,
when they exist, of
\[
 \Prob_X(E)\qquad\text{and}\qquad
 \frac1{\log X}\sum_{\substack{n\le X\\n\in E}}\frac1n ,
 \quad X\longrightarrow\infty,
\]
respectively. In base two put $E_k=\{n\in\N:M(n)>k\}$ for integers
$k\ge0$. Each $E_k$ is closed under taking multiples. The theorem of
Davenport and Erd\H os \cite{DE,DE2} associates a logarithmic density
with each such set. To pass to sums of their indicators, we shall
need finite approximations that give lower bounds for all the
terms at once.

\begin{theorem}[Unconditional averages]\label{thm:log}
The logarithmic densities $d_k=\Logdens E_k$ exist, with $d_0=d_1=d_2=1$.
For each real $r>0$ the finite constant
\begin{equation}\label{eq:law}
 L_r=\sum_{k\ge0}\bigl((k+1)^r-k^r\bigr)d_k
\end{equation}
satisfies
\begin{align}
 \lim_{X\to\infty}\frac1{\log X}\sum_{n\le X}\frac{M(n)^r}n
 &=\liminf_{X\to\infty} A_r(X)
 =\liminf_{j\to\infty}O_r(j)=L_r,\label{eq:liminf}\\
 \lim_{J\to\infty}\frac1J\sum_{j=2}^J|O_r(j)-L_r|&=0.\label{eq:blocks}
\end{align}
In particular $O_r(j)$ converges to $L_r$ in density in the index $j$.
For the first moment,
\[
 L_1\ge\frac{375799879007029326712000}{115959609298023970413123}
 >3.24078.
\]
The sequence $O_1(j)$ is not monotone.
\end{theorem}

The number $L_r$ is the only possible limit for either sequence
of means. Equation~\eqref{eq:blocks} goes further for the odd
blocks. Even their absolute deviations have vanishing average, so
cancellation between high and low blocks plays no role. Individual
exceptional blocks might still occur at arbitrarily large indices.
For $r=1$ the lower bound excludes the full-block limit $\pi$
suggested by the data in \cite[p.~218]{ILM}. Three consecutive blocks already refute
monotonicity of the whole sequence. They leave eventual
monotonicity undecided.

\subsection{Which density is missing?}
The logarithmic densities record how often a threshold is crossed on
a logarithmic scale. Ordinary convergence requires control near the
upper endpoint of the interval. We obtain that control by removing
one prime divisor and then restoring it without changing the answer
to a prescribed congruence. Write $\pi(x)$ for the number of primes
up to $x$. For a prime $p\nmid b$, let $\ord_p(b)$ be the least
positive integer $u$ with $b^u\equiv1\pmod p$.

\begin{theorem}[Natural limits]\label{thm:nat}
For every $k\ge4$ the set $E_k$ has natural density $d_k$.
For every $r>0$ the ordinary and the odd dyadic means of
$\max(M,4)^r$ have the same limit. Existence of the ordinary limit of
$A_r$ for any one $r>0$ is equivalent to the existence of the natural
density of $E_3$. Under this latter condition,
\[
 A_r(X)\longrightarrow L_r,\qquad O_r(j)\longrightarrow L_r
 \quad\text{for every }r>0.
\]
A sufficient condition is that for some fixed $0<\eta<1/4$
\begin{equation}\label{eq:orders}
 \liminf_{x\to\infty}
 \frac{\#\{2<p\le x:\ p\text{ prime},\ \ord_p(2)>p^{3/4+\eta}\}}{\pi(x)}
 >0.
\end{equation}
\end{theorem}

The distinction between weights three and four is now precise.
After we replace every value below four by four, the distribution
has an ordinary limit. Returning to $M$ requires separating the
mass at three from the mass at four, since weights one and two
have density zero. The coefficient of this separation in the
$r$th moment is $4^r-3^r$, which never vanishes for $r>0$.
Consequently convergence of the mean, of the second moment and
of any fractional moment are equivalent questions.
Condition~\eqref{eq:orders} is a sufficient condition on primes for
this conclusion about integers. It asks for a positive proportion
of primes with large order, allowing a positive proportion of
exceptions.

\subsection{The size and sign of the error}
To measure the approach to the limit, consider the stronger
estimate, for some fixed $0<\eta<1/4$,
\begin{equation}\label{eq:quant}
 \#\{2<p\le x:\ p\text{ prime},\ \ord_p(2)\le p^{3/4+\eta}\}
 \ll_\eta \frac{x\log\log x}{(\log x)^2}\qquad(x\ge 3).
\end{equation}
The generalized Riemann hypothesis (GRH) for Dedekind zeta
functions gives \eqref{eq:quant} by Kurlberg and Pomerance
\cite[Theorem~23]{KP}. We give the deduction in \cref{sec:external}.

A multiple of binary weight two has the form $2^a(1+2^m)$
with $a\ge0$ and $m\ge1$. Let $G(x)$ count distinct integers
$1<d\le x$ dividing some $1+2^m$. Define
\[
 \beta_1=\frac23,\qquad \beta_2=\frac{17}{24},\qquad
 \beta_i=1-\frac1{3\cdot2^i}\quad(i\ge3).
\]
We normalize the positive constants $\mathfrak c_i$ by Moree's expansion
\cite[Theorem~5, p.~210, (16)]{Moree},
\[
 \frac{G(x)}x=\sum_{i=1}^s \mathfrak c_i(\log x)^{-\beta_i}
 +O_s\bigl((\log x)^{-\beta_{s+1}}\bigr)
 \quad(s\ge1\text{ fixed}).
\]
\begin{theorem}[Quantitative limits]\label{thm:rate}
If \eqref{eq:quant} holds for some $\eta\in(0,1/4)$, then for each $r>0$
and every fixed integer $s\ge1$,
\begin{equation}\label{eq:rate}
 L_r-A_r(X)
 =2(3^r-2^r)\sum_{i=1}^s\frac{\mathfrak c_i}{(\log X)^{\beta_i}}
 +O_{r,s,\eta}\bigl((\log X)^{-\beta_{s+1}}\bigr).
\end{equation}
The same expansion holds for $L_r-O_r(j)$ with $X=2^j$.
In particular both types of averages are eventually below their limits.
For every integer $k\ge3$ the set $\{n:M(n)=k\}$ has positive natural
density. 
\end{theorem}

A set of density zero thus determines the leading error. At
finite $X$, each weight two contributes $2^r$ in place of the
$3^r$ it would contribute if all values below three were raised
to three. Allowing powers of two in the modulus doubles the
leading coefficient in the count of the odd parts. The comparison
for weights at least three is accurate enough to preserve every
fixed term in Moree's expansion. In particular the positive sign
of $2(3^r-2^r)\mathfrak c_1$ gives the direction of approach, without implying
a sign for the difference of successive means.

\subsection{Method of proof}
Two operations on a modulus organize the argument. The first
adjoins its prime factors in increasing order. The second removes
one carefully chosen prime and keeps all the others.
In the diagrams the arrows run from an ingredient to a result
using it. Shading marks conclusions, dashed boxes mark external
inputs or hypotheses, and numbered labels link to the relevant
passages.

\proofheading{Extending a representation}
Ionascu, Luca and Merino \cite[Lemma~2.2]{ILM} give a maximum
formula when two coprime odd moduli have coprime orders. In our
setting the two orders can have a substantial common part.
Suppose a sum of powers of $b$ vanishes modulo $m>1$, where
$\gcd(b,m)=1$, and take a new prime $p\nmid bm$. If $u$ is the
order of $b$ modulo $m$, then replacing an exponent $e$ by
$e+tu$ preserves the first congruence. Modulo $p$ the term
ranges over the coset $b^e\langle b^u\rangle$. The number of
choices for each summand is
\[
 \frac{\ord_p(b)}{\gcd(\ord_p(b),u)}.
\]
The cosets can be different. The iteration therefore needs estimates uniform in the coset
of each summand.

In \cref{sec:lift} we treat arbitrary prescribed cosets.
In \cref{sec:blocks} we bound the probability that the denominator
above is large at any stage of the construction. A block of primes
$e^t<p\le e^{2t}$ contributes an exceptional probability exponentially
small in $t$. The price of increasing $t$ is that the part of $n$
supported on smaller primes may need more digits. Balancing the
two costs in \cref{sec:tail} gives the exponent in \eqref{eq:tail}.
\input{diagrams/method}

\proofheading{Removing a prime}
Each finite union of progressions of multiples has an ordinary
density. In \cref{sec:log} we control the remainder of $E_k$
in harmonic weight. To count the omitted integers up to $X$, we
write them as $pv$ with $p$ a suitable prime divisor. If the
lifting argument works at length $k$, then $v$ still belongs to
the remainder. For each $v$ the number of choices for $p$ is
bounded by a constant times $X/(v\log X)$ in the chosen range.
The factor $1/v$ converts the harmonic estimate into the counting
estimate needed in \cref{sec:delete}.

At length four the required exponent for the order is just above
$2/3$. The exponent $0.677$ available from Baker and Harman
\cite[(7.1)]{BH} via \cite[Lemmas~19--20]{KP} suffices. At length
three the threshold becomes $3/4$. This is the origin of the
extra hypothesis in \eqref{eq:orders}. We compare possible sources
of this hypothesis in \cref{sec:external}.

\proofheading{Comparing the errors}
In \cref{sec:rate} we compare the small prime factors of the
modulus with independent prime valuations. To recover the full
minimum, we need to know which lengths survive the addition of
the larger prime factors. \Cref{fig:rates} separates the
conditional comparison at length three from two unconditional
consequences of this method.
\input{diagrams/rates}

First, every exact binary weight at least six has positive natural
density. In \cref{sec:six} we obtain a logarithmic saving after
raising all smaller values to six. Raising them to seven permits
any fixed power saving in the logarithm. Second, even at length
three we can replace a prime by another one that preserves the
relevant exponent congruences. For fixed $r,\epsilon>0$, at most
$T^{o(1)}$ integers $m\in[T,2T]$ admit even one index
$e^m\le j<e^{m+1}$ with $|O_r(j)-L_r|>\epsilon$
(\cref{cor:scales}). This localizes the possible failures of
convergence to a sparse set of scales.

\proofheading{Changing the base}
In base two one may split a power into two equal smaller powers
after shifting exponents if necessary. In base $b$ the analogous
operation increases the number of terms by $b-1$. This is why
\cref{sec:everybase} treats the existence of a sum with exactly
$j$ terms separately from the inequality $M_b\le j$. A three-term
sum can be split to give $b+2$ terms or doubled to give six.
The resulting cutoff is $\min(b+2,6)$. In particular each exact
minimum at least seven has positive natural density in every
fixed base.

\Cref{sec:weakorder} identifies a necessary concentration of
prime divisors of the index if ordinary convergence fails.
For a fixed base a zero-free half-plane $\Re s>177/200$ for the
Dedekind zeta functions at all sufficiently large prime Kummer
levels suffices for convergence. Finally, \cref{sec:joint} assumes
the extended Riemann hypothesis for the indicated fields and treats
all soluble lengths from three onwards in several bases at once.
The joint law uses the same prime valuations in every coordinate.
For individual bases $b\le B$ the sharp uniform range is
$\log(2+\log B)=o(\log X)$.

\Cref{tab:notation} collects the quantities used in more than one
part of the argument. The two smooth products in the last two rows
are coupled by using the same valuation at each prime.

\begin{table}[htbp]
\caption{From integer averages to independent valuations.}\label{tab:notation}
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}l p{91mm} r@{}}
\toprule
Symbol & Meaning & Section\\
\midrule
$M_b(n),M(n)$ & Minimum digit sum in base $b$ and its binary case & \ref{sec:intro}\\
$A_r(X),O_r(j)$ & Ordinary and odd dyadic means of $M^r$ & \ref{sec:intro}\\
$E_k,d_k$ & Binary tail $\{M>k\}$ and its logarithmic density & \ref{sec:intro}\\
$L_r$ & Limiting logarithmic mean of $M^r$ & \ref{sec:intro}\\
$n^{(b)},u_m$ & Part of $n$ coprime to $b$ and order of $b$ modulo $m$ & \ref{sec:lift}\\
$V_y(n)$ & Product of the prime powers in $n^{(b)}$ at primes $p\le y$ & \ref{sec:blocks}\\
$W_Y$ & Random product using all primes $p\le Y$ & \ref{sec:log}\\
$U_Y$ & Odd part of $W_Y$ & \ref{sec:log}\\
\bottomrule
\end{tabular}
\end{table}

%% file: diagrams/method.tex
\startmap
\node[block] (a) at (0,0) {\maphead{\mapref{Lemma}{lem:lift}}\\[2pt]Prescribed cosets};
\node[block] (b) at (1,0) {\maphead{\mapref{Lemma}{lem:gcd}}\\[2pt]Common divisors of orders};
\node[block] (c) at (2,0) {\maphead{\mapref{Lemma}{lem:multiple}}\\[2pt]Finite sets of multiples};
\node[block] (d) at (0,1) {\maphead{\mapref{Prop.}{prop:smooth}}\\[2pt]Adjoining large primes};
\node[block] (e) at (1,1) {\maphead{\mapref{Prop.}{prop:remove}}\\[2pt]Deleting one prime};
\node[block] (f) at (2,1) {\maphead{\mapref{Lemma}{lem:infinite}}\\[2pt]Independent valuations};
\node[goal] (g) at (0,2) {\maphead{\mapref{Theorem}{thm:tail}}\\[2pt]Uniform tail};
\node[goal] (h) at (1,2) {\maphead{\mapref{Theorem}{thm:nat}}\\[2pt]Natural limits};
\node[goal] (i) at (2,2) {\maphead{\mapref{Theorem}{thm:log}}\\[2pt]Logarithmic limits};
\draw[proofedge] (a) -- (d);
\draw[proofedge] (b) -- (e);
\draw[proofedge] (c) -- (f);
\draw[proofedge] (d) -- (g);
\draw[proofedge] (e) -- (h);
\draw[proofedge] (f) -- (i);
\draw[proofedge] (g) -- (h);
\draw[proofedge] (i) -- (h);
\draw[proofedge] ([xshift=-11mm]b.south) -- ++(0,.14) -| ([xshift=11mm]d.north);
\draw[proofedge] ([xshift=-11mm]c.south) -- ++(0,.14) -| ([xshift=11mm]e.north);
\draw[proofedge] (g.south) -- ++(0,.15) -| (i.south);
\finishmap{The two uses of divisibility. Deletion needs a supply of primes with large order. For binary lengths at least four the supply is unconditional.}{fig:method}

%% file: diagrams/rates.tex
\startmap
\node[finite] (a) at (0,0) {\maphead{\mapref{Order bound}{eq:quant}}\\[2pt]Few small orders};
\node[block] (b) at (1,0) {\maphead{\mapref{Lemma}{lem:terreplace}}\\[2pt]Projected relations};
\node[block] (c) at (2,0) {\maphead{\mapref{Lemma}{lem:sixcosets}}\\[2pt]Six prescribed cosets};
\node[block] (d) at (0,1) {\maphead{\mapref{Lemma}{lem:three}}\\[2pt]Minimum raised to three};
\node[goal] (e) at (1,1) {\maphead{\mapref{Theorem}{thm:ternary}}\\[2pt]Comparison at three};
\node[block] (f) at (2,1) {\maphead{\mapref{Lemma}{lem:sixsteps}}\\[2pt]Successive extensions};
\node[goal] (g) at (0,2) {\maphead{\mapref{Theorem}{thm:rate}}\\[2pt]Expansion of the means};
\node[goal] (h) at (1,2) {\maphead{\mapref{Corollary}{cor:scales}}\\[2pt]Exceptional scales};
\node[goal] (i) at (2,2) {\maphead{\mapref{Theorem}{thm:six}}\\[2pt]Six and seven terms};
\draw[proofedge] (a) -- (d);
\draw[proofedge] (b) -- (e);
\draw[proofedge] (c) -- (f);
\draw[proofedge] (d) -- (g);
\draw[proofedge] (e) -- (h);
\draw[proofedge] (f) -- (i);

\finishmap{Three uses of the finite valuation comparison in \mapref{Lemma}{lem:approx}. The expansion on the left also uses \mapref{Lemma}{lem:low} for weights one and two. The middle and right columns are unconditional.}{fig:rates}

%% file: sections/s02.tex
\section{Representations in prescribed cosets}\label{sec:lift}

Suppose a sum of powers of $b$ vanishes modulo an integer $m$
coprime to $b$. To impose a second congruence modulo a prime
$p\nmid bm$, we may change the exponents
by multiples of the order of $b$ modulo $m$. Each summand then
runs through a prescribed multiplicative coset modulo $p$. We first
identify the lengths of sums to which this operation applies and
then give two criteria for solving the resulting additive problem.

\subsection{Elementary reductions}
In sums and products $p$ and $q$ denote primes unless otherwise
specified. We write $(m,b)$ for $\gcd(m,b)$ and $\ind_A$ for
the indicator of a set or event $A$.

Write~$v_p(n)$ for the largest integer $e\ge0$ with
$p^e\mid n$, and $p^e\parallel n$ for $v_p(n)=e$. The largest
divisor of $n$ coprime to $b$ is
\[
 n^{(b)}=\prod_{\substack{p^e\parallel n\\ e\ge1,\ p\nmid b}}p^e,
\]
where an empty product is $1$. Divisibility gives
$M_b(n^{(b)})\le M_b(n)$. Conversely, choose a positive multiple
$w$ of $n^{(b)}$ with $s_b(w)=M_b(n^{(b)})$. Every prime
dividing $n/n^{(b)}$ divides $b$. Thus for
$A=\max_{p\mid b}v_p(n)$ we have $n/n^{(b)}\mid b^A$, whence
\[
 n\mid b^Aw,\qquad
 M_b(n)\le s_b(b^Aw)=s_b(w)=M_b(n^{(b)}).
\]
The equality of digit sums follows by appending $A$ zeros.

Call a length $k\ge1$ \emph{soluble modulo $m$} in base $b$ if
there are integers $e_1,\ldots,e_k\ge0$, repetitions allowed, with
\[
 \sum_{i=1}^k b^{e_i}\equiv0\pmod m .
\]
To pass from this expression to a digit expansion, replace any $b$
copies of $b^e$ by one copy of $b^{e+1}$. Each replacement preserves
the positive integer represented and decreases the number of terms
by $b-1$. The procedure terminates with at most $b-1$ copies of
each power. Their multiplicities are the base-$b$ digits, so the
resulting digit sum is at most $k$. Conversely, if
$w=\sum_{e=0}^L a_e b^e$ is a positive multiple of $m$ in base $b$,
using $a_e$ copies of $b^e$ gives a soluble length $\sum_e a_e$.
It follows that
\[
 M_b(m)=\min\{k\ge1:k\text{ is soluble modulo }m\}.
\]

For $(m,b)=1$ denote by $u_m=\ord_m(b)$ the least positive integer
$u$ such that $b^u\equiv1\pmod m$, with $u_1=1$. If length $j$ is
soluble, so is $j+\ell(b-1)$ for every integer $\ell\ge0$. Indeed,
select one term $b^e$ and put $E=e$ if $e>0$, $E=u_m$ if $e=0$.
Then
\[
 b^e\equiv b^E=\underbrace{b^{E-1}+\cdots+b^{E-1}}_{b\ \mathrm{terms}}
 \pmod m .
\]
Repeating this step $\ell$ times proves the claim. In particular,
for odd $m$ every length at least $M(m)$ is soluble in base two.
To relate this to the prime problem in \cref{sec:intro}, take
$m=p$ odd prime. A sum of three powers divisible by $p$ can be
divided modulo $p$ by the power with smallest exponent. The resulting
relation has the form $1+2^a+2^c\equiv0\pmod p$, with $a,c\ge0$.
Conversely this relation exhibits a multiple of weight at most three.
Thus the prime question concerns exactly the threshold $M(p)\le3$,
even when two of the exponents coincide.

Let $\F_p$ be the field of residues modulo $p$ and $\F_p^\times$
its multiplicative group. For a subgroup $H\subseteq\F_p^\times$,
$cH=\{cv:v\in H\}$ is a coset for $c\ne0$. A sum of such sets
consists of all sums obtained by choosing one element of each set.

\begin{lemma}[Lifting a representation]\label[lemma]{lem:lift}
Let $p\nmid bm$ be prime and $(m,b)=1$. Set
\[
 H=\langle b^{u_m}\rangle\subseteq\F_p^\times,\qquad
 h=|H|=\frac{\ord_p(b)}{\gcd(\ord_p(b),u_m)}.
\]
If $k$ is soluble modulo $m$ and
\begin{equation}\label{eq:cosets}
 0\in c_1H+\cdots+c_kH
\end{equation}
for all $c_1,\ldots,c_k\in\F_p^\times$, then $k$ is soluble
modulo $mp$. If \eqref{eq:cosets} holds for all these choices at
every length $k\ge K$, where $K\ge1$ is an integer, then
\[
 M_b(mp)\le\max\{M_b(m),K+b-2\}.
\]
In base two this gives $M(mp)\le\max\{M(m),K\}$.
\end{lemma}
\begin{proof}
Write $r=\ord_p(b)$ and $g=\gcd(r,u_m)$. For a positive integer $d$,
\[
 (b^{u_m})^d\equiv1\pmod p
 \ \Longleftrightarrow\ r\mid d u_m
 \ \Longleftrightarrow\ r/g\mid d,
\]
since $r/g$ and $u_m/g$ are coprime. The least such $d$ is
$r/g$, proving the formula for $h$.

Take exponents $e_i$ witnessing solubility and let $c_i$ be the
residue of $b^{e_i}$ modulo $p$. These residues are nonzero. By
\eqref{eq:cosets} there exist $v_i\in H$ with $\sum_i c_iv_i=0$.
For each $i$ choose $0\le t_i<h$ with $v_i=(b^{u_m})^{t_i}$ in
$\F_p$. The positive integer $w=\sum_{i=1}^k b^{e_i+t_i u_m}$ satisfies
\[
 w\equiv\sum_{i=1}^k b^{e_i}\equiv0\pmod m,\qquad
 w\equiv\sum_{i=1}^k c_iv_i\equiv0\pmod p .
\]
Since $(m,p)=1$, we have $mp\mid w$, with exactly $k$ terms in
the expression for $w$.

For the bound on the minimum put $j=M_b(m)$. If $j\ge K$, take
$k=j$. If $j<K$, put
\[
 \ell=\left\lceil\frac{K-j}{b-1}\right\rceil,\qquad
 k=j+\ell(b-1).
\]
Then $K\le k<K+b-1$, so $k\le K+b-2$. The splitting procedure
makes this $k$ soluble modulo $m$. In both cases the first assertion
gives $M_b(mp)\le k$, as required.
\end{proof}

\subsection{Two sizes of subgroup}
A bound for long sums suffices to control the upper tail of $M_b$.
The later density arguments require the same conclusion at a
specified short length. For both purposes we count solutions using
the additive character $e_p(v)=\exp(2\pi i v/p)$, evaluated on
any integer representative of $v\in\F_p$.

\begin{lemma}\label[lemma]{lem:fourier}
Let $H\subseteq\F_p^\times$ be a subgroup of size $h$. The following
criteria hold for arbitrary cosets of $H$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are absolute integers $p_0,K_0$, with $K_0\ge4$, such that
if $p\ge p_0$ and $h\ge p^{2/5}$, then \eqref{eq:cosets} holds for
all $k\ge K_0$.
\item For $k\ge3$, if $h>p^{k/(2k-2)}$, then \eqref{eq:cosets} holds
for that $k$ and every larger length.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $c_1,\ldots,c_k\in\F_p^\times$ and set
$S_i(t)=\sum_{v\in c_iH}e_p(tv)$. The average
$p^{-1}\sum_{t\in\F_p} e_p(tw)$ is $1$ if $w=0$. For $w\ne0$
it is zero by summing the geometric progression with ratio
$e_p(w)\ne1$. Thus the number $N$ of solutions is
\begin{align*}
 N
 &=\sum_{v_1\in c_1H}\cdots\sum_{v_k\in c_kH}
   \frac1p\sum_{t\in\F_p}e_p\bigl(t(v_1+\cdots+v_k)\bigr)\\
 &=\frac{h^k}{p}+\frac1p
   \sum_{t\in\F_p^\times}\prod_{i=1}^k S_i(t),
\end{align*}
where the first term comes from $S_i(0)=h$.

For (i), apply Bourgain and Konyagin \cite[Theorem~2.1]{BK}
with fixed exponent $1/3$, permissible because $h\ge p^{2/5}>p^{1/3}$.
Since $tc_i\ne0$ for $t\ne0$, their estimate gives absolute
$\gamma>0$ and $p_0$ such that
\[
 |S_i(t)|=\left|\sum_{v\in H}e_p(tc_iv)\right|
 \le h p^{-\gamma}\qquad(p\ge p_0,\ t\ne0).
\]
Here a constant factor can be absorbed by decreasing $\gamma$ and
increasing $p_0$. Choose $K_0\ge4$ with $\gamma K_0>1$. For $k\ge K_0$,
\[
 \left|N-\frac{h^k}{p}\right|
 \le\frac{p-1}{p}h^kp^{-\gamma k}<\frac{h^k}{p}.
\]
Hence $N>0$ uniformly in the chosen cosets.

For (ii), put $D=(p-1)/h$ and choose a generator $g$ of the cyclic
group $\F_p^\times$. Then $H=\langle g^D\rangle$. The multiplicative
characters $\chi_j(g^a)=\exp(2\pi i ja/D)$, $0\le j<D$, satisfy
\[
 \ind_{c_iH}(v)=\frac1D\sum_{j=0}^{D-1}\chi_j(vc_i^{-1})
 \qquad(v\in\F_p^\times).
\]
Indeed, if $vc_i^{-1}=g^a$, the average is $1$ when $D\mid a$
and $0$ otherwise. With
$G_t(\chi)=\sum_{v\in\F_p^\times}\chi(v)e_p(tv)$, it follows that
\[
 S_i(t)=\frac1D\sum_{j=0}^{D-1}\chi_j(c_i^{-1})G_t(\chi_j).
\]
Fix $t\ne0$. For the principal character $\chi_0$ we get
$G_t(\chi_0)=-1$ by omitting $v=0$ from the complete sum.
For $\chi=\chi_j$ with $j\ne0$, the sum of $\chi$ over
$\F_p^\times$ vanishes, since multiplication by $g$ multiplies
this sum by $\chi(g)\ne1$. Substituting $u=wv$ gives
\begin{align*}
 |G_t(\chi)|^2
 &=\sum_{u,v\in\F_p^\times}
     \chi(u)\overline{\chi(v)}e_p(t(u-v))\\
 &=\sum_{w\in\F_p^\times}\chi(w)
     \sum_{v\in\F_p^\times}e_p(tv(w-1))\\
 &=(p-1)-\sum_{w\in\F_p^\times\setminus\{1\}}\chi(w)=p.
\end{align*}
The inner sum is $p-1$ for $w=1$ and $-1$ otherwise.
Consequently $|S_i(t)|\le (1+(D-1)\sqrt p)/D\le\sqrt p$.

For two of the factors we use the exact second moment. The same
additive orthogonality identity gives
\[
 \sum_{t\in\F_p}|S_i(t)|^2
 =\sum_{u,v\in c_iH}\sum_{t\in\F_p}e_p(t(u-v))
 =p\,\#\{(u,v)\in(c_iH)^2:u=v\}=ph.
\]
Bounding the remaining $k-2$ factors pointwise and applying
Cauchy--Schwarz yields
\begin{align*}
 \left|N-\frac{h^k}{p}\right|
 &\le\frac{p^{(k-2)/2}}{p}
       \sum_{t\ne0}|S_1(t)S_2(t)|\\
 &\le\frac{p^{(k-2)/2}}{p}
    \left(\sum_t|S_1(t)|^2\right)^{1/2}
    \left(\sum_t|S_2(t)|^2\right)^{1/2}
 =h p^{(k-2)/2}.
\end{align*}
This last bound is less than $h^k/p$ exactly when
$h^{k-1}>p^{k/2}$, as in (ii). Since
$k/(2k-2)=1/2+1/(2k-2)$ decreases with $k$, the same argument
works for every larger length.
\end{proof}

In particular, four terms require only $h>p^{2/3}$ by this
criterion, whereas three terms call for $h>p^{3/4}$. Applying
either criterion to a prime divisor of $n$ requires a lower bound
on the order that remains after fixing the congruence at the
previous divisors. We now estimate that loss.

%% file: sections/s03.tex
\section{Small common factors of orders}\label{sec:blocks}

When we adjoin $p$ to $m$, the factor lost from $\ord_p(b)$ in
\cref{lem:lift} is $\gcd(\ord_p(b),u_m)$. In the iteration, $m$
depends on the other prime divisors of the sampled integer $n$.
We therefore bound the loss simultaneously for all $m$ dividing
a suitable part of $n/p$.

Write $P^+(v)$ and $P^-(v)$ for the largest and smallest prime
factors of $v$, with $P^+(1)=1$ and $P^-(1)=+\infty$. We call $v$
$y$-smooth if $P^+(v)\le y$. Put
\[
 V_y(n)=\prod_{\substack{p^e\parallel n\\e\ge1,\ p\le y,\ p\nmid b}}p^e
 \qquad(y\ge1).
\]
Thus $V_y(n)$ is the largest $y$-smooth divisor of $n^{(b)}$ and
includes full prime powers. Write $\varphi(v)$ for Euler's totient,
the number of integers in $[1,v]$ coprime to $v$, so $\varphi(1)=1$.

We work with any probability law $\Prob$ on $\N$ satisfying
\begin{equation}\label{eq:dom}
 \Prob(d\mid n)\le 1/d\qquad(d\in\N).
\end{equation}
For the uniform law $\Prob_X$, the left side is
$\lfloor\lfloor X\rfloor/d\rfloor/\lfloor X\rfloor\le1/d$.
This formulation will also allow us to use the same estimates for
finite products of random prime powers. All bounds below are uniform
over the laws satisfying \eqref{eq:dom}. Subscripts on $O$ or
$\ll$ indicate the permitted dependence of the implied constant.

Two sums over smooth numbers will enter the estimate. For the
first, an exponent close to $-1$ allows primes as large as $e^{Ct}$.
For the second, restricting the primes to $t^2$ lets us change the
exponent by a fixed amount.

\begin{lemma}[Two elementary products]\label[lemma]{lem:products}
Fix $C\ge2$ and $D>0$. For $t$ large in terms of $C,D$,
\begin{align}
 \sum_{P^+(v)\le e^{Ct}}v^{-1+D/t}&\ll_{C,D}t,\label{eq:prod1}\\
 \log\!\left(\sum_{P^+(v)\le t^2}v^{-3/4}\right)&\ll \sqrt t .\label{eq:prod2}
\end{align}
\end{lemma}
\begin{proof}
For $Y\ge2$ and $0\le\sigma\le1/4$, unique factorization gives
\[
 \sum_{P^+(v)\le Y}v^{-1+\sigma}
 =\prod_{q\le Y}\sum_{j=0}^{\infty}q^{-j(1-\sigma)}
 =\prod_{q\le Y}(1-q^{-1+\sigma})^{-1}.
\]
In the logarithm of the product, the terms of degree $j\ge2$
contribute at most
\[
 \sum_{q\le Y}\sum_{j\ge2}\frac{q^{-j(1-\sigma)}}j
 \le\sum_q\frac{q^{-3/2}}{1-q^{-3/4}}
 \le\frac{1}{1-2^{-3/4}}\sum_{m\ge2}m^{-3/2}<\infty .
\]
We therefore have, uniformly in $Y,\sigma$,
\begin{equation}\label{eq:euler}
 \log\!\left(\sum_{P^+(v)\le Y}v^{-1+\sigma}\right)
 =\sum_{q\le Y}q^{-1+\sigma}+O(1).
\end{equation}

For \eqref{eq:prod1} take $Y=e^{Ct}$ and $\sigma=D/t$, with
$t\ge4D$. As $0\le\sigma\log q\le CD$ for $q\le Y$,
\[
 0\le q^\sigma-1=\int_0^{\sigma\log q}e^u\,du
 \le e^{CD}\frac{D\log q}{t}.
\]
By Mertens' estimates \cite[Theorem~2.7(b),(d)]{MVclassical},
\begin{align*}
 \sum_{q\le Y}\frac{q^\sigma}{q}
 &\le\sum_{q\le Y}\frac1q+
      \frac{De^{CD}}{t}\sum_{q\le Y}\frac{\log q}{q}\\
 &\le\log\log Y+O(1)+
      \frac{De^{CD}}{t}\bigl(\log Y+O(1)\bigr)
 =\log t+O_{C,D}(1).
\end{align*}
Inserting this in \eqref{eq:euler} and exponentiating proves
\eqref{eq:prod1}. For \eqref{eq:prod2}, take $Y=t^2$ and
$\sigma=1/4$. Since $u^{-3/4}$ decreases,
\[
 \sum_{q\le t^2}q^{-3/4}
 \le\sum_{2\le m\le t^2}m^{-3/4}
 \le\int_1^{t^2}u^{-3/4}\,du=4(\sqrt t-1).
\]
Now \eqref{eq:euler} gives the desired bound.
\end{proof}

The common divisor in the next lemma is an upper bound for the
loss whenever $m\mid V_y(n/p)$. Indeed, Euler's theorem gives
$b^{\varphi(V_y(n/p))}\equiv1\pmod m$, while $\ord_p(b)\mid p-1$
for $p\nmid b$. The use of $\varphi(V_y(n/p))$ allows us to count
the relevant divisibility conditions without estimating its order
of magnitude on typical integers.

\begin{lemma}[A block estimate]\label[lemma]{lem:gcd}
Let $a>0$ and $C\ge2$ be fixed. For $t\ge1$ and $1\le y\le e^{Ct}$,
outside an event of probability $O_{a,C}(e^{-c_{a,C}t})$ every prime
$p\mid n$ in $e^t<p\le e^{2t}$ satisfies
\begin{equation}\label{eq:square}
 p^2\nmid n,\qquad
 \gcd\bigl(p-1,\varphi(V_y(n/p))\bigr)\le p^a.
\end{equation}
Here $c_{a,C}>0$ and the bound is uniform under \eqref{eq:dom}.
\end{lemma}
\begin{proof}
It suffices to treat $t$ sufficiently large in terms of $a,C$.
On the bounded initial range the probability is at most $1$.
For repeated primes \eqref{eq:dom} gives the bound
\[
 \sum_{e^t<p\le e^{2t}}\Prob(p^2\mid n)
 \le\sum_{m>e^t}\frac1{m^2}
 \le\frac1{\lfloor e^t\rfloor}\ll e^{-t}.
\]
For any prime in the block dividing $n$, write
$v=V_y(n/p)$ and $g=\gcd(p-1,\varphi(v))$. Set
\[
 Z=t^2,\qquad R=e^{at/2},\qquad
 g_1=\prod_{q\le Z}q^{v_q(g)},\qquad g_2=g/g_1.
\]
If $g>p^a>R^2$, then $g_1>R$ or $g_2>R$. Both factors divide
$p-1$. For any $d\in\N$, writing $p=1+jd$ and dropping primality
gives
\begin{equation}\label{eq:cong}
 \sum_{\substack{e^t<p\le e^{2t}\\p\equiv1\pmod d}}\frac1p
 \le\frac1d\sum_{1\le j\le e^{2t}/d}\frac1j
 \le\frac{1+2t}d .
\end{equation}
The last estimate also holds when the middle sum is empty.

\smallskip\noindent
\emph{Prime factors at most $Z$.}
If $g_1>R$, there is a $Z$-smooth $d>R$ dividing $p-1$, namely
$g_1$ itself. Ignoring the other divisibility condition on $d$, we
bound the probability by
\begin{align*}
 \sum_{\substack{d>R\\P^+(d)\le Z}}
 \ \sum_{\substack{e^t<p\le e^{2t}\\p\equiv1\pmod d}}\Prob(p\mid n)
 &\le (1+2t)\sum_{\substack{d>R\\P^+(d)\le Z}}\frac1d\\
 &\le (1+2t)R^{-1/4}\sum_{P^+(d)\le Z}d^{-3/4}\\
 &\le (1+2t)\exp\bigl(-at/8+O(\sqrt t)\bigr).
\end{align*}
Here we used \eqref{eq:dom} and \eqref{eq:cong}, followed by
$d^{-1/4}\le R^{-1/4}$ and \eqref{eq:prod2}.

\smallskip\noindent
\emph{Prime factors exceeding $Z$.}
If $g_2>R$, take $d=g_2$. Then $d\mid\varphi(v)$, $P^-(d)>Z$,
and $p\equiv1\pmod d$. Since $v\mid n/p$, we have $pv\mid n$.
In particular \eqref{eq:dom} bounds the joint condition by
$1/(pv)$, even if $p\mid v$. Summing over all $y$-smooth $v$
enlarges the set of possibilities. The union bound and
\eqref{eq:cong} now give the probability bound
\begin{equation}\label{eq:roughsum}
 \begin{aligned}
 &\sum_{P^+(v)\le y}
   \ \sum_{\substack{d\mid\varphi(v)\\P^-(d)>Z,\ d>R}}
   \ \sum_{\substack{e^t<p\le e^{2t}\\p\equiv1\pmod d}}
          \frac{1}{pv}\\
 &\hspace{12mm}\le (1+2t)\sum_{P^+(v)\le y}\frac1v
     \sum_{\substack{d\mid\varphi(v)\\P^-(d)>Z,\ d>R}}\frac1d .
 \end{aligned}
\end{equation}
For fixed $v$, put $\mathcal Q_v=\{q:q\mid\varphi(v),\ q>Z\}$.
Using $d^{-1}\le R^{-1/2}d^{-1/2}$ for $d>R$ and retaining
all possible prime powers gives
\begin{align*}
 \sum_{\substack{d\mid\varphi(v)\\P^-(d)>Z,\ d>R}}\frac1d
 &\le R^{-1/2}\prod_{q\in\mathcal Q_v}
    \sum_{j=0}^{v_q(\varphi(v))}q^{-j/2}\\
 &\le R^{-1/2}\prod_{q\in\mathcal Q_v}(1-q^{-1/2})^{-1}.
\end{align*}
For $q\in\mathcal Q_v$ we have $q^{-1/2}<1/t\le1/2$, so
$-\log(1-q^{-1/2})\le 2/t$. Moreover,
$2^{|\mathcal Q_v|}\le\prod_{q\in\mathcal Q_v}q\le\varphi(v)\le v$.
Consequently, with $D=2/\log 2$,
\[
 \prod_{q\in\mathcal Q_v}(1-q^{-1/2})^{-1}
 \le\exp\!\left(\frac{2|\mathcal Q_v|}{t}\right)
 \le v^{D/t}.
\]
This bound includes $v=1$ with the empty product. By
\eqref{eq:prod1} the right side of \eqref{eq:roughsum} is at most
\[
 (1+2t)e^{-at/4}\sum_{P^+(v)\le e^{Ct}}v^{-1+D/t}
 \ll_C t^2e^{-at/4}.
\]
Since $\sqrt t+\log(2t)=o(t)$, the sum of the three probability
bounds is $O_{a,C}(e^{-c_{a,C}t})$ for a suitable $c_{a,C}>0$.
\end{proof}

It remains to exclude primes for which $\ord_p(b)$ is already
small before any common divisor is removed. This uses only the
number of prime factors of a product of integers $b^j-1$.

\begin{lemma}[Small orders]\label[lemma]{lem:small}
Fix $0<\rho<1/2$ and $t\ge1$. The event that $n$ is divisible by
some prime $p\nmid b$ in $(e^t,e^{2t}]$ with $\ord_p(b)\le p^\rho$
has probability $O_{b,\rho}(\exp(-(1-2\rho)t))$ under \eqref{eq:dom}.
\end{lemma}
\begin{proof}
For $W\ge e$, let $\mathcal S(W)$ be the primes $p\nmid b$ in
$(W,2W]$ with $\ord_p(b)\le p^\rho$. Put
$L=\lfloor(2W)^\rho\rfloor$. Each $p\in\mathcal S(W)$ divides
$b^j-1$ for $j=\ord_p(b)\le L$. The product of these distinct
primes therefore divides $\prod_{j=1}^L(b^j-1)$, a positive integer.
Taking logarithms gives
\[
 |\mathcal S(W)|\log W
 \le\sum_{j=1}^L\log(b^j-1)
 \le\frac{L(L+1)}2\log b\ll_{b,\rho}W^{2\rho}.
\]
The probability that one of the primes divides $n$ is bounded by
$\sum_{p\in\mathcal S(W)}1/p\le|\mathcal S(W)|/W
\ll_{b,\rho}W^{2\rho-1}$. The intervals with $W=2^j e^t$,
$j\ge0$, cover all primes above $e^t$. Their bounds sum to
\[
 \sum_{j\ge0}(2^je^t)^{2\rho-1}
 =\frac{\exp(-(1-2\rho)t)}{1-2^{2\rho-1}},
\]
which is finite because $\rho<1/2$.
\end{proof}

We can now adjoin primes in increasing order. The useful feature
of \cref{lem:lift} is that the bound after each step is a maximum.
Once it reaches the fixed threshold, further successful steps
incur no additional cost.

\begin{proposition}[Removing the large prime factors]\label[proposition]{prop:smooth}
Put $B_b=K_0+b-2$, where $K_0$ is given by \cref{lem:fourier}.
Under \eqref{eq:dom} there exists $\xi_b>0$ such that for all
$T\ge1$
\[
 \Prob\!\left\{M_b(n)>\max\bigl(B_b,M_b(V_{e^T}(n))\bigr)\right\}
 \ll_b e^{-\xi_b T}.
\]
\end{proposition}
\begin{proof}
Take $T$ so large that $e^T>\max(b,p_0)$. Put $t_j=2^j T$ for
$j\ge0$. The disjoint blocks $(e^{t_j},e^{2t_j}]$ cover $(e^T,\infty)$.
In each block use \cref{lem:gcd} with $a=1/20$, $C=2$,
$y=e^{2t_j}$ and \cref{lem:small} with $\rho=9/20$. Since
$1-2\rho=1/10$, the probability that any block fails one of
the two tests is, for some $\xi_b>0$,
\[
 \ll_b\sum_{j\ge0}e^{-\xi_b 2^jT}
 \le\sum_{j\ge0}e^{-\xi_b(j+1)T}
 =\frac{e^{-\xi_b T}}{1-e^{-\xi_b T}}
 \ll_b e^{-\xi_b T}.
\]
Here we used $2^j\ge j+1$ and $T\ge1$.

Outside this exceptional event let $p_1<\cdots<p_s$ be the
prime divisors of $n^{(b)}$ above $e^T$. Each occurs to exponent one.
Put $m_0=V_{e^T}(n)$ and $m_i=m_{i-1}p_i$ for $1\le i\le s$.
Then $m_s=n^{(b)}$, also when $s=0$. Fix $i\ge1$ in this range
and choose $j$ with $e^{t_j}<p_i\le e^{2t_j}$. Every prime power
in $m_{i-1}$ divides $n/p_i$ and has underlying prime smaller
than $p_i$. Thus
\[
 m_{i-1}\mid v,\qquad v=V_{e^{2t_j}}(n/p_i).
\]
Since $(b,v)=1$, reducing $b^{\varphi(v)}\equiv1\pmod v$ modulo
$m_{i-1}$ gives $u_{m_{i-1}}\mid\varphi(v)$. Therefore
\[
 \gcd(\ord_{p_i}(b),u_{m_{i-1}})
 \mid\gcd(p_i-1,\varphi(v))\le p_i^{1/20}.
\]
Together with the lower bound on the order this yields, for
$H_i=\langle b^{u_{m_{i-1}}}\rangle\subseteq\F_{p_i}^\times$,
\[
 |H_i|
 =\frac{\ord_{p_i}(b)}{\gcd(\ord_{p_i}(b),u_{m_{i-1}})}
 >\frac{p_i^{9/20}}{p_i^{1/20}}=p_i^{2/5}.
\]
As $p_i>p_0$ and $p_i\nmid bm_{i-1}$, \cref{lem:fourier}(i)
and \cref{lem:lift} give
\[
 M_b(m_i)\le\max\{M_b(m_{i-1}),B_b\}.
\]
Induction bounds every $M_b(m_i)$ by $\max\{M_b(m_0),B_b\}$.
At $i=s$, the identity $M_b(n)=M_b(n^{(b)})$ finishes the proof
for large $T$. Increasing the implicit constant covers the remaining
bounded range.
\end{proof}

%% file: sections/s04.tex
\section{The tail estimate}\label{sec:tail}

By \cref{prop:smooth}, once $z\ge B_b$, a value $M_b(n)>z$
can arise either from a failed extension or from a large minimum
on the smooth divisor. Increasing the cutoff $e^T$ makes the first
event rarer but allows a larger smooth divisor. The choice of $T$
below makes both probabilities exponentially small in $T$.

\begin{proof}[Proof of \cref{thm:tail}]
We prove the probability and moment bounds for any law satisfying
\eqref{eq:dom}, writing $\E$ for its expectation. We first take $z$
sufficiently large in terms of $b$. Define
\[
 T=\sqrt{z\log(2z)},\qquad Y=e^T,\qquad
 \alpha=\frac{\log T}{2T},\qquad
 \sigma_b=\frac{\log b}{2(b-1)}.
\]

\smallskip\noindent
\emph{From digit sum to size.}
A positive integer $v$ is one of its own positive multiples.
Its base-$b$ expansion has $1+\lfloor\log v/\log b\rfloor$
digits, each at most $b-1$. Hence
\[
 M_b(v)\le s_b(v)\le(b-1)\left(1+\frac{\log v}{\log b}\right).
\]
For $z\ge2(b-1)$ this implies
\[
 M_b(v)>z\quad\Longrightarrow\quad
 \log v>\left(\frac{z}{b-1}-1\right)\log b
 \ge\sigma_b z .
\]
Assume also that $z\ge B_b$. Outside the exceptional event of
\cref{prop:smooth}, $M_b(n)>z$ forces $M_b(V_Y(n))>z$. Therefore
\[
 \Prob\{M_b(n)>z\}
 \le C'_b e^{-\xi_b T}+\Prob\{\log V_Y(n)>\sigma_b z\}
\]
for some constant $C'_b$ depending only on $b$.

\smallskip\noindent
\emph{Bounding the smooth divisor.}
For each possible value $v$ of $V_Y(n)$ we have $P^+(v)\le Y$
and $v\mid n$. Since $\alpha>0$, the factor
$(v e^{-\sigma_b z})^\alpha$ exceeds $1$ for $v>e^{\sigma_b z}$.
Using \eqref{eq:dom} and then this factor gives
\begin{align*}
 \Prob\{\log V_Y(n)>\sigma_b z\}
 &=\sum_{\substack{P^+(v)\le Y\\ v>e^{\sigma_b z}}}
                         \Prob\{V_Y(n)=v\}\\
 &\le\sum_{\substack{P^+(v)\le Y\\ v>e^{\sigma_b z}}}\frac1v
 \le e^{-\alpha\sigma_b z}\sum_{P^+(v)\le Y}v^{-1+\alpha}.
\end{align*}
For large $z$ we have $\alpha\le1/4$ and
$Y^\alpha=\exp(\alpha T)=\sqrt T$. By \eqref{eq:euler} and
Mertens' estimate \cite[Theorem~2.7(d)]{MVclassical},
\begin{align*}
 \log\!\left(\sum_{P^+(v)\le Y}v^{-1+\alpha}\right)
 &=\sum_{q\le Y}\frac{q^\alpha}{q}+O(1)\\
 &\le\sqrt T\bigl(\log\log Y+O(1)\bigr)+O(1)
 \ll\sqrt T\log(2T)=o(T).
\end{align*}
On the other hand, $T^2=z\log(2z)$ gives
\[
 \frac{\alpha z}{T}=\frac{\log T}{2\log(2z)}
 =\frac{\log z+\log\log(2z)}{4\log(2z)}
 \longrightarrow\frac14 .
\]
Thus for $z$ large enough, $\alpha z\ge T/8$ and the logarithm
of the smooth sum is at most $\sigma_b T/16$. Combining the bounds,
\[
 \Prob\{\log V_Y(n)>\sigma_b z\}
 \le\exp(-\sigma_b T/8+\sigma_b T/16)=e^{-\sigma_b T/16}.
\]
Taking $c_b=\min\{\xi_b,\sigma_b/16\}$ proves
\eqref{eq:tail} for large $z$. If the argument applies for $z\ge z_b$,
then choosing $C_b$ at least $\exp(c_b\sqrt{z_b\log(2z_b)})$ as
well as $C'_b+1$ makes the right side at least $1$ on $1\le z\le z_b$.

\smallskip\noindent
\emph{Uniform moments.}
Write $f(u)=\sqrt{u\log(2u)}$ for $u\ge1$. Since
\[
 \frac{f(k-1)^2}{f(k)^2}
 =\left(1-\frac1k\right)\frac{\log(2k-2)}{\log(2k)}\longrightarrow1,
\]
there is an integer $k_0\ge2$ such that $f(k-1)\ge f(k)/2$
for every $k\ge k_0$. Choose $\lambda_b=c_b/4$. For $k\ge k_0$
we have
\begin{align*}
 e^{\lambda_b f(k)}\Prob\{M_b(n)=k\}
 &\le e^{\lambda_b f(k)}\Prob\{M_b(n)>k-1\}\\
 &\le C_b e^{\lambda_b f(k)-c_b f(k-1)}
 \le C_b e^{-c_b f(k)/4}.
\end{align*}
For $k\ge2$, $f(k)\ge\sqrt k$. Grouping $k$ with
$j^2\le k<(j+1)^2$ gives
\[
 \E e^{\lambda_b f(M_b(n))}
 \le e^{\lambda_b f(k_0)}
   +C_b\sum_{j\ge1}(2j+1)e^{-c_b j/4}<\infty .
\]
The right side is independent of the probability law. For fixed
$r>0$, $r\log u=o(f(u))$ implies
\[
 \sup_{u\ge1} u^r e^{-\lambda_b f(u)}<\infty,\qquad
 \sup_{u>L} u^r e^{-\lambda_b f(u)}\longrightarrow0
 \quad(L\to\infty).
\]
To see both implications, put $Z=M_b(n)$ and let
$H_b$ be the uniform upper bound for $\E e^{\lambda_b f(Z)}$
obtained above. For every $L\ge0$,
\[
 \E\!\left[Z^r\ind_{\{Z>L\}}\right]
 \le \biggl(\sup_{\substack{u\ge1\\u>L}}u^r e^{-\lambda_b f(u)}\biggr)
       \E e^{\lambda_b f(Z)}
 \le H_b\sup_{\substack{u\ge1\\u>L}}u^r e^{-\lambda_b f(u)}.
\]
Taking $L=0$ gives uniform boundedness. Letting $L$ tend to
infinity proves uniform integrability.

Finally, for $j\ge2$ there are $2^{j-2}$ odd integers in
$[2^{j-1},2^j)$. For any nonnegative function $G$ on $\N$,
\[
 2^{2-j}\!\!\sum_{\substack{2^{j-1}\le n<2^j\\2\nmid n}}G(M(n))
 \le \frac4{2^j}\sum_{n\le2^j}G(M(n))
 =4\E_{2^j}G(M(n)).
\]
Taking $G(u)$ successively equal to $\ind_{\{u>z\}}$,
$e^{\lambda_2 f(u)}$ and $u^r$ transfers all three bounds to
the odd dyadic blocks.
\end{proof}

\begin{remark}
The constants depend on the fixed base. The scale
$\sqrt{z\log(2z)}$ balances the two probability bounds in this
proof. The argument gives no matching lower bound.
\end{remark}

%% file: sections/s05.tex
\section{Logarithmic limits and the lower limits of averages}\label{sec:log}
For each $k$, divisibility by even one integer of weight greater
than $k$ certifies membership in $E_k$. Restricting the possible
certificates to a finite list gives a periodic subset of $E_k$.
We first estimate the harmonic weight of the omitted integers. The
fact that the approximation is from below will then give information
about ordinary means without assuming that $E_k$ has natural density.

\subsection{A finite approximation to a set of multiples}
On a single probability space take independent random variables $Z_p$,
one for each prime, with
\[
 \Prob(Z_p=j)=(1-1/p)p^{-j}\qquad(j=0,1,\ldots).
\]
For real $Y\ge1$ define
\[
 W_Y=\prod_{p\le Y}p^{Z_p},\qquad
 U_Y=\prod_{2<p\le Y}p^{Z_p}.
\]
For each integer $a\ge0$ the geometric series gives
$\Prob(Z_p\ge a)=p^{-a}$. Hence, for $d=\prod_{p\le Y}p^{a_p}$,
\[
 \Prob(d\mid W_Y)=\prod_{p\le Y}\Prob(Z_p\ge a_p)
                 =\prod_{p\le Y}p^{-a_p}=1/d.
\]
If $d$ has a larger prime factor the probability is zero. For $U_Y$
one must also exclude even $d$. Both laws thus satisfy \eqref{eq:dom},
and $M(W_Y)=M(U_Y)$ because removing powers of two preserves $M$.
For a finite list of divisors supported on primes up to $Y$, the
probability that all divide $W_Y$ is the reciprocal of their least
common multiple. This is also the density of their common multiples.
Inclusion--exclusion therefore gives the same agreement for every
Boolean combination of the divisibility conditions.

Call $A\subseteq\N$ a set of multiples if $m\in A$ implies
$m\N\subseteq A$. For integers $Y\ge1$ write
\[
 \mathcal F_Y(A)=\bigcup_{\substack{m\le Y\\m\in A}}m\N,\qquad
 \delta_Y(A)=\dens \mathcal F_Y(A),\qquad d(A)=\lim_{Y\to\infty}\delta_Y(A).
\]
The densities exist by periodicity, and the limit exists because
$\mathcal F_Y(A)$ increases with $Y$. The following form of the
Davenport--Erd\H os theorem \cite{DE,DE2} retains the size of the
approximation error needed in \cref{sec:delete}.

\begin{lemma}\label[lemma]{lem:multiple}
For every set of multiples $A$ one has
$\Logdens A=d(A)=\lim_{Y\to\infty}\Prob(W_Y\in A)$.
For $X\ge Y\ge1$ with $Y$ integral,
\begin{equation}\label{eq:gap}
 \sum_{\substack{m\le X\\m\in A\setminus \mathcal F_Y(A)}}\frac1m
 \ll (d(A)-\delta_Y(A))\log(2X),
\end{equation}
with an absolute implied constant.
\end{lemma}
\begin{proof}
Set $N=\lfloor X\rfloor$. Every $m$ in the sum is itself a
generator of $\mathcal F_N(A)$, so it belongs to $\mathcal F_N(A)\setminus \mathcal F_Y(A)$.
All its prime factors are at most $N$. Specifying every valuation
in $W_N$ therefore gives
\[
 \Prob(W_N=m)=\frac1m\prod_{p\le N}(1-1/p).
\]
These events are disjoint for different $m$. The preceding finite
divisibility calculation gives
\begin{align*}
 \prod_{p\le N}(1-1/p)
 \sum_{\substack{m\le X\\m\in A\setminus \mathcal F_Y(A)}}\frac1m
 &\le \Prob\bigl(W_N\in \mathcal F_N(A)\setminus \mathcal F_Y(A)\bigr)\\
 &=\delta_N(A)-\delta_Y(A)\le d(A)-\delta_Y(A).
\end{align*}
Mertens' product estimate \cite[Theorem~2.7(e)]{MVclassical}
$\prod_{p\le N}(1-1/p)\gg1/\log(2N)$
proves \eqref{eq:gap}.

For fixed $Y$, let $B(u)=\#\{m\le u:m\in \mathcal F_Y(A)\}$. Counting
complete periods and a final incomplete one gives
$B(u)=\delta_Y(A)u+O_Y(1)$. Partial summation yields
\[
 \sum_{\substack{m\le X\\m\in \mathcal F_Y(A)}}\frac1m
 =\frac{B(X)}X+\int_1^X\frac{B(u)}{u^2}\,du
 =\delta_Y(A)\log X+O_Y(1).
\]
Since $\mathcal F_Y(A)\subseteq A$, the lower and upper limits of the
logarithmic means of $\ind_A$ lie between $\delta_Y(A)$ and
$\delta_Y(A)+C(d(A)-\delta_Y(A))$ for an absolute constant $C$. Sending
$Y$ to infinity proves the density assertion.

Finally $W_Y\mid W_{Y'}$ for $Y'\ge Y$. Both families of events
$\{W_Y\in A\}$ and $\{W_Y\in \mathcal F_Y(A)\}$ increase with $Y$.
Their unions over integral $Y$ agree. Indeed, if $W_Y=m\in A$,
then $m\mid W_{Y'}$ and $m$ occurs in the list defining $\mathcal F_{Y'}(A)$
as soon as $Y'\ge\max(Y,m)$. The reverse inclusion follows from
$\mathcal F_Y(A)\subseteq A$. Taking probabilities and using
$\Prob(W_Y\in \mathcal F_Y(A))=\delta_Y(A)$ proves the last equality.
\end{proof}

For $A=E_k$, a set of multiples by divisibility monotonicity, abbreviate
\[
 \mathcal F_{k,Y}=\mathcal F_Y(E_k),\qquad \delta_{k,Y}=\delta_Y(E_k),\qquad d_k=d(E_k).
\]
The period of $\mathcal F_{k,Y}$ can be taken odd. In fact, if $m=2^av$
with $v$ odd is a generator, then $M(v)=M(m)>k$, $v\le Y$ and
$m\N\subseteq v\N$. Thus the least common multiple of just the
odd generators is a period, taken as one for an empty list.
For $r>0$ and integers $k\ge0$ write
$\Delta_r(k)=(k+1)^r-k^r$.

\begin{lemma}\label[lemma]{lem:infinite}
The nondecreasing random variables $M(U_Y)$ have an almost surely
finite limit $\Mcal$. It satisfies the binary bound \eqref{eq:tail},
$\Prob(\Mcal>k)=d_k$ and $\E\Mcal^r=L_r<\infty$ for every $r>0$.
\end{lemma}
\begin{proof}
Since $U_Y\mid U_{Y'}$ for $Y'\ge Y$, the limit exists, possibly
infinite at first. For each $z\ge1$, continuity of probability
on increasing events and the proof of \cref{thm:tail} under
\eqref{eq:dom} give
\[
 \Prob(\Mcal>z)=\lim_{Y\to\infty}\Prob(M(U_Y)>z)
 \le C_2\exp\bigl(-c_2\sqrt{z\log(2z)}\bigr).
\]
The bound tends to zero, so $\Mcal$ is finite almost surely. For
integer $k\ge0$ the same limit equals
$\lim_Y\Prob(W_Y\in E_k)=d_k$ by \cref{lem:multiple}.
For every nonnegative integer $u$ the finite telescoping identity
$u^r=\sum_{0\le k<u}\Delta_r(k)$ holds. All terms are nonnegative,
so monotone convergence gives
\[
 \E\Mcal^r=\sum_{k\ge0}\Delta_r(k)\Prob(\Mcal>k)
          =\sum_{k\ge0}\Delta_r(k)d_k=L_r.
\]
For $k\ge1$ the summands are bounded by
$C_2(k+1)^r\exp(-c_2\sqrt{k\log(2k)})$, a summable sequence.
\end{proof}

\subsection{Ordinary lower limits and dyadic averages}
The model identifies the candidate limit. To recover it from integer
averages, we use finite sums of the periodic indicators above.
Their odd periods will allow the same approximation on odd blocks.

\begin{proof}[Proof of the limit assertions of \cref{thm:log}]
First $E_0=\N$. For a prime $p\equiv7\bmod8$, the supplementary
law for $2$ gives the Legendre symbol $(2/p)=1$. Euler's criterion
then gives $2^{(p-1)/2}\equiv1\bmod p$. As $(p-1)/2$ is odd,
$\langle2\rangle$ has odd order and cannot contain $-1$. A power
of two is a unit modulo $p$, and
$2^a+2^b\equiv0\bmod p$ with $a\ge b$ would give
$2^{a-b}\equiv-1\bmod p$. Thus $p\N\subseteq E_2$.
For any $w\ge7$, the Chinese remainder theorem gives
\[
 \limsup_{X\to\infty}\Prob_X(M(n)\le2)
 \le\prod_{\substack{p\le w\\p\equiv7\bmod8}}(1-1/p)
 \le\exp\!\left(-\sum_{\substack{p\le w\\p\equiv7\bmod8}}\frac1p\right).
\]
The reciprocal sum diverges by the prime number theorem in
arithmetic progressions \cite[Corollary~11.21]{MVclassical} and partial summation. Hence $E_2$ and
$E_1\supseteq E_2$ have natural density one. Their logarithmic
densities are also one by partial summation.

Fix $r>0$. For each integer $K\ge1$, telescoping at $\min(M(n),K)$
and applying \cref{lem:multiple} term by term gives
\[
 \lim_{X\to\infty}\frac1{\log X}
 \sum_{n\le X}\frac{\min(M(n),K)^r}{n}
 =\sum_{0\le k<K}\Delta_r(k)d_k.
\]
To remove $K$, put $B_{r+1}(u)=\sum_{n\le u}M(n)^{r+1}\ll_r u$
by \cref{thm:tail}. On $M(n)>K$ we have $M(n)^r\le M(n)^{r+1}/K$.
Consequently
\begin{align*}
 0\le\sum_{n\le X}\frac{M(n)^r-\min(M(n),K)^r}{n}
 &\le\frac1K\left(\frac{B_{r+1}(X)}X+
                \int_1^X\frac{B_{r+1}(u)}{u^2}\,du\right)\\
 &\ll_r\frac{\log(2X)}K.
\end{align*}
Divide by $\log X$, let $X\to\infty$, then $K\to\infty$. The
finite sums converge to $L_r$ by \cref{lem:infinite}, proving the
logarithmic limit in \eqref{eq:liminf}.

For the other two averages define
\[
 f_{K,Y}(n)=\sum_{0\le k<K}\Delta_r(k)\ind_{\mathcal F_{k,Y}}(n),\qquad
 \mu_{K,Y}=\sum_{0\le k<K}\Delta_r(k)\delta_{k,Y}.
\]
Then $0\le f_{K,Y}(n)\le\min(M(n),K)^r$. It has an odd common
period $Q$ and mean $\mu_{K,Y}$ over one period. Any $Q$
consecutive odd integers visit every class modulo $Q$, since
$\gcd(2,Q)=1$. For a function $f$ on $\N$ write
\[
 \mathcal O_j(f)=2^{2-j}
 \sum_{\substack{2^{j-1}\le n<2^j\\2\nmid n}}f(n)\qquad(j\ge2).
\]
Bounding the last incomplete period in each average gives
\begin{align*}
 |\E_X f_{K,Y}-\mu_{K,Y}|&\le QK^r/\lfloor X\rfloor,\\
 |\mathcal O_j(f_{K,Y})-\mu_{K,Y}|&\le QK^r/2^{j-2}.
\end{align*}
Both lower limits are at least $\mu_{K,Y}$. Letting $Y\to\infty$
first replaces $\delta_{k,Y}$ by $d_k$ in this finite sum. Letting
$K\to\infty$ next gives the common lower bound $L_r$.

If $\liminf_X A_r(X)>L_r$, there are $\xi>0$ and $u_0$ such that
$\sum_{n\le u}M(n)^r\ge(L_r+\xi)\lfloor u\rfloor$ for $u\ge u_0$.
Partial summation would give
\[
 \sum_{n\le X}\frac{M(n)^r}n
 \ge(L_r+\xi)\int_{u_0}^X\frac{u-1}{u^2}\,du
 =(L_r+\xi)\log X+O_{r,\xi,u_0}(1),
\]
contradicting the logarithmic limit. This proves the ordinary
lower-limit assertion.

For the odd blocks put $g=M^r-f_{K,Y}\ge0$. For $n<2^j$ we have
$2^{2-j}\le4/n$. The blocks are disjoint and the logarithmic mean
of the periodic function $f_{K,Y}$ is $\mu_{K,Y}$. Hence
\[
 0\le\frac1J\sum_{j=2}^J\mathcal O_j(g)
 \le\frac4J\sum_{n\le 2^J}\frac{g(n)}n
 \longrightarrow 4(\log 2)(L_r-\mu_{K,Y}),
\]
where the limit refers to the rightmost expression. Now
\[
 |O_r(j)-L_r|
 \le\mathcal O_j(g)+|\mathcal O_j(f_{K,Y})-\mu_{K,Y}|
                    +L_r-\mu_{K,Y}.
\]
The middle term is $O_{K,Y,r}(2^{-j})$. Averaging and taking
the upper limit bounds the left-hand average by
$(1+4\log 2)(L_r-\mu_{K,Y})$. Sending $Y$ and then $K$ to infinity
proves \eqref{eq:blocks}. For every $\epsilon>0$,
\[
 \frac{\#\{2\le j\le J:|O_r(j)-L_r|\ge\epsilon\}}J
 \le\frac1{\epsilon J}\sum_{j=2}^J|O_r(j)-L_r|\longrightarrow0.
\]
Thus infinitely many indices lie within $\epsilon$ of $L_r$.
Together with the lower bound this proves $\liminf_j O_r(j)=L_r$.
\end{proof}

%% file: sections/s06.tex
\section{Finite obstructions and an explicit lower bound}\label{sec:finite}
The two remaining assertions of \cref{thm:log} involve finite
calculations of different kinds. Three consecutive blocks settle
monotonicity. A finite family of divisibility conditions gives an
inequality for the limiting moment, valid independently of any
extrapolation from those blocks.

\subsection{The odd normalization and monotonicity}
Write $C(j)=2^{1-j}\sum_{2^{j-1}\le n<2^j}M(n)$ for the mean over
the full block, $j\ge1$. For $j\ge2$, substitution of $n=2v$ and
$M(2v)=M(v)$ gives
\[
 \sum_{\substack{2^{j-1}\le n<2^j\\2\mid n}}M(n)
 =\sum_{2^{j-2}\le v<2^{j-1}}M(v)=2^{j-2}C(j-1).
\]
The odd terms sum to $2^{j-2}O_1(j)$. Adding and dividing by
$2^{j-1}$ gives
\begin{equation}\label{eq:odd}
 C(j)=\tfrac12 C(j-1)+\tfrac12 O_1(j)\qquad(j\ge2).
\end{equation}
The definition of $CO_{\rm av}(j)$ in \cite[p.~218]{ILM} divides the
odd sum by $2^{j-1}$, twice the number of odd terms. Our $O_1(j)$
is their arithmetic mean and satisfies the recurrence on
p.~219 of that paper. With the printed denominator the sequence is
$O_1(j)/2$. Multiplication by this positive constant preserves all
comparisons, although it changes the value of a positive finite limit.

\begin{proof}[Proof of nonmonotonicity in \cref{thm:log}]
The full-block means in \cite[p.~218]{ILM} give
\[
 \bigl(C(6),C(7),C(8),C(9)\bigr)
 =\left(\frac{21}8,\frac{45}{16},\frac{183}{64},\frac{47}{16}\right).
\]
Solving \eqref{eq:odd} for the odd mean yields
\begin{align*}
 O_1(7)&=2\cdot\frac{45}{16}-\frac{21}8=3,\\
 O_1(8)&=2\cdot\frac{183}{64}-\frac{45}{16}=\frac{93}{32},\\
 O_1(9)&=2\cdot\frac{47}{16}-\frac{183}{64}=\frac{193}{64}.
\end{align*}
The successive differences are $-3/32$ and $7/64$. Thus the sequence
changes direction, disproving the monotonicity assertion of
\cite[Conjecture~4.1]{ILM} under either normalization.
\end{proof}

This example leaves open eventual monotonicity of the odd means and
monotonicity of the full-block means. The three odd sums can also be
verified directly. The file \texttt{verify.py} implements two
algorithms on a CPU, using the graph constructions of
\cite[Sections~7 and~8]{Clokie}. For the first, fix odd $n>1$, let
$H_n=\langle2\rangle$ modulo $n$ and compute the residue sets
\[
 S_0=\{0\},\qquad
 S_{\ell+1}=\{v+h\bmod n:v\in S_\ell,\ h\in H_n\}.
\]
Induction identifies $S_\ell$ with all sums of exactly $\ell$
powers of two, allowing repetitions. A zero residue at $\ell\ge1$
gives a positive multiple with at most $\ell$ ones after carrying.
Conversely, the digits of a minimizing multiple give $0\in S_{M(n)}$.
Thus the first positive return to zero occurs at $\ell=M(n)$.
It suffices to search through $\ell=s_2(n)$ since $n$ itself is a
candidate.

The second algorithm reads digits from the most significant end.
Start at $1\bmod n$ with cost one, and for $d\in\{0,1\}$ give the
edge $v\mapsto 2v+d\bmod n$ cost $d$. After reading a string
$1d_1\cdots d_\ell$, the residue and cost are respectively
\[
 2^\ell+\sum_{i=1}^{\ell}d_i2^{\ell-i}\pmod n,\qquad
 1+\sum_{i=1}^{\ell}d_i.
\]
These formulas follow by appending one digit at a time. Every
positive integer occurs, and reaching zero is exactly divisibility by
$n$. The minimum cost is therefore $M(n)$. The two algorithms agree
at each of the $32+64+128=224$ odd arguments from $65$ through $511$.
Multiplying each odd mean by its block size gives the integer
totals in \cref{tab:blocks}. These totals provide a direct check on
the normalization in \eqref{eq:odd}.

\begin{table}[htbp]
\caption{Exact binary minima in three successive blocks.}\label{tab:blocks}
\centering\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$j$ & Odd endpoints & Odd terms & Sum over odd $n$ & $C(j)$ & $O_1(j)$\\
\midrule
7 & $65$--$127$  & $32$  & $96$  & $45/16$  & $3$\\
8 & $129$--$255$ & $64$  & $186$ & $183/64$ & $93/32$\\
9 & $257$--$511$ & $128$ & $386$ & $47/16$  & $193/64$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A strict separation from the numerical estimate}
Large weights at a few moduli propagate to sets of known density.
The useful moduli here are $D_j=2^j-1$ for integers $j\ge2$.
We include the binary argument for the divisibility property
discussed in \cite{Schinzel,ILM}.

\begin{lemma}\label[lemma]{lem:binarymersenne}
For every $j\ge2$ one has
\begin{equation}\label{eq:mersenne}
 M(D_j)=j.
\end{equation}
\end{lemma}
\begin{proof}
Take any positive multiple of $D_j$ and express it as the sum of the
powers of two in its binary expansion. Reduce the exponents modulo
$j$, using $2^j\equiv1\bmod D_j$. Whenever two exponents agree,
replace the pair by a single term according to
\[
 2^i+2^i\equiv
 \begin{cases}
 2^{i+1}&(0\le i<j-1),\\
 1&(i=j-1)
 \end{cases}
 \pmod{D_j}.
\]
Each replacement preserves the residue, decreases the number of terms
by one and leaves at least one term. Thus the procedure ends with
distinct exponents from $\{0,\ldots,j-1\}$. Their sum of powers is a
positive multiple of $D_j$ at most $\sum_{i=0}^{j-1}2^i=D_j$.
Equality forces every exponent to occur. Hence the initial expansion
had at least $j$ ones, and $D_j$ itself has exactly $j$.
\end{proof}

\begin{proof}[Proof of the lower bound in \cref{thm:log}]
Fix an integer $R\ge4$ and define
$B_{k,R}=\bigcup_{j=k}^R D_j\N$ for $4\le k\le R$.
If $D_j\mid n$ for some $j\ge k$, then
$M(n)\ge M(D_j)=j\ge k$. Thus $B_{k,R}\subseteq E_{k-1}$.
By periodicity the logarithmic density of $B_{k,R}$ equals its
natural density, so $\dens B_{k,R}\le d_{k-1}$. Since
$\Delta_1(k)=1$ and $d_0=d_1=d_2=1$, \eqref{eq:law} gives
\[
 L_1=3+\sum_{k\ge4}d_{k-1}\ge 3+\sum_{k=4}^R\dens B_{k,R}.
\]
For a nonempty $S\subseteq\{k,\ldots,R\}$ the intersection of
the sets $D_j\N$ for $j\in S$ has density $1/\lcm_{j\in S}D_j$.
Finite inclusion--exclusion now gives
\begin{equation}\label{eq:finite}
 L_1\ge 3+\sum_{k=4}^{R}
 \ \sum_{\varnothing\ne S\subseteq\{k,\ldots,R\}}
 \frac{(-1)^{|S|+1}}{\lcm_{j\in S}D_j}.
\end{equation}

For $R=6$ the moduli are $15,31,63$. Their pairwise least common
multiples are $465,315,1953$ and their joint least common multiple
is $9765$. Consequently
\begin{align*}
 \dens B_{6,6}&=\frac1{63},\\
 \dens B_{5,6}&=\frac1{31}+\frac1{63}-\frac1{1953}=\frac1{21},\\
 \dens B_{4,6}&=\frac1{15}+\frac1{31}+\frac1{63}
       -\frac1{465}-\frac1{315}-\frac1{1953}+\frac1{9765}
       =\frac{71}{651}.
\end{align*}
This gives $L_1\ge3+1/63+1/21+71/651=6196/1953>22/7>\pi$.

For larger $R$ we combine equal denominators. Start with the empty
union and integer coefficients $a_m=0$, so its indicator is
$\sum_m a_m\ind_{m\N}$. If the old union is $B$ and we adjoin
$D\N$, the new indicator is
\[
 \ind_{B\cup D\N}
 =\ind_B+\ind_{D\N}-\ind_B\ind_{D\N}
 =\sum_m a_m\ind_{m\N}+\ind_{D\N}
   -\sum_m a_m\ind_{\lcm(m,D)\N}.
\]
Thus we add one at index $D$ and subtract each \emph{old} coefficient
$a_m$ at index $\lcm(m,D)$. Only finitely many coefficients are
nonzero. Running $k$ down from $R$ through $4$ with $D=D_k$,
the updated sum $\sum_m a_m/m$ at step $k$ is exactly
$\dens B_{k,R}$. Starting the total at $3$ and adding this sum
after each update gives, for $R=18$, the rational bound
\[
 L_1\ge\frac{375799879007029326712000}{115959609298023970413123}
 >\frac{324078}{100000}=3.24078.\qedhere
\]
\end{proof}

The numerical suggestion of $\pi$ in \cite[p.~218]{ILM} concerns
the full-block sequence $C(j)$. If $C(j)\to\pi$, then
\eqref{eq:odd} would imply $O_1(j)=2C(j)-C(j-1)\to\pi$,
contrary to $\liminf_j O_1(j)=L_1>\pi$. The calculation with
$R=6$ already gives this contradiction, independently of the
larger computation.

%% file: sections/s07.tex
\section{Natural density by deletion of a prime factor}\label{sec:delete}

The harmonic estimate \eqref{eq:gap} controls the part of $E_k$
missed by a periodic approximation. To turn it into a counting
estimate, we seek a prime $p\mid n$ for which $n/p$ still belongs
to the missed part. The number of choices of $p$ for a given
quotient $v=n/p$ will supply the factor $1/v$ in \eqref{eq:gap}.
The main point is to remove $p$ while retaining every other prime
power of $n$, even those larger than $p$.

For an integer $k\ge3$ put $\theta_k=k/(2k-2)$. Let $\PP$ be a
set of odd primes such that for some fixed $\eta>0$,
\begin{equation}\label{eq:prop}
 \ord_p(2)>p^{\theta_k+\eta}\quad(p\in\PP),\qquad
 \liminf_{x\to\infty}\frac{\#\{p\le x:p\in\PP\}}{\pi(x)}>0.
\end{equation}

\begin{proposition}\label[proposition]{prop:remove}
Under \eqref{eq:prop} the set $E_k$ has natural density $d_k$.
\end{proposition}
\begin{proof}
Fix $0<\delta<1/4$ and put
\[
 \PP_X=\PP\cap(X^\delta,X^{1/3}],\qquad
 S=\sum_{p\in\PP_X}\frac1p.
\]
We first show that
\begin{equation}\label{eq:plenty}
 S\gg_{\PP}\log(1/(3\delta))
\end{equation}
for all sufficiently large $X$ depending on $\delta$. The constant
in this lower bound must be independent of $\delta$. By \eqref{eq:prop}
and the prime number theorem, there are $\kappa_-,\kappa_+>0$ such that
$B(u)=\#\{p\le u:p\in\PP\}$ satisfies
$\kappa_-u/\log u\le B(u)\le \kappa_+u/\log u$ for all sufficiently large
$u$. Partial summation on the stated interval gives
\begin{align*}
 S&=\frac{B(X^{1/3})}{X^{1/3}}-\frac{B(X^\delta)}{X^\delta}
       +\int_{X^\delta}^{X^{1/3}}\frac{B(u)}{u^2}\,du\\
 &\ge -\frac{\kappa_+}{\delta\log X}
       +\kappa_-\bigl(\log\log(X^{1/3})-\log\log(X^\delta)\bigr)\\
 &=-\frac{\kappa_+}{\delta\log X}+\kappa_-\log(1/(3\delta)).
\end{align*}
For fixed $\delta$ this proves \eqref{eq:plenty} with constant
$\kappa_-/2$.

We next bound the proportion of integers without a divisor in
$\PP_X$. For $p\in\PP_X$ put $I_p(n)=\ind_{\{p\mid n\}}$ and
$H_X(n)=\sum_{p\in\PP_X} I_p(n)$. For all $d\ge1$,
\[
 \Prob_X(d\mid n)
 =\frac{\lfloor\lfloor X\rfloor/d\rfloor}{\lfloor X\rfloor}
 =\frac1d+O(X^{-1}).
\]
Thus $\E_X H_X=S+O(X^{-2/3})$, since $|\PP_X|\le X^{1/3}$.
For distinct $p,q\in\PP_X$ we have
\begin{align*}
 \E_X(I_p I_q)-\E_X I_p\,\E_X I_q
 &=\frac1{pq}+O(X^{-1})
     -\left(\frac1p+O(X^{-1})\right)\left(\frac1q+O(X^{-1})\right)\\
 &=O(X^{-1}).
\end{align*}
Each individual variance is at most $\E_X I_p$ because $I_p^2=I_p$.
Summing the diagonal and off-diagonal contributions separately yields
\[
 \operatorname{Var}_X H_X
 \le \E_X H_X+O(|\PP_X|^2/X)
 =S+O(X^{-1/3}).
\]
On $H_X=0$ the deviation from the mean equals $\E_X H_X$.
Chebyshev's inequality and \eqref{eq:plenty} therefore give
\[
 \Prob_X(H_X=0)
 \le\frac{\operatorname{Var}_X H_X}{(\E_X H_X)^2}
 \ll\frac1S\ll_{\PP}\frac1{\log(1/(3\delta))}
\]
once $X$ is large enough for the chosen $\delta$.

It remains to check that one can reverse the deletion by lifting a
representation. Use \cref{lem:gcd} in base two with
$y=X$, $a=\eta/2$ and $C=2/\delta$. For large $X$ the primes of
interest lie in blocks $(e^t,e^{2t}]$ with $t=2^j$, $j\ge0$.
Any block meeting $(X^\delta,X^{1/3}]$ satisfies
\[
 \tfrac{\delta}2\log X\le t\le\tfrac13\log X,\qquad X\le e^{Ct}.
\]
There are $O(1+\log(1/\delta))$ such values of $t$, since their
largest to smallest ratio is at most $2/(3\delta)$. Summing the
exceptional probabilities gives at most
\[
 O_{\eta,\delta}\!\left(\exp(-c_{\eta/2,2/\delta}\,\delta\log X/2)\right)
 =o_{\eta,\delta}(1).
\]
Off this exceptional event, every divisor $p\in\PP_X$ of $n$
occurs once. For $v=n/p$ and $m=v^{(2)}$ we have $m=V_X(v)$,
because every prime factor of $v$ is at most $X$. In particular
$p\nmid m$ and $\gcd(p-1,\varphi(m))\le p^{\eta/2}$.
Since $\ord_p(2)\mid p-1$ and $u_m=\ord_m(2)\mid\varphi(m)$,
with $u_1=1$, the group of \cref{lem:lift} has size
\[
 h=\frac{\ord_p(2)}{\gcd(\ord_p(2),u_m)}
 \ge\frac{\ord_p(2)}{\gcd(p-1,\varphi(m))}
 >p^{\theta_k+\eta/2}>p^{\theta_k}.
\]
By \cref{lem:fourier}(ii) every length at least $k$ satisfies
\eqref{eq:cosets}. Taking $K=k$ in \cref{lem:lift} gives
\[
 M(n)=M(mp)\le\max\{k,M(m)\}=\max\{k,M(v)\}.
\]
Hence $M(n)>k$ forces $M(v)>k$. If $v\in \mathcal F_{k,Y}$, then
$n=pv\in \mathcal F_{k,Y}$ by closure under multiples. Combining the two
implications shows that $n\in E_k\setminus \mathcal F_{k,Y}$ forces
$v\in E_k\setminus \mathcal F_{k,Y}$.

Fix an integer $Y\ge1$ and abbreviate $G_Y=E_k\setminus \mathcal F_{k,Y}$.
Except in the two events estimated above, each $n\le X$ in $G_Y$
has at least one expression $n=pv$ with $p\in\PP_X$ and $v\in G_Y$.
In counting such pairs we may overcount $n$. Since $p>X^\delta$,
we have $v\le X^{1-\delta}$ and $\log(X/v)\ge\delta\log X$.
The number of possible primes for each $v$ is therefore bounded by
\[
 \pi(X/v)\ll\frac{X}{v\log(X/v)}
           \le\frac{X}{\delta v\log X}.
\]
Dividing by $\lfloor X\rfloor$ and applying \eqref{eq:gap} gives
\begin{align*}
 \Prob_X(G_Y)
 &\ll_{\PP}\frac1{\log(1/(3\delta))}+o_{\eta,\delta}(1)
       +\frac1{\delta\log X}
               \sum_{\substack{v\le X\\v\in G_Y}}\frac1v\\
 &\ll_{\PP}\frac1{\log(1/(3\delta))}+o_{\eta,\delta}(1)
       +\frac{d_k-\delta_{k,Y}}{\delta}.
\end{align*}
For fixed $Y$ the periodic part has limiting density $\delta_{k,Y}$.
Consequently, for a constant $C_{\PP}$ independent of $Y,\delta$,
\begin{align*}
 \liminf_{X\to\infty}\Prob_X(E_k)&\ge \delta_{k,Y},\\
 \limsup_{X\to\infty}\Prob_X(E_k)&\le \delta_{k,Y}
 +C_{\PP}\left(\frac1{\log(1/(3\delta))}
              +\frac{d_k-\delta_{k,Y}}{\delta}\right).
\end{align*}
Let $Y\to\infty$ for fixed $\delta$, using $\delta_{k,Y}\to d_k$.
Then let $\delta\downarrow0$. Both bounds tend to $d_k$.
\end{proof}

The exponent $\theta_k=\tfrac12+1/(2k-2)$ decreases with $k$.
At $k=4$ it is already smaller than the unconditional order exponent
used below. At $k=3$ it equals $3/4$. We now isolate the contribution
of this one level to every moment.

\begin{proof}[Proof of \cref{thm:nat}]
Baker and Harman \cite[(7.1)]{BH}, in the form of
\cite[Lemma~19]{KP}, give a positive lower proportion of primes
$p$ with a prime divisor $q\mid p-1$ exceeding $p^{677/1000}$.
Kurlberg and Pomerance \cite[Lemma~20]{KP} deduce that
$\ord_p(2)>p^{677/1000}$ for a positive lower proportion of primes.
For $k\ge4$ we have
\[
 \theta_k\le\frac23,\qquad
 \frac{677}{1000}-\frac23=\frac{31}{3000}>0.
\]
Thus \eqref{eq:prop} holds with $\eta=31/3000$, and
\cref{prop:remove} proves $\dens E_k=d_k$ for every $k\ge4$.
For $k=3$, \eqref{eq:orders} gives exactly \eqref{eq:prop}.

Fix $r>0$ and put $T(n)=\max(M(n),4)$. For an integer $K\ge4$,
\[
 \min(T(n),K)^r=4^r+\sum_{4\le k<K}\Delta_r(k)\ind_{E_k}(n).
\]
Every term in the finite sum has an ordinary mean limit. Moreover,
\[
 0\le \E_X\!\left[T^r-\min(T,K)^r\right]
 \le \E_X\!\left[M^r\ind_{\{M>K\}}\right]
 \le K^{-1}\E_X M^{r+1}\ll_r K^{-1}
\]
by \cref{thm:tail}. Taking $X\to\infty$ and then $K\to\infty$ gives
\[
 \lim_{X\to\infty}\E_X T^r
 =4^r+\sum_{k\ge4}\Delta_r(k)d_k
 =L_r+\Delta_r(3)(1-d_3).
\]
The last identity follows by expanding $4^r=\sum_{k=0}^3\Delta_r(k)$
and using $d_0=d_1=d_2=1$.

To undo this truncation, telescope from $M(n)$ up to four when
$M(n)<4$. The pointwise difference is
\[
 T(n)^r-M(n)^r
 =\sum_{k=1}^3\Delta_r(k)\ind_{\{M(n)\le k\}}.
\]
The events for $k=1,2$ have natural density zero by the proof in
\cref{sec:log}. Subtracting their contributions and the remaining
term from the mean of $T^r$ gives
\[
 A_r(X)=L_r+\Delta_r(3)\bigl(\Prob_X(E_3)-d_3\bigr)+o_r(1).
\]
Since $\Delta_r(3)>0$, convergence of any one $A_r$ forces
$\Prob_X(E_3)$ to converge. Any natural density equals the
logarithmic density by partial summation. Thus the limit must be
$d_3$, and conversely this density gives convergence to $L_r$ for
every $r>0$.

Finally, suppose $f(2n)=f(n)$ and $S_f(u)=\sum_{n\le u}f(n)
=\ell u+o(u)$. Its full-block mean is
\[
 C_f(j)=\frac{S_f(2^j-1)-S_f(2^{j-1}-1)}{2^{j-1}}
       =\frac{\ell\,2^{j-1}+o(2^j)}{2^{j-1}}\longrightarrow\ell.
\]
The even terms give $2^{j-2}C_f(j-1)$, as in \eqref{eq:odd}.
Hence $\mathcal O_j(f)=2C_f(j)-C_f(j-1)\to\ell$.
This applies unconditionally to $T^r$ and, once $E_3$ has natural
density, to $M^r$.
\end{proof}

%% file: sections/s08.tex
\section{Sufficient hypotheses on primes}\label{sec:external}

At the third level the deletion argument needs a positive lower
proportion of primes with order exceeding $p^{3/4+\eta}$.
The quantitative result in \cref{sec:rate} needs a bound for the
number of exceptions. We separate these requirements by recording
which conclusions follow from each input.

For the distributional hypothesis below, let $\xi_1,\xi_2,\ldots$
be independent uniform random variables on $(0,1)$ and put
\[
 \Lambda_i=(1-\xi_i)\prod_{\ell<i}\xi_\ell,\qquad \Lambda_*=\sup_{i\ge1}\Lambda_i.
\]
Following \cite[(1.1)]{PD}, we define the Poisson--Dirichlet law with
parameter one as the law of the decreasing rearrangement of the
$\Lambda_i$. The unallocated length after $m$ steps is
$1-\sum_{i=1}^m \Lambda_i=\prod_{i=1}^m\xi_i$. It decreases to zero
almost surely since its expectation is $2^{-m}$. In particular
$\Lambda_*$ is the largest part and $\Lambda_*\ge \Lambda_1=1-\xi_1$.

For a prime $q$ write $\pi(x;q,1)=\#\{p\le x:p\equiv1\bmod q\}$
and $\operatorname{Li}(x)=\int_2^x du/\log u$.

\begin{proposition}\label[proposition]{prop:external}
Each of the following assumptions implies \eqref{eq:orders}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a $c>3/4$ for which a positive lower proportion of
primes $p$ satisfy $P^+(p-1)>p^c$.
\item For $p$ sampled uniformly among the odd primes up to $x$,
the variable $\log P^+(p-1)/\log(p-1)$ converges in distribution
to $\Lambda_*$ as $x\to\infty$.
\item For some $3/4<a<b'<1$ one has
\[
 \sum_{\substack{x^a<q\le x^{b'}\\q\ {\rm prime}}}
 \left|\pi(x;q,1)-\frac{\operatorname{Li}(x)}{q-1}\right|
 =o(x/\log x).
\]
\end{enumerate}
Under GRH, \eqref{eq:quant} holds for every fixed $0<\eta<1/4$.
For any one such $\eta$, \eqref{eq:quant} implies \eqref{eq:orders}.
\end{proposition}
\begin{proof}
Assume (i), which necessarily has $c<1$. We use the argument of
\cite[Lemma~20]{KP} with the exponent $c$. Suppose that
$q=P^+(p-1)>p^c$ but $q\nmid\ord_p(2)$ for an odd prime $p$.
Both $q$ and $\ord_p(2)$ divide $p-1$ and they are coprime.
Their product divides $p-1$, so
\[
 \ord_p(2)\le (p-1)/q<p^{1-c}.
\]
For $p\le x$ put $J=\lfloor x^{1-c}\rfloor$. Each such exceptional
prime divides $2^j-1$ with $j=\ord_p(2)\le J$, hence divides
$N_J=\prod_{j=1}^J(2^j-1)$. The product of all distinct exceptional
primes divides $N_J$. If there are $s$ of them, then
\[
 s\log 2\le\log N_J
 \le(\log 2)\sum_{j=1}^Jj
 =(\log 2)\frac{J(J+1)}2.
\]
Thus $s=O(x^{2(1-c)})=o(\pi(x))$ by the prime number theorem
and $2(1-c)<1$. The remaining primes in (i) still have positive
lower proportion and satisfy $\ord_p(2)\ge q>p^c$. This gives
\eqref{eq:orders} with $\eta=c-3/4$.

To deduce (i) from (ii), choose $3/4<c<c'<1$ and put
$R(p)=\log P^+(p-1)/\log(p-1)$. For each integer $m\ge1$ use
the bounded continuous function
$f_m(u)=\min\{1,m\max(0,u-c')\}$. Since
$f_m(u)\le\ind_{\{u>c'\}}$, weak convergence gives
\begin{align*}
 \liminf_{x\to\infty}
 \frac{\#\{3\le p\le x:R(p)>c'\}}{\pi(x)-1}
 &\ge\lim_{x\to\infty}\frac1{\pi(x)-1}
                   \sum_{3\le p\le x}f_m(R(p))\\
 &=\E f_m(\Lambda_*).
\end{align*}
As $m\to\infty$ the right side increases to
$\Prob(\Lambda_*>c')\ge\Prob(1-\xi_1>c')=1-c'>0$. On the counted set
$P^+(p-1)>(p-1)^{c'}$, and
\[
 \frac{(p-1)^{c'}}{p^c}=p^{c'-c}(1-1/p)^{c'}\longrightarrow\infty.
\]
Discarding finitely many primes therefore proves (i).

Now assume (iii). If distinct primes $q_1,q_2>x^a$ divide $p-1$
with $p\le x$, then $x^{2a}<q_1q_2\le p-1<x$, impossible since
$2a>1$. Thus $\sum_{x^a<q\le x^{b'}}\pi(x;q,1)$ counts distinct
primes. The absolute error in (iii) bounds the error in this sum,
giving
\[
 \sum_{x^a<q\le x^{b'}}\pi(x;q,1)
 =\operatorname{Li}(x)\sum_{x^a<q\le x^{b'}}\frac1{q-1}
   +o(x/\log x).
\]
The sum of $1/(q-1)-1/q=1/(q(q-1))$ over these primes is
$O(x^{-a})$ by summing over all integers above $x^a$. Mertens'
theorem for reciprocal primes \cite[Theorem~2.7(d)]{MVclassical} now gives
\begin{align*}
 \sum_{x^a<q\le x^{b'}}\frac1{q-1}
 &=\log\log(x^{b'})-\log\log(x^a)+o(1)\\
 &=\log(b'/a)+o(1).
\end{align*}
Since $\operatorname{Li}(x)\sim\pi(x)\sim x/\log x$,
the primes counted have limiting proportion $\log(b'/a)>0$.
Each satisfies $P^+(p-1)\ge q>x^a\ge p^a$. This proves (i) with
$c=a$.

For the quantitative assertion we invoke Kurlberg and Pomerance
\cite[Theorem~23]{KP} in base two. Under GRH their estimate is
valid for $1\le y\le\log x$. At $y=\log x$ it gives
\[
 \#\{2<p\le x:\ord_p(2)\le p/\log x\}
 \ll\frac{\pi(x)}{\log x}+\frac{x\log\log x}{(\log x)^2}.
\]
Fix $0<\eta<1/4$. For $p>\sqrt x$ we have
\[
 \frac{p^{3/4+\eta}}{p/\log x}
 =\frac{\log x}{p^{1/4-\eta}}
 \le\frac{\log x}{x^{(1/4-\eta)/2}}\longrightarrow0.
\]
For large $x$ the exceptions in \eqref{eq:quant} above $\sqrt x$
are therefore included in the preceding count. The remaining
exceptions number at most $\sqrt x$. Using
$\pi(x)\ll x/\log x$ and increasing the constant for bounded $x$
proves \eqref{eq:quant}. Dividing this estimate by $\pi(x)$
bounds the exceptional proportion by
$O_\eta(\log\log x/\log x)=o(1)$. The proportion in
\eqref{eq:orders} then tends to one.
\end{proof}

Taking the first coordinate in the joint distribution asserted in
\cite[Theorem~1.1]{PD} gives precisely (ii). We use that preprint
only as a conditional source of this hypothesis. The passage from
(ii) to (i) requires no rate of convergence and yields no estimate
of the form \eqref{eq:quant}. Likewise an absolute discrepancy bound
$o(x/\log x)$ summed over all moduli up to $x^\vartheta$ for some
$\vartheta>3/4$ would imply (iii) by choosing
$3/4<a<b'<\min(\vartheta,1)$ and restricting the sum to the
indicated prime moduli.

%% file: sections/s09.tex
\section{A quantitative comparison with independent valuations}\label{sec:rate}

There are two sources of error in passing from integers to the limiting
law. Below a cutoff $y$ we must compare the actual prime valuations with
the independent ones. Above $y$ we must bound the chance that a new
factor changes the minimum. We first separate these errors. In the
binary problem we can then isolate the effect of weights one and two,
which determines all the terms of \eqref{eq:rate}.

\subsection{The law below the cutoff}
We allow any base in this step because removing the primes dividing
$b$ only shortens the inclusion--exclusion sums. Recall that $V_y(n)$
retains the full powers of primes $p\le y$ with $p\nmid b$.

\begin{lemma}[Finite valuation comparison]\label[lemma]{lem:approx}
Fix $A>0$. Choose constants $B>2e$ and $D$ satisfying
\[
 B\log(B/(2e))>A+3,\qquad D>\max(10B,2A+6).
\]
Put $L=\log X$, $T=L/(D\log L)$ and $y=e^T$. Uniformly in $b\ge2$,
for sufficiently large $X$,
\[
 \sum_{v\ge1}\left|
   \Prob_X(V_y(n)=v)-
   \Prob\left(\prod_{\substack{p\le y\\p\nmid b}}p^{Z_p}=v\right)
 \right|\ll_{A,B,D} L^{-A}.
\]
For $A=10$ one can take $B=90$ and $D=1000$. In base two the
product in the second probability is $U_y$.
\end{lemma}

\begin{proof}
Write $\mathcal Q=\{p\le y:p\nmid b\}$, $Q=\prod_{p\in\mathcal Q}p$,
$P=\prod_{p\in\mathcal Q}(1-1/p)$ and $N=\lfloor X\rfloor$.
Only integers $v$ supported on $\mathcal Q$ contribute. For each such
$v$, independence gives the second probability as
$\prod_{p\in\mathcal Q}(1-1/p)p^{-v_p(v)}=P/v$.
The first is at most $\Prob_X(v\mid n)\le 1/v$. Thus the sum over
$v>\sqrt X$ is bounded by
\[
 2\sum_{\substack{v>\sqrt X\\P^+(v)\le y}}\frac1v
 \le 2e^{-L/(2T)}\sum_{P^+(v)\le y}v^{-1+1/T}
 \ll TL^{-D/2}\ll L^{-A}.
\]
Here \eqref{eq:prod1} applies with its parameters $t=T$, $C=2$ and
exponent increment $1/T$, since $y\le e^{2T}$.

For $v\le\sqrt X$ put $R=\lfloor N/v\rfloor$. The event $V_y(n)=v$
means that $n=vw$ and $(w,Q)=1$, including at the primes dividing $v$.
Its count is $C(R)=\#\{1\le w\le R:(w,Q)=1\}$. Write $\omega(d)$
for the number of distinct prime factors of $d$. For $i\ge0$ form
the two partial sums
\[
 C_i(R)=\sum_{\substack{d\mid Q\\\omega(d)\le i}}
      (-1)^{\omega(d)}\left\lfloor\frac Rd\right\rfloor,
 \qquad
 P_i=\sum_{\substack{d\mid Q\\\omega(d)\le i}}\frac{(-1)^{\omega(d)}}d .
\]
Let $h=\lceil B\log L\rceil$. The Bonferroni inequalities put $C(R)$
between $C_{h-1}(R)$ and $C_h(R)$, with the even index giving the upper
bound. Indeed, an integer $w$ divisible by exactly $\ell>0$ primes of
$\mathcal Q$ contributes
$\sum_{j=0}^i(-1)^j\binom{\ell}{j}=(-1)^i\binom{\ell-1}{i}$,
where the binomial coefficient is zero for $i\ge\ell$.
For $\ell=0$ the contribution is one. Applying the same identity to
independent events of probabilities $1/p$ gives the corresponding
bounds $P_{h-1},P_h$ for $P$.

For either index each $d$ is at most $y^h$, so at most $y^h$ integer
parts have to be replaced. If $S=\sum_{p\in\mathcal Q}1/p$, then
\[
 |C_i(R)-RP_i|\le y^h,\qquad
 |P_h-P_{h-1}|=\sum_{\substack{d\mid Q\\\omega(d)=h}}\frac1d
 \le\frac{S^h}{h!}.
\]
Each product of $h$ distinct primes occurs $h!$ times in the expansion
of $S^h$. Comparing the upper and lower endpoints gives
$|C(R)-RP|\le y^h+RS^h/h!$. Since $|R-N/v|<1$, it follows that
\[
 \left|\frac{C(R)}N-\frac Pv\right|
 \le\frac{S^h}{vh!}+\frac{y^h+1}N .
\]
Mertens' estimate \cite[Theorem~2.7]{MVclassical} gives $S\le\log\log y+O(1)\le2\log L$.
Using $h!\ge(h/e)^h$ and the choices of $B,D$, we have
\begin{align*}
 \frac{S^h}{h!}
 &\le(2e/B)^h\le L^{-B\log(B/(2e))},\\
 \log(y^h)&\le\frac{L}{D}\left(B+\frac1{\log L}\right)\le L/8 .
\end{align*}
Summing the pointwise bound over $v\le\sqrt X$ now costs at most
$(1+L)L^{-B\log(B/(2e))}+O(X^{-3/8})$. Together with the large-$v$
estimate this proves the lemma.
\end{proof}

\subsection{Preserving the minimum above three}
We return to base two. A fixed odd factor $D_*$ is included in the
next argument so that we can later condition on a specific value of the
small part. We impose \eqref{eq:dom} only on the remaining random integer.

\begin{lemma}\label[lemma]{lem:three}
Assume \eqref{eq:quant} for a fixed $0<\eta<1/4$.
For every law satisfying \eqref{eq:dom} and all sufficiently large $T$,
\begin{equation}\label{eq:trunc}
 \Prob\{\max(3,M(n))\ne\max(3,M(V_{e^T}(n)))\}
 \ll_\eta\frac{\log T}T .
\end{equation}
The bound also holds for the event
$\{\max(3,\Mcal)\ne\max(3,M(U_{e^T}))\}$.
For any fixed odd $D_*\ge1$, one may replace $n$ and $V_{e^T}(n)$
inside the two occurrences of $M$ in \eqref{eq:trunc} by $D_*n$ and
$D_*V_{e^T}(n)$, respectively, for $T$ sufficiently large in terms
of $D_*,\eta$.
\end{lemma}

\begin{proof}
Let $N_\eta(u)$ count the primes in \eqref{eq:quant} up to $u$ and
put $Y=e^T$. Since $N_\eta(u)/u\to0$, partial summation gives
\begin{align*}
 \sum_{\substack{p>Y\\\ord_p(2)\le p^{3/4+\eta}}}\frac1p
 &= -\frac{N_\eta(Y)}Y+\int_Y^\infty\frac{N_\eta(u)}{u^2}\,du\\
 &\ll_\eta\int_T^\infty\frac{\log v}{v^2}\,dv
 =\frac{1+\log T}{T},
\end{align*}
where $v=\log u$. By \eqref{eq:dom} this bounds the probability that
one of these primes divides $n$.

For $t=2^jT$, $j\ge0$, apply \cref{lem:gcd} with $a=\eta/4$,
$C=2$ and $y=e^{2t}$. The total exceptional probability is
\[
 \ll_\eta\sum_{j\ge0}e^{-c_\eta 2^jT}
 \le \frac{e^{-c_\eta T}}{1-e^{-c_\eta T}} .
\]
On the complement of both exceptions, each prime $p>Y$ dividing $n$
occurs once. Adjoin them in increasing order, starting from
$D_*V_Y(n)$. Just before adjoining $p\in(e^t,e^{2t}]$ write the
modulus as $D_*m$ and put $v=V_{e^{2t}}(n/p)$. Then $m\mid v$.
Any exponent which gives $1$ modulo $D_*v$ does so modulo $D_*m$.
In particular $u_{D_*m}\mid\varphi(D_*v)$. Even when $D_*$ and $v$
share primes,
\[
 \frac{\varphi(D_*v)}{\varphi(v)}
 =D_*\prod_{\substack{q\mid D_*\\q\nmid v}}(1-1/q)
\]
is an integer at most $D_*$. Since $\ord_p(2)\mid p-1$,
\[
 \gcd(\ord_p(2),u_{D_*m})
 \le D_*\,\gcd(p-1,\varphi(v))
 \le D_* p^{\eta/4}\le p^{\eta/2}
\]
once $e^{\eta T/4}\ge D_*$. Taking also $Y>D_*$ ensures
$p\nmid D_*m$. The lifting subgroup thus has order
$>p^{3/4+\eta}/p^{\eta/2}=p^{3/4+\eta/2}$. By
\cref{lem:fourier}(ii) all lengths at least three are available.
Now \cref{lem:lift} and divisibility give
\[
 M(D_*m)\le M(D_*mp)\le\max(3,M(D_*m)).
\]
Taking the maximum with three makes the endpoints equal. Iterating
and removing the power of two proves the finite assertions.

Finally use $D_*=1$ and $n=U_Z$, $Z\ge Y$. We have $V_Y(U_Z)=U_Y$.
The events that $\max(3,M(U_Z))$ exceeds $\max(3,M(U_Y))$ increase
to the discrepancy event for $\Mcal$ by \cref{lem:infinite}. Continuity
of probability from below gives the claimed bound.
\end{proof}

\subsection{Contribution of weights one and two}
The preceding comparison discards the distinction between weights
one, two and three. To recover it we use an unconditional count of
the odd parts of the integers of weight two. Recall that
\[
 G(x)=\#\{d\in\N:1<d\le x,\ d\mid 2^m+1\text{ for some }m\in\N\}.
\]
The coprime pair $(2,1)$ satisfies the hypotheses of Moree's
Theorem~5. Its specialization \cite[p.~210, (16)]{Moree} has the factor
$x/\log x$ and the successive powers of $\log x$ inside the parentheses
have exponents $1/3$, $7/24$, $1/(3\cdot2^i)$ for $i\ge3$.
Thus with the $\mathfrak c_i,\beta_i$ of \cref{thm:rate}, for every fixed
integer $s\ge1$,
\begin{equation}\label{eq:moree}
 G(x)=x\left(\sum_{i=1}^s \mathfrak c_i(\log x)^{-\beta_i}
       +O_s((\log x)^{-\beta_{s+1}})\right).
\end{equation}
For $s\ge3$ take $t=s-3$ in Moree's formula. For $s=1,2$ use
$t=0$ and absorb the terms after the $s$th into the first omitted
order, since $\beta_i$ increases strictly.

\begin{lemma}\label[lemma]{lem:low}
Unconditionally, for every fixed integer $s\ge1$,
\[
 \Prob_X(M(n)=2)=2\sum_{i=1}^s \mathfrak c_i(\log X)^{-\beta_i}
       +O_s((\log X)^{-\beta_{s+1}}).
\]
The same estimate holds for the proportion in the $j$th odd dyadic
block with $X=2^j$.
\end{lemma}

\begin{proof}
A positive multiple has weight one precisely when it is a power of
two. Thus $M(n)=1$ exactly for powers of two. Write $n=2^a d$ with
$d>1$ odd. A multiple of weight two has the form $2^w(2^m+1)$,
$m\ge1$, so cancellation of $2^w$ modulo $d$ forces $d\mid 2^m+1$.
Conversely $2^a(2^m+1)$ is a multiple of $n$ of weight two under
this condition. All the integers counted by $G$ are odd. Uniqueness
of the odd part therefore gives
\[
 \#\{n\le X:M(n)=2\}=\sum_{a\ge0}G(X/2^a).
\]
Put $L=\log X$ and $a_0=\lfloor L/(2\log 2)\rfloor$. The tail
$a>a_0$ contributes at most $X2^{-a_0}\le 2\sqrt X$. For
$0\le a\le a_0$, the interval from $L-a\log 2$ to $L$ lies in
$[L/2,L]$. For each $\beta>0$ the mean value theorem gives
\[
 \big|(L-a\log 2)^{-\beta}-L^{-\beta}\big|
 \le \beta a(\log 2)(L/2)^{-\beta-1}.
\]
Since $\sum_{a=0}^{a_0}2^{-a}=2-2^{-a_0}$ and
$\sum_{a\ge0}a2^{-a}=2$, inserting \eqref{eq:moree} yields
\begin{align*}
 \frac1X\sum_{a\ge0}G(X/2^a)
 &=2\sum_{i=1}^s \mathfrak c_iL^{-\beta_i}
   +O_s\bigl(X^{-1/2}+L^{-1-\beta_1}+L^{-\beta_{s+1}}\bigr).
\end{align*}
Here the remainder in \eqref{eq:moree} is uniform for
$X/2^a\ge\sqrt X$. Changing the denominator to $\lfloor X\rfloor$
costs $O(1/X)$, and $\beta_{s+1}<1$ absorbs the additional errors.

For $X=2^j$, $j\ge2$, both endpoints $X/2,X$ are even, so the odd
block contains exactly $G(X)-G(X/2)$ such integers among its $X/4$
members. Its proportion is
\[
 \sum_{i=1}^s \mathfrak c_i\bigl(4L^{-\beta_i}
            -2(L-\log 2)^{-\beta_i}\bigr)+O_s(L^{-\beta_{s+1}}).
\]
The same derivative bound with $a=1$ gives the result.
\end{proof}

\subsection{From bounded comparisons to moments}
To transfer the moment estimate to odd blocks we use a subtraction
formula. Its uniformity in the test function will also give the
total variation bounds on these blocks.

\begin{lemma}\label[lemma]{lem:oddtransfer}
For a function $f$ on $\N$ satisfying $f(2n)=f(n)$ write
$S_f(u)=\sum_{1\le n\le u}f(n)$. For $X=2^j$, $j\ge2$, the odd mean equals
\begin{equation}\label{eq:oddtransfer}
 \frac4X\bigl(S_f(X-1)-2S_f(X/2-1)+S_f(X/4-1)\bigr).
\end{equation}
If $\E_u f=\ell+O(R(u))$ with $R(X/2^i-1)\ll R(X)$ for
$i=0,1,2$ as $j\to\infty$, this mean is $\ell+O(R(X))$.
Uniformity in $f$ is preserved.
\end{lemma}

\begin{proof}
The even terms of $[X/2,X)$ sum to $S_f(X/2-1)-S_f(X/4-1)$.
Subtracting this from $S_f(X-1)-S_f(X/2-1)$ and dividing by the number
$X/4$ of odd terms gives \eqref{eq:oddtransfer}. For large $j$,
\[
 S_f(X/2^i-1)=(X/2^i-1)\E_{X/2^i-1}f=(X/2^i-1)(\ell+O(R(X))).
\]
The coefficient of $\ell$ after substitution is
$\frac4X((X-1)-2(X/2-1)+(X/4-1))=1$.
The three errors total $O(R(X))$ with an absolute multiplier.
\end{proof}

\begin{proof}[Proof of the expansions in \cref{thm:rate}]
Assume \eqref{eq:quant} and take $A=10$, $B=90$, $D=1000$ in
\cref{lem:approx}. We first prove, with $G_r(v)=\max(3,M(v))^r$,
\begin{equation}\label{eq:fast}
 \E_XG_r(n)=L_r+O_{r,\eta}\bigl(L^{-1}(\log L)^{2r+2}\bigr).
\end{equation}
Let $H=(\log L)^2>3$ and $f_H(u)=\min(\max(3,u),H)^r$.
For $U=M(n),M(V_y(n)),M(U_y)$ or $\Mcal$, the tail in
\cref{thm:tail} applies by divisibility and \cref{lem:infinite}.
In particular $\E U^{2r}\ll_r1$ with the corresponding law for
each $U$. Cauchy--Schwarz gives
\begin{align*}
 0\le \E\bigl(\max(3,U)^r-f_H(U)\bigr)
 &\le (\E U^{2r})^{1/2}\Prob(U>H)^{1/2}\\
 &\ll_r\exp(-c\sqrt{H\log(2H)})\ll_r L^{-10}.
\end{align*}
The last comparison uses $\sqrt{H\log(2H)}/\log L=\sqrt{\log(2H)}
\to\infty$.

In the joint laws of \cref{lem:three}, the difference of two test
values vanishes when the two maxima agree and is at most $H^r$
otherwise. For the middle comparison sum over the possible values
$v$ of the two small parts. We obtain
\begin{align*}
 |\E_X f_H(M(n))-\E f_H(\Mcal)|
 &\le H^r\Prob_X\{\max(3,M(n))\ne\max(3,M(V_y(n)))\}\\
 &\quad +\sum_{v\ge1}f_H(M(v))
             |\Prob_X(V_y(n)=v)-\Prob(U_y=v)|\\
 &\quad +H^r\Prob\{\max(3,M(U_y))\ne\max(3,\Mcal)\}\\
 &\ll_\eta H^r\bigl((\log T)/T+L^{-10}\bigr).
\end{align*}
Now $\log T\le\log L$ and $1/T=1000(\log L)/L$.
Also $\Prob(\Mcal>2)=d_2=1$, so the untruncated model expectation
is $\E\Mcal^r=L_r$. This proves \eqref{eq:fast}. Formula
\eqref{eq:oddtransfer} gives the same error for the odd means of
$G_r$, since $G_r(2n)=G_r(n)$ and $\log(X/2^i-1)=L+O(1)$.

Finally,
\[
 G_r(n)-M(n)^r=(3^r-2^r)\ind_{\{M(n)=2\}}
                   +(3^r-1)\ind_{\{M(n)=1\}}.
\]
The second indicator has mean $(1+\lfloor L/\log 2\rfloor)/
\lfloor X\rfloor$ and vanishes on odd blocks for $j\ge2$.
Subtracting $A_r(X)$ from $L_r$ and using \eqref{eq:fast} gives
\[
 L_r-A_r(X)=(3^r-2^r)\Prob_X(M(n)=2)
       +O_{r,\eta}\bigl(L^{-1}(\log L)^{2r+2}+L/X\bigr).
\]
The corresponding identity holds for odd means with the relevant
block proportion. For fixed $s$ we have
$L^{\beta_{s+1}-1}(\log L)^{2r+2}\to0$ because $\beta_{s+1}<1$.
Thus \cref{lem:low} gives \eqref{eq:rate} in both cases.
Taking $s=1$ gives a positive leading coefficient
$2(3^r-2^r)\mathfrak c_1$, and the error is of strictly smaller order.
\end{proof}

\subsection{Positive masses}
To force an exact value we first prescribe the small part. Its
probability depends on the cutoff, so we estimate the chance that a
later prime changes the value under the conditional law.

\begin{lemma}\label[lemma]{lem:binaryseed}
For $k\ge2$ put $D_k=2^k-1$. Then $M(D_k)=k$.
For $Y>D_k$, the event $U_Y=D_k$ has probability
\[
 \frac1{D_k}\prod_{2<p\le Y}(1-1/p)>0 .
\]
Conditionally on this event, $R_Z=\prod_{Y<p\le Z}p^{Z_p}$ satisfies
\eqref{eq:dom}, uniformly for $Z\ge Y$, and $U_Z=D_k R_Z$.
\end{lemma}

\begin{proof}
The weight is given by \cref{lem:binarymersenne}.
The probability formula follows by multiplying
$(1-1/p)p^{-v_p(D_k)}$ over $2<p\le Y$. Conditioning leaves the
independent $Z_p$ for $p>Y$ unchanged. If $d$ has a prime factor
outside $(Y,Z]$, then $d\nmid R_Z$. Otherwise the conditional
probability of $d\mid R_Z$ is $\prod_{p\mid d}\Prob(Z_p\ge v_p(d))
=\prod_{p\mid d}p^{-v_p(d)}=1/d$.
\end{proof}

\begin{proof}[Proof of the conditional support assertion in \cref{thm:rate}]
Fix $k\ge3$ and condition as in \cref{lem:binaryseed} with $Y=e^T>D_k$.
Apply \cref{lem:three} to $n=R_Z$ with $D_*=D_k$. Since
$V_Y(R_Z)=1$, the starting maximum is $\max(3,M(D_k))=k$.
Also $M(D_kR_Z)\ge k$ by divisibility. Hence
\[
 \Prob(M(U_Z)>k\mid U_Y=D_k)\ll_{\eta,k}\frac{\log T}T .
\]
Take $T$ large enough to make this at most $1/2$ uniformly in $Z$.
The events $M(U_Z)=k$ decrease under the condition, and their
intersection is $\{\Mcal=k\}$. Therefore
$\Prob(\Mcal=k)\ge\Prob(U_Y=D_k)/2>0$.
Estimate \eqref{eq:quant} implies \eqref{eq:orders} by
\cref{prop:external}. Thus \cref{thm:nat} supplies the natural densities
of the tails at $k-1,k$ when these indices are at least three.
At index two the density is one by \cref{lem:low} and the count of
powers of two. Their difference is
$d_{k-1}-d_k=\Prob(\Mcal=k)$ by \cref{lem:infinite}.
For $k\ge6$, \cref{sec:six} gives a separate unconditional proof.
\end{proof}

\subsection{A quantitative consequence without an order hypothesis}
At sufficiently high weights the unconditional prime removal estimate
already suffices. We isolate the comparison used here and at the
sharper thresholds in the next section.

For random variables $U,V$ write
$d_{\rm TV}(U,V)=\sup_{\mathcal B}|\Prob(U\in\mathcal B)-
\Prob(V\in\mathcal B)|$, with the supremum over measurable sets.
For $s\in\N$ let $T_s(v)=\max(s,M(v))$.

\begin{lemma}\label[lemma]{lem:tvtransfer}
Suppose that, under every law satisfying \eqref{eq:dom},
\[
 \Prob(T_s(n)\ne T_s(V_{e^T}(n)))\le \epsilon_s(T)
\]
for all sufficiently large $T$. Fix $A>0$. Choose $B,D$ in \cref{lem:approx}
as functions of $A$ alone and take $L,T$ as there. Then
\begin{equation}\label{eq:tvtransfer}
 d_{\rm TV}(T_s(n),\max(s,\Mcal))
 \le 2\epsilon_s(T)+O_A(L^{-A}),\qquad n\sim\Prob_X .
\end{equation}
\end{lemma}

\begin{proof}
Set $y=e^T$. For $Z\ge y$ the hypothesis applies to $n=U_Z$,
with $V_y(U_Z)=U_y$. As $Z$ increases the events
$\{T_s(U_Z)>T_s(U_y)\}$ increase to
$\{\max(s,\Mcal)>T_s(U_y)\}$, since $M(U_Z)$ increases to $\Mcal$.
Thus the latter event has probability at most $\epsilon_s(T)$.
For any coupled variables $U,V$ and any set $\mathcal B$, we have
$|\ind_{\{U\in\mathcal B\}}-\ind_{\{V\in\mathcal B\}}|
\le\ind_{\{U\ne V\}}$. Using this in the two couplings gives
\begin{align*}
 &\big|\Prob_X(T_s(n)\in\mathcal B)
             -\Prob(\max(s,\Mcal)\in\mathcal B)\big|\\
 &\qquad\le 2\epsilon_s(T)
   +\sum_{v:\,T_s(v)\in\mathcal B}
         |\Prob_X(V_y(n)=v)-\Prob(U_y=v)|.
\end{align*}
Enlarge the sum to all $v\ge1$, apply \cref{lem:approx} and take
the supremum over $\mathcal B$.
\end{proof}

\begin{corollary}\label[corollary]{cor:high}
Let $K_0$ be as in \cref{lem:fourier}, enlarged to be at least $5$.
For every fixed $A>0$ and $X\ge3$,
\[
 \sup_{k\ge K_0}
 \bigl|\Prob_X(M(n)>k)-d_k\bigr|\ll_A(\log X)^{-A}.
\]
The analogous estimate for odd blocks holds with $X=2^j$.
\end{corollary}

\begin{proof}
Since $V_{e^T}(n)\mid n$, a change in $T_{K_0}$ means exactly that
$M(n)>\max(K_0,M(V_{e^T}(n)))$. By \cref{prop:smooth} the probability
is $\ll e^{-cT}$. We have $T/\log L=L/(D(\log L)^2)\to\infty$,
so $e^{-cT}\ll_A L^{-A}$. In \eqref{eq:tvtransfer} choose
$\mathcal B=(k,\infty)$ for any $k\ge K_0$. The two probabilities
are $\Prob_X(M(n)>k)$ and $d_k$, and the bound is independent of
$k$. Apply \eqref{eq:oddtransfer} to the same indicators to obtain the
block estimate. Enlarging the constant handles bounded $X$.
\end{proof}

%% file: sections/s10.tex
\section{Unconditional estimates at six and seven terms}\label{sec:six}

The threshold in \cref{cor:high} came from a bound on individual
exponential sums. A sixth moment simultaneously controls six sums
over independently prescribed cosets. At length six the argument
works when the order of the lifting subgroup exceeds $\sqrt p$
by a logarithmic factor. A seventh summand allows the subgroup order to fall below
$\sqrt p$ by a fixed power of $p$. This difference accounts for
the two rates below.

\begin{theorem}\label{thm:six}
There is an absolute $\gamma>0$ such that, for $X\ge3$,
\begin{align}
 \sup_{k\ge6}|\Prob_X(E_k)-d_k|&\ll(\log X)^{-\gamma},
 \label{eq:sixrate}\\
 \sup_{k\ge7}|\Prob_X(E_k)-d_k|&\ll_A(\log X)^{-A}
 \quad\text{for every fixed } A>0.\label{eq:sevenrate}
\end{align}
The same bounds hold on the odd dyadic blocks with $X=2^j$.
For every integer $k\ge6$ the set $\{n:M(n)=k\}$ has positive
natural density. Moreover, under the respective laws of $n$ and
the independent valuations, the total variation distance between
$\max(M(n),6)$ and $\max(\Mcal,6)$ is $O((\log X)^{-\gamma})$.
For $\max(M(n),7)$ and $\max(\Mcal,7)$ the distance is
$O_A((\log X)^{-A})$.
\end{theorem}

\subsection{A sixth moment for prescribed cosets}
The exponents of the sum modulo the old modulus determine the
cosets separately. To control these different cosets we first count
additive relations within one subgroup and then apply H\"older's
inequality to the different dilates of its exponential sum.

\begin{lemma}\label[lemma]{lem:sixcosets}
Let $H\subseteq\F_p^\times$ be a multiplicative subgroup of order
$h$. For all sufficiently large $p$, condition \eqref{eq:cosets}
holds for every $k\ge6$ if $h\ge\sqrt p(\log p)^2$.
For each fixed $\eps>0$ and all sufficiently large $p$ in terms of
$\eps$, it holds for every $k\ge7$ if $h\ge p^{7/15+\eps}$.
\end{lemma}

\begin{proof}
Put $S(t)=\sum_{v\in H}e_p(tv)$ and
$B(H)=\sum_{t\in\F_p^\times}|S(t)|^6$. Write $T_3(H)$ for the number
of ordered sextuples in $H^6$ with $x_1+x_2+x_3=x_4+x_5+x_6$.
Expanding $S(t)^3\overline{S(t)}^3$ and summing over all $t$ gives
$p$ for each such sextuple and zero for the others. Since $S(0)=h$,
\begin{equation}\label{eq:sixmoment}
 B(H)=pT_3(H)-h^6 .
\end{equation}

We give the subgroup reduction of \cite[Lemma~4.1]{MRSS}, keeping
track of the leading coefficient in \eqref{eq:sixmoment}. Let
$r(s,g)$ count ordered triples in $H^3$ of sum $s\in\F_p$ and
product $g\in H$. Cauchy--Schwarz gives
\[
 T_3(H)=\sum_{s\in\F_p}\left(\sum_{g\in H}r(s,g)\right)^2
       \le h\sum_{s\in\F_p}\sum_{g\in H}r(s,g)^2 .
\]
The right side equals the number of ordered collinear triples
$(x,u),(y,v),(z,w)$ in $H\times H$, allowing coincidences.
Indeed, the determinant condition is
\[
 xv+yw+zu=xw+yu+zv.
\]
The product of either triple of summands is $xyzuvw$. Conversely,
given triples $(A_1,A_2,A_3)$ and $(B_1,B_2,B_3)$ in $H^3$
with equal sums and products, choose $x\in H$ arbitrarily and set
\[
 v=A_1/x,\qquad w=B_1/x,\qquad y=A_2/w,\qquad
 u=B_2/y,\qquad z=A_3/u .
\]
Each value lies in $H$ and $zv=A_1A_2A_3/(B_1B_2)=B_3$.
Thus there are exactly $h$ preimages of each pair counted by the
sum of squares.

Let $C(H)$ count the same triples with $x\ne z$ and $u\ne w$.
The determinant condition then reads
$(x-y)/(x-z)=(u-v)/(u-w)$, as in
\cite[(1.5), with both parameters equal to one]{MSScol}.
If $x=z$ the condition becomes $(x-y)(u-w)=0$.
Thus either $x=y=z$ or the first and third points coincide,
each giving at most $h^4$ choices. Interchanging the coordinates
gives the same bound when $u=w$. Hence $T_3(H)\le C(H)+4h^4$.
By the collinearity estimate of Macourt, Shkredov and Shparlinski
\cite[Theorem~1.2]{MSScol}, also stated in
\cite[Theorem~6.2]{MRSS},
\[
 C(H)-\frac{h^6}{p}\ll
 \begin{cases}
 h^4\log p,&h<\sqrt p\log p,\\
 h^5/\sqrt p,&\sqrt p\log p\le h<p^{2/3},\\
 \sqrt p\,h^{7/2},&h>p^{2/3}.
 \end{cases}
\]
The upper breakpoint $p^{2/3}$ cannot be an integer for prime $p$.
The extra $h^4$ is absorbed throughout, since $h/\sqrt p\ge1$ in
the middle range and $\sqrt{p/h}\ge1$ in the last.
Combining with \eqref{eq:sixmoment} cancels the term $h^6$ and yields
\begin{equation}\label{eq:sixranges}
 B(H)\ll
 \begin{cases}
 p h^4\log p,&h<\sqrt p\log p,\\
 \sqrt p\,h^5,&\sqrt p\log p\le h<p^{2/3},\\
 p^{3/2}h^{7/2},&h>p^{2/3}.
 \end{cases}
\end{equation}

For any $k\ge6$ and $a_1,\ldots,a_k\in\F_p^\times$ let $N$ count
ordered zero sums with the $i$th term in $a_iH$. Orthogonality gives
\[
 N=\frac{h^k}{p}+\frac1p\sum_{t\ne0}\prod_{i=1}^k S(a_it).
\]
Let $S_*=\max_{t\ne0}|S(t)|\le h$. By H\"older's inequality,
\begin{align*}
 |pN-h^k|
 &\le S_*^{\,k-6}\sum_{t\ne0}\prod_{i=1}^6 |S(a_it)|\\
 &\le S_*^{\,k-6}\prod_{i=1}^6
             \left(\sum_{t\ne0}|S(a_it)|^6\right)^{1/6}
 =S_*^{\,k-6} B(H),
\end{align*}
since each map $t\mapsto a_it$ permutes the nonzero frequencies.
Therefore
\begin{equation}\label{eq:holdercosets}
 \left|\frac{pN}{h^k}-1\right|
 \le\frac{B(H)}{h^6}\left(\frac{S_*}{h}\right)^{k-6}.
\end{equation}
For $h\ge\sqrt p(\log p)^2$ the middle range of
\eqref{eq:sixranges} gives $B(H)/h^6\ll\sqrt p/h\le(\log p)^{-2}$.
The last range gives $B(H)/h^6\ll p^{3/2}/h^{5/2}\le p^{-1/6}$.
Thus the relative error is less than one for large $p$, which
forces $N>0$ uniformly in the cosets and in $k\ge6$.

Suppose instead that $h<\sqrt p(\log p)^2$. For large $p$ this is
below $p^{2/3}$, and both applicable bounds in \eqref{eq:sixranges}
give $B(H)\ll p h^4(\log p)^2$. For $u\in H$ we have $S(tu)=S(t)$
by the substitution $v\mapsto uv$. A maximizing nonzero frequency
therefore contributes together with its coset, giving $hS_*^6\le B(H)$.
For $k\ge7$ retain one factor $S_*/h$ in \eqref{eq:holdercosets}
and bound all remaining such factors by one. We find
\begin{align*}
 \left|\frac{pN}{h^k}-1\right|
 &\le \frac{B(H)}{h^7}\left(\frac{B(H)}h\right)^{1/6}
 \ll \frac{p^{7/6}(\log p)^{7/3}}{h^{5/2}}\\
 &\le p^{-5\eps/2}(\log p)^{7/3}
 \qquad (h\ge p^{7/15+\eps}),
\end{align*}
because $(5/2)(7/15)=7/6$. This tends to zero and again gives $N>0$.
\end{proof}

\subsection{Orders near the square root}
Pappalardi \cite{PapOrd} studied the orders of reductions of finitely
generated subgroups of $\mathbb Q^*$ by counting divisors of $p-1$
in short intervals. We need a summable exceptional set for a fixed
base. We derive the required rate from Ford's bounds for shifted
primes, so the exponent in this step is explicit.

\begin{lemma}\label[lemma]{lem:fordorder}
For fixed $b\ge2$ let $\mathcal P_b^*$ consist of primes $p\nmid b$
such that $\ord_p(b)\le\sqrt p\exp(\sqrt{\log p})$. Set
\[
 \delta_F=1-\frac{1+\log\log 2}{\log 2}>0,\qquad
 \nu=\delta_F/2 .
\]
Then for $x\ge3$ and $T\ge1$,
\[
 \#\{p\le x:p\in\mathcal P_b^*\}\ll_b\frac{x}{(\log x)^{1+\nu}},
 \qquad
 \sum_{\substack{p>e^T\\p\in\mathcal P_b^*}}\frac1p\ll_b T^{-\nu}.
\]
\end{lemma}

\begin{proof}
Write $\ell=\log x$ and put
$y=\sqrt x\exp(-\sqrt\ell)$, $z=\sqrt x\exp(\sqrt\ell)$.
For $p\le x$ in $\mathcal P_b^*$, the order is at most $z$.
Every prime of order at most $y$ divides the positive integer
$\prod_{1\le j\le y}(b^j-1)$. Consequently their number is at most
\[
 \frac1{\log 2}\sum_{1\le j\le y}\log(b^j-1)
 \le\frac{\log b}{\log 2}\sum_{1\le j\le y}j
 \ll_b x e^{-2\sqrt\ell}.
\]

For each remaining prime the divisor $\ord_p(b)$ of $p-1$ lies in
$(y,z]$. Write $H(x,y,z)$ for the number of positive integers at most
$x$ with such a divisor. For large $x$ we have
\[
 100\le y\le\sqrt x,\qquad y+(\log y)^{2/3}\le 2y\le z\le y^2\le x,
\]
where $z\le y^2$ follows from $3\sqrt\ell\le\ell/2$.
Ford's shifted-prime estimate \cite[Theorem~6]{FordDiv} with shift
$-1$ bounds the number of these $p$ by $O(H(x,y,z)/\log x)$, since
$p-1\le x$. For the applicable range of \cite[Theorem~1(v)]{FordDiv}
put
\[
 u=\frac{\log(z/y)}{\log y}
   =\frac{2\sqrt\ell}{\ell/2-\sqrt\ell}\asymp\ell^{-1/2}.
\]
That estimate gives
\[
 H(x,y,z)\ll x\,u^{\delta_F}(\log(2/u))^{-3/2}
          \ll x\ell^{-\delta_F/2}.
\]
Since $1+\log\log 2>0$ and $\log v<v-1$ at $v=\log 2$,
we have $0<\delta_F<1$. Both ranges of orders now give the first bound.
Writing $N_b^*(x)$ for the counting function on its left, partial
summation and $N_b^*(x)/x\to0$ give
\[
 \sum_{\substack{p>e^T\\p\in\mathcal P_b^*}}\frac1p
 \le\int_{e^T}^\infty\frac{N_b^*(v)}{v^2}\,dv
 \ll_b\int_T^\infty w^{-1-\nu}\,dw
 =\frac{T^{-\nu}}{\nu}.\qedhere
\]
\end{proof}

\subsection{Controlling the common divisor on a smaller scale}
The gain $\exp(\sqrt{\log p})$ in the order would be lost if we
divided it by a fixed power of $p$. We therefore adjust the bound in
\cref{lem:gcd} to the scale of this gain.

\begin{lemma}\label[lemma]{lem:subpower}
Fix $\lambda>0$ and $D>0$. Under \eqref{eq:dom}, for sufficiently
large $t$, outside an event of probability $O_{\lambda,D}(t^{-D})$,
every prime $p\mid n$ in $(e^t,e^{2t}]$ satisfies
\[
 p^2\nmid n,\qquad
 \gcd(p-1,\varphi(V_{e^{2t}}(n/p)))\le\exp(\lambda\sqrt t).
\]
The bound is uniform in $b$.
\end{lemma}

\begin{proof}
The union bound for repeated primes is $\sum_{j>e^t}j^{-2}\ll e^{-t}$.
Put $R=\exp(\lambda\sqrt t/2)$ and $Z=t^2$.
If the common divisor exceeds $R^2$, its part supported on primes
at most $Z$ or its complementary part must exceed $R$.
In the first case $p-1$ has a divisor $d>R$ with $P^+(d)\le Z$.
With $\sigma=1/\log Z$, \eqref{eq:dom} and \eqref{eq:cong} bound
the probability by
\begin{align*}
 (1+2t)\sum_{\substack{d>R\\P^+(d)\le Z}}\frac1d
 &\le (1+2t)R^{-\sigma}\sum_{P^+(d)\le Z}d^{-1+\sigma}\\
 &\ll t\log Z\exp\!\left(-\frac{\lambda\sqrt t}{2\log Z}\right).
\end{align*}
For the last estimate apply \eqref{eq:prod1} with its parameter
$t$ replaced by $(\log Z)/2$, $C=2$ and $D=1/2$.

In the second case set $v=V_{e^{2t}}(n/p)$. The sum in
\eqref{eq:roughsum} counts all possibilities for $pv\mid n$
and a divisor $d>R$ of $\varphi(v)$ with $P^-(d)>Z$ and $d\mid p-1$.
The inner sum there satisfies
\begin{align*}
 \sum_{\substack{d\mid\varphi(v)\\P^-(d)>Z,\ d>R}}\frac1d
 &\le R^{-1/2}\prod_{\substack{q\mid\varphi(v)\\q>Z}}
                     (1-q^{-1/2})^{-1}\\
 &\le R^{-1/2}v^{2/(t\log 2)} .
\end{align*}
Indeed each logarithm in the product is at most $2/t$ and there are
at most $(\log v)/\log 2$ of them. Thus by \eqref{eq:prod1} this
probability is at most
\[
 (1+2t)R^{-1/2}\sum_{P^+(v)\le e^{2t}}v^{-1+2/(t\log 2)}
 \ll t^2 e^{-\lambda\sqrt t/4}.
\]
Both bounds are $O_{\lambda,D}(t^{-D})$, since
$\sqrt t/(\log t)^2\to\infty$.
\end{proof}

\subsection{Successive prime factors and the limiting laws}
We combine the two arithmetic estimates before applying the
coset lemma. This separates the event on which all the subgroups
are large from the representations chosen at successive steps.

\begin{lemma}\label[lemma]{lem:sixsteps}
Fix $b\ge2$ and $D\ge1$ coprime to $b$. Under \eqref{eq:dom},
start from $D V_{e^T}(n)$ and adjoin the prime factors $p>e^T$ of
$n$ in increasing order. Write $m$ for the modulus just before a
step and $h=\ord_p(b)/\gcd(\ord_p(b),u_m)$. For sufficiently large
$T$ the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Outside an event of probability $O_{b,D}(T^{-\nu})$ all these
primes occur once and $h>\sqrt p(\log p)^2$ at every step.
\item Outside an event of probability $O_{b,D}(e^{-cT})$ for some
absolute $c>0$ all these primes occur once and $h>p^{12/25}$ at
every step.
\end{enumerate}
Here $\nu$ is as in \cref{lem:fordorder}.
\end{lemma}

\begin{proof}
Take $e^T>\max(b,D)$ and use the blocks $(e^t,e^{2t}]$ with
$t=2^jT$, $j\ge0$. For part (i) exclude integers divisible by
a prime from $\mathcal P_b^*$ above $e^T$, at cost $O_b(T^{-\nu})$
by \eqref{eq:dom} and \cref{lem:fordorder}. Apply
\cref{lem:subpower} with $\lambda=1/4$ and decay exponent $2$.
The sum of the block probabilities is
$\ll T^{-2}\sum_{j\ge0}4^{-j}\ll T^{-2}$, which is $O(T^{-\nu})$.

For a remaining prime $p$ in its block, write $v=V_{e^{2t}}(n/p)$.
Then $m\mid Dv$, so $u_m\mid\varphi(Dv)$ by Euler's theorem.
The integer $\varphi(Dv)/\varphi(v)$ is at most $D$ by the product
formula $\varphi(Dv)/\varphi(v)=D\prod_{q\mid D,\,q\nmid v}(1-1/q)$.
Hence
\[
 \gcd(\ord_p(b),u_m)\le D\gcd(p-1,\varphi(v))
 \le D e^{\sqrt t/4}\le e^{\sqrt{\log p}/2},
\]
where $\log D\le\sqrt T/4$ suffices. Therefore
\[
 h>\sqrt p\,e^{\sqrt{\log p}/2}>\sqrt p(\log p)^2
\]
for large $T$, since $\sqrt{\log p}/2>2\log\log p$ eventually.

For (ii) apply \cref{lem:small} with $\rho=49/100$ and
\cref{lem:gcd} with $a=1/200$, $C=2$ and $y=e^{2t}$. The union
of the block exceptions has probability
$\ll_b\sum_{j\ge0}e^{-c2^jT}\ll_b e^{-cT}$. The same argument
gives
\[
 \gcd(\ord_p(b),u_m)\le D p^{1/200}\le p^{1/100},
 \qquad h>p^{49/100-1/100}=p^{12/25}
\]
when $D\le e^{T/200}$. Both block estimates exclude repeated primes
as required.
\end{proof}

\begin{proof}[Proof of \cref{thm:six}]
Take $b=2$ and $D=1$ in \cref{lem:sixsteps}. On the event of
part (i), \cref{lem:sixcosets} applies to every step with threshold
$s=6$. On the event of part (ii) it applies with $s=7$ because
$12/25-7/15=1/75>0$. For the appropriate threshold $s$ we obtain
\[
 M(m)\le M(mp)\le\max(s,M(m)),\qquad
 T_s(mp)=T_s(m),
\]
using divisibility, \cref{lem:lift} and $T_s(v)=\max(s,M(v))$.
After all the steps the modulus is the odd part of $n$, which has
weight $M(n)$. Thus
\begin{equation}\label{eq:sixcoupling}
 \Prob\{T_s(n)\ne T_s(V_{e^T}(n))\}
 \ll
 \begin{cases}
 T^{-\nu},&s=6,\\
 e^{-cT},&s=7.
 \end{cases}
\end{equation}

For $s=6$ use \cref{lem:tvtransfer} with $L=\log X$,
$T=L/(1000\log L)$ and $A=10$. The distance is
\[
 \ll T^{-\nu}+L^{-10}
 \ll L^{-\nu}(\log L)^\nu+L^{-10}\ll L^{-\nu/2}.
\]
For $s=7$ choose the constants in \cref{lem:approx} for the
prescribed $A$. Since $T/\log L\to\infty$, the distance is
$\ll_A e^{-cT}+L^{-A}\ll_A L^{-A}$. These bounds give
\eqref{eq:sixrate} and \eqref{eq:sevenrate} by taking the sets
$(k,\infty)$ with $k\ge s$. For the odd blocks use
\eqref{eq:oddtransfer} with
$f(v)=\ind_{\{T_s(v)\in\mathcal B\}}$ for each set $\mathcal B$ of
integers. The constants are independent of $\mathcal B$, so the
total variation bounds transfer as well. Bounded $X$ is covered by
increasing the implied constants.

It remains to prove positivity, including the boundary value six
which the maximum with six does not distinguish from smaller values.
Fix $k\ge6$ and condition on $U_Y=D_k$ with $Y=e^T>D_k=2^k-1$.
By \cref{lem:binaryseed}, the conditional law of $R_Z$ satisfies
\eqref{eq:dom} and $V_Y(R_Z)=1$. Use \cref{lem:sixsteps}(i) with
$n=R_Z$ and $D=D_k$. The initial modulus has weight $k$, so on the
good event each successive weight is at least $k$ by divisibility
and at most $\max(6,k)=k$ by lifting. Consequently
\[
 \Prob(M(U_Z)=k\mid U_Y=D_k)\ge1-O_k(T^{-\nu})
 \qquad(Z\ge Y).
\]
Choose $T$ so that this lower bound is at least $1/2$. The events
on the left decrease under the condition as $Z$ grows. Passing to
their intersection gives
$\Prob(\Mcal=k)\ge\Prob(U_Y=D_k)/2>0$.
Both tails at $k-1$ and $k$ have natural densities by \cref{thm:nat},
since $k-1\ge5$. Their difference is
$d_{k-1}-d_k=\Prob(\Mcal=k)$, as desired.
\end{proof}

%% file: sections/s11.tex
\section{Projected ternary relations and exceptional scales}\label{sec:ternary}

At length three the lifting argument of \cref{prop:remove} would
require a supply of primes with order above $p^{3/4}$ by a fixed
power of $p$. We can still compare the integers with the independent
model without such an estimate. Fix a cofactor $v$. Whether a
three-term relation modulo a prime $p$ can be combined with one
modulo the odd part of $v$ depends only on the exponents modulo
the common divisor of the two orders. We shall group primes by the
residue pairs they admit on a small modulus. A single failure at
$vp$ will then imply failure at every $vp'$ in the same group,
provided the common divisor for $p$ is controlled.

We work in base two. For sufficiently large $X$ put
\[
 L=\log X,\qquad \lambda=\log L,\qquad
 y=X^{1/(1000\lambda)},\qquad
 \lambda_y=\log\log y=\lambda-\log(1000\lambda).
\]
Using the coupled products of \cref{lem:infinite}, define
\[
 D(t)=\Prob\!\left(M(U_{\exp(\exp t)})>3\right)\quad(t\in\mathbb R).
\]
For $t>e$ put
\[
 J(t)=D(t)-D(t-\log(1000t)),\qquad
 w(t)=\frac{\log t}{\log\log t}.
\]
Since $U_y\mid U_X$, the event $M(U_y)>3$ is contained in
$M(U_X)>3$. Thus $D$ is nondecreasing, $D(t)\to d_3$ by
\cref{lem:infinite}, and
\begin{equation}\label{eq:terincrement}
 J(\lambda)=\Prob\{M(U_y)\le3,\ M(U_X)>3\}.
\end{equation}
This is the probability that the prime powers added between the
two cutoffs destroy all three-term representations.

\begin{theorem}[Comparison at the third level]\label{thm:ternary}
There is an absolute constant $C$ such that for each fixed $B\ge1$
there is a constant $C_B>0$ for which, as $X\to\infty$,
\begin{align}
 D(\lambda_y)-O(L^{-10})
  &\le \Prob_X(E_3),\label{eq:terlow}\\
 \Prob_X(E_3)&\le D(\lambda_y)
 +\frac{C}{B}+o_B(1)+\exp(C_B w(\lambda))\sqrt{J(\lambda)}.
 \label{eq:terup}
\end{align}
In particular, $\Prob_X(E_3)\to d_3$ and both moment limits in
\cref{thm:nat} hold if $J(t)=O(t^{-a})$ for some fixed $a>0$.
More generally, it suffices that $\exp(Aw(t))J(t)\to0$ for every
fixed $A>0$.
\end{theorem}

Even without a pointwise rate for $J$, its large values can occur
in few unit intervals. We count a whole interval as exceptional
if a single argument in it gives a deviation. The same scale works
for the two averages because $\log\log(2^j)=\log j+\log\log 2$.

\begin{corollary}[Exceptional scales]\label[corollary]{cor:scales}
Fix $r,\epsilon>0$. Let $\mathcal E_{r,\epsilon}$ be the set of integers
$m\ge2$ for which at least one of the following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some real $X$ with $\log\log X\in[m,m+1)$ we have
$|\Prob_X(E_3)-d_3|>\epsilon$ or $|A_r(X)-L_r|>\epsilon$.
\item For some integer $j$ with $\log j\in[m,m+1)$ we have
$|O_r(j)-L_r|>\epsilon$.
\end{enumerate}
For every sufficiently large $T$,
\begin{equation}\label{eq:excscale}
 \#(\mathcal E_{r,\epsilon}\cap[T,2T])
 \le\exp(O_{r,\epsilon}(w(T)))=T^{o(1)}.
\end{equation}
Consequently $\sum_{m\in\mathcal E_{r,\epsilon}}m^{-s}<\infty$
for every $s>0$. In particular,
\[
 \int_{\substack{X\ge e^e\\ |A_r(X)-L_r|>\epsilon}}
 \frac{dX}{X\log X\,(\log\log X)^s}<\infty,\qquad
 \sum_{\substack{j\ge3\\|O_r(j)-L_r|>\epsilon}}
 \frac{1}{j(\log j)^s}<\infty .
\]
For $0<s\le1$ the unrestricted integral and sum both diverge.
\end{corollary}

The proof of the comparison has three steps. We find enough
primes for which the small prime factors of $p-1$ have small
product, including their multiplicities. We then show that these
factors usually contain the entire common divisor of the orders.
This permits replacement within each group. The final step counts
the replacements in the probability space of \eqref{eq:terincrement}.

\subsection{Selecting the primes for replacement}
Fix $B\ge1$ and put
\[
 H=\lfloor(\log\lambda)^{1/3}\rfloor,\qquad z=\lambda^4,\qquad
 \delta=\exp(-B w(\lambda)).
\]
As $\log(1000\lambda)-B w(\lambda)\to\infty$ and $\delta\to0$,
we have $y<X^\delta<X^{1/3}$ for all sufficiently large $X$.
For a prime $p$ write
\[
 h_p=\prod_{q\le z}q^{v_q(p-1)},\qquad
 \mathcal Q_X=\{p:X^\delta<p\le X^{1/3},\ h_p\le H\},
\]
where $v_q(a)$ is the exponent of $q$ in $a$. In particular $h_p$
contains the full power of two dividing $p-1$. The restriction
$h_p\le H$ will keep the number of groups small. The choice of
$\delta$ compensates for the primes this restriction removes.

\begin{lemma}\label[lemma]{lem:terprime}
For each fixed $B\ge1$ and all sufficiently large $X$ depending
on $B$, the reciprocal sum satisfies
\[
 S=\sum_{p\in\mathcal Q_X}\frac1p\gg B
\]
with an absolute implied constant.
\end{lemma}
\begin{proof}
For even $h\le H$ and $X^\delta\le u\le X^{1/3}$, write
$N_h(u)=\#\{p\le u:h_p=h\}$. Since $H<z$, all prime factors of $h$
are at most $z$. Thus $h_p=h$ if and only if $h\mid p-1$ and
$q\nmid (p-1)/h$ for every prime $q\le z$, including those dividing
$h$. Set
\[
 a_h(q)=
 \begin{cases}
  1/q,& q\mid h,\\
  1/(q-1),& q\nmid h,
 \end{cases}
 \qquad
 \operatorname{Li}(u)=\int_2^u\frac{dv}{\log v}.
\]
We first prove, uniformly in $h$ and $u$, that
\begin{equation}\label{eq:terSW}
 N_h(u)=\frac{\operatorname{Li}(u)}{\varphi(h)}
 \left(\prod_{q\le z}(1-a_h(q))+o(1/\log z)\right).
\end{equation}

Let $Q_z=\prod_{q\le z}q$, let $\omega(d)$ count distinct prime
factors, and write $\pi(u;k,1)$ for the number of primes up to
$u$ congruent to $1$ modulo $k$. For $\ell\ge0$ define
\[
 I_\ell(h,u)=
 \sum_{\substack{d\mid Q_z\\\omega(d)\le\ell}}
 (-1)^{\omega(d)}\pi(u;hd,1).
\]
Indeed, imposing $q\mid (p-1)/h$ for each $q\mid d$ amounts to
$hd\mid p-1$ even if $(h,d)>1$. For a prime $p\equiv1\bmod h$
violating exactly $j\ge1$ exclusions, its contribution is
$\sum_{i=0}^{\ell}(-1)^i\binom ji=(-1)^\ell\binom{j-1}{\ell}$,
with the binomial coefficient zero for $\ell\ge j$. A prime
violating none contributes one. Hence for $m=\lceil\log\lambda\rceil$
the two sums $I_{m-1},I_m$ bound $N_h(u)$ from opposite sides.

Each modulus in these sums is at most $Hz^m$, and there are at
most $z^m$ distinct integers $d$ in either sum. Uniformly in $u$,
\[
 \log(Hz^m)=O((\log\lambda)^2),\qquad
 \log\log u\ge \lambda-Bw(\lambda)\sim\lambda.
\]
In particular $Hz^m=(\log u)^{o(1)}$. The prime-counting form
of Siegel--Walfisz \cite[Corollary~11.21, (11.37)]{MVclassical},
with $hd\le\log u$ and residue $1$, gives
\[
 \pi(u;hd,1)=\frac{\operatorname{Li}(u)}{\varphi(hd)}
       +O\!\left(\frac{u}{(\log u)^4}\right).
\]
Here $e^{-c\sqrt{\log u}}\ll(\log u)^{-4}$ for fixed $c>0$.
The cumulative error divided by the desired error scale is
\[
 \frac{z^m u}{(\log u)^4}\,
 \frac{\varphi(h)\log z}{\operatorname{Li}(u)}
 \ll \frac{Hz^m\log z}{(\log u)^3}=o(1).
\]

For squarefree $d$ we have
$\varphi(h)/\varphi(hd)=\prod_{q\mid d}a_h(q)$, since adjoining
$q$ multiplies the totient by $q$ if $q\mid h$ and by $q-1$
otherwise. After removal of the common factor
$\operatorname{Li}(u)/\varphi(h)$, the two main terms bracket
$\prod_{q\le z}(1-a_h(q))$ by the same inclusion--exclusion bounds
applied to independent events of probabilities $a_h(q)$. Their
absolute difference is
\begin{align*}
 \sum_{\substack{d\mid Q_z\\\omega(d)=m}}\prod_{q\mid d}a_h(q)
 &\le\frac{1}{m!}\left(\sum_{q\le z}\frac1{q-1}\right)^m\\
 &\le\left(\frac{e(\log\log z+O(1))}{m}\right)^m
 =o(1/\log z).
\end{align*}
The first bound counts each product of distinct factors $m!$ times
in the power. The second uses $m!\ge(m/e)^m$ and Mertens' sum
\cite[Theorem~2.7(d)]{MVclassical}, since
$\sum_q(1/(q-1)-1/q)<\infty$. The base tends to zero, while
$\log z=4\log\lambda\le4m$. This proves \eqref{eq:terSW}.

To estimate the product, use $2\mid h$ and the factorization
\[
 \prod_{q\le z}(1-a_h(q))
 =\prod_{q\le z}\left(1-\frac1q\right)
   \prod_{\substack{3\le q\le z\\q\nmid h}}
       \left(1-\frac1{(q-1)^2}\right).
\]
The second product lies between the positive full product over
$q\ge3$ and one, since $\sum_{q\ge3}(q-1)^{-2}<\infty$.
The first is $\asymp1/\log z$ by
\cite[Theorem~2.7(e)]{MVclassical}. Summing the disjoint counts
in \eqref{eq:terSW} therefore yields
\[
 N(u):=\sum_{\substack{h\le H\\2\mid h}}N_h(u)
 \gg\frac{u}{\log u\log z}
   \sum_{a\le H/2}\frac1{2a}
 \gg\frac{u\log H}{\log u\log z},
\]
where $\varphi(2a)\le 2a$. Put $u_0=X^\delta$, $u_1=X^{1/3}$.
Every prime in $(u_0,u_1]$ is odd, so partial summation gives
\begin{align*}
 S&=\frac{N(u_1)}{u_1}-\frac{N(u_0)}{u_0}
           +\int_{u_0}^{u_1}\frac{N(u)}{u^2}\,du\\
  &\ge -\frac{\pi(u_0)}{u_0}
       +c\frac{\log H}{\log z}\log\frac{\log u_1}{\log u_0}
\end{align*}
for an absolute $c>0$. By \cite[Corollary~2.6]{MVclassical},
$\pi(u_0)/u_0\ll1/(\delta L)=o(1)$. The remaining factor is
\[
 \frac{\log H}{\log z}\log\frac1{3\delta}
 =\frac{\frac13\log\log\lambda+o(1)}{4\log\lambda}
   \left(B\frac{\log\lambda}{\log\log\lambda}-\log3\right)
 \longrightarrow \frac{B}{12}.
\]
This proves the uniform lower bound with a threshold depending on $B$.
\end{proof}

\subsection{Replacing a prime via its projected relations}
For an odd integer $m$ put $u_m=\ord_m(2)$, with $u_1=1$, as in
\cref{sec:lift}. A three-term relation can be normalized by making
its least exponent zero. More precisely,
\begin{equation}\label{eq:ternormal}
 M(m)\le3\quad\Longleftrightarrow\quad
 1+2^i+2^j\equiv0\pmod m
 \quad\text{for some integers }i,j\ge0.
\end{equation}
For the forward implication, split terms as in \cref{sec:lift}
until the length is three. Order the resulting exponents as
$a_1\le a_2\le a_3$ and divide by the unit $2^{a_1}$ modulo $m$, obtaining
$i=a_2-a_1$ and $j=a_3-a_1$. Conversely, carrying in $1+2^i+2^j$ gives
a positive multiple of $m$ of weight at most three. For $m=1$
both conditions hold.

For $p\in\mathcal Q_X$ define
\[
 g_p=\gcd(u_p,h_p),\qquad
 R_p=\{(i\bmod g_p,j\bmod g_p):i,j\ge0,\
               1+2^i+2^j\equiv0\bmod p\}.
\]
Call $(g_p,R_p)$ the projection at $p$. Since $g_p\le H$ and for
a fixed modulus $g$ there are $g^2$ ordered residue pairs, the
number of projections is at most $\sum_{g\le H}2^{g^2}\le H2^{H^2}$.
This count allows $R_p=\varnothing$.

\begin{lemma}[Replacement]\label[lemma]{lem:terreplace}
Let $v\ge1$, $m=v^{(2)}$, and $p\in\mathcal Q_X$ with $p\nmid v$.
If $\gcd(u_p,u_m)\mid g_p$ and $vp\in E_3$, then
$vp'\in E_3$ for every $p'\in\mathcal Q_X$ with the same projection.
\end{lemma}
\begin{proof}
Suppose $vp'\notin E_3$. The odd part of $vp'$ is $mp'$, so
\eqref{eq:ternormal} supplies a pair $(i',j')$ solving the
congruence modulo $mp'$. In particular it solves it modulo $m$ and
modulo $p'$, even if $p'\mid m$. Its reduction modulo $g_{p'}=g_p$
belongs to $R_{p'}=R_p$. By definition there exist $i,j\ge0$ with
\[
 1+2^i+2^j\equiv0\pmod p,\qquad
 i\equiv i'\pmod{g_p},\qquad j\equiv j'\pmod{g_p}.
\]
Let $d=\gcd(u_p,u_m)$. Since $d\mid g_p$, both differences
$i-i'$ and $j-j'$ are multiples of $d$. The systems
\[
 \begin{array}{ll}
 I\equiv i'\pmod{u_m}, & I\equiv i\pmod{u_p},\\
 K\equiv j'\pmod{u_m}, & K\equiv j\pmod{u_p}
 \end{array}
\]
are therefore compatible. For instance, writing $I=i'+a u_m$
reduces the first system to
$a(u_m/d)\equiv(i-i')/d\bmod (u_p/d)$, soluble since
$\gcd(u_m/d,u_p/d)=1$. The same argument gives $K$, and we can
add multiples of $\lcm(u_m,u_p)$ to make both nonnegative.
Consequently $1+2^I+2^K$ vanishes modulo $m$ and modulo $p$.
Now $p\nmid v$ gives $(p,m)=1$, so the sum vanishes modulo $mp$.
By \eqref{eq:ternormal}, $M(vp)=M(mp)\le3$, a contradiction.
\end{proof}

The asymmetry between $p$ and $p'$ matters for counting. We must
control the common divisor of the orders only for the original
factor $p$. The following estimate controls all such factors of
a typical integer simultaneously.

\begin{lemma}[Common divisors of the orders]\label[lemma]{lem:teroverlap}
Outside a set of $\Prob_X$-probability
$O(X^{-\delta}+(1+\lambda)^2/z)=o_B(1)$, every $p\in\mathcal Q_X$
dividing $n$ occurs to the first power and satisfies
\[
 \gcd\bigl(u_p,u_{(n/p)^{(2)}}\bigr)\mid g_p.
\]
\end{lemma}
\begin{proof}
For each prime $q$ we first bound the reciprocal sum
\begin{equation}\label{eq:terBT}
 \sigma_X(q):=\sum_{\substack{p\le X\\p\equiv1\bmod q}}\frac1p
       \ll \frac{1+\lambda}{q}.
\end{equation}
Up to $2q$ the only possible prime is $q+1$. For $u\ge2q$,
Brun--Titchmarsh \cite[Theorem~2, (1.10)]{MVlarge} gives
$\pi(u;q,1)\le2u/((q-1)\log(u/q))$. For $X>2q$, partial
summation and omission of the negative endpoint give
\begin{align*}
 \sigma_X(q)&\le\frac1q+\frac{\pi(X;q,1)}{X}
        +\int_{2q}^X\frac{\pi(u;q,1)}{u^2}\,du\\
 &\le\frac1q+\frac{2}{q-1}\left(
    \frac{1}{\log(X/q)}+\log\frac{\log(X/q)}{\log 2}\right)
 \ll\frac{1+\lambda}{q}.
\end{align*}

By \eqref{eq:dom}, the probability that some $p\in\mathcal Q_X$
has $p^2\mid n$ is at most $\sum_{a>X^\delta}a^{-2}\ll X^{-\delta}$.
Suppose now $p\parallel n$ and put $m=(n/p)^{(2)}$. Because
$u_p\mid p-1$, for every $q\le z$ we have
\[
 v_q(g_p)=\min(v_q(u_p),v_q(p-1))=v_q(u_p).
\]
Thus failure of the claimed divisibility requires a prime $q>z$
dividing both $u_p$ and $u_m$. It follows that $q\mid p-1$ and
$q\mid\varphi(m)$. In the product
$\varphi(m)=\prod_{\ell^a\parallel m}\ell^{a-1}(\ell-1)$ this
forces either $q^2\mid m$ or a prime $\ell\mid m$ with
$\ell\equiv1\bmod q$. In the first case $q\ne p$, and in the
second $\ell\ne p$ because $p\parallel n$. The respective events
require $pq^2\mid n$ or $p\ell\mid n$. Applying \eqref{eq:dom}
before extending the sums to all primes gives the upper bound
\begin{align*}
 &\sum_{q>z}\sum_{\substack{p\le X\\p\equiv1\bmod q}}
  \left(\frac1{pq^2}+
   \sum_{\substack{\ell\le X,\ \ell\ne p\\\ell\equiv1\bmod q}}
     \frac1{p\ell}\right)\\
 &\qquad\le\sum_{q>z}\sigma_X(q)\bigl(q^{-2}+\sigma_X(q)\bigr)
 \ll (1+\lambda)^2\sum_{a>z}a^{-2}
 \ll \frac{(1+\lambda)^2}{z}.
\end{align*}
Here \eqref{eq:terBT} applies after adding the nonnegative terms
with $\ell=p$ to the numerical sum. Since $z=\lambda^4$ and
$\delta L=\exp(\lambda-Bw(\lambda))\to\infty$, both errors vanish.
\end{proof}

\subsection{Counting all replacements in the independent model}
We can now compare the empirical probability with $D(\lambda_y)$.
The essential point is that the independent product $W_X$ allows
integers larger than $X$ as long as all their prime factors are at
most $X$. This permits us to use the entire class of a prime
chosen for replacement.

\begin{proof}[Proof of \cref{thm:ternary}]
For this fixed $X$ define a set of positive integers with no upper
cutoff on its members,
\[
 \mathcal A_X=\{a\in\N:M(V_y(a))\le3,\ M(a)>3\}.
\]
Since $V_y(n)\mid n$, the alternatives $M(V_y(n))>3$ and
$n\in\mathcal A_X$ form a disjoint partition of $E_3$. By
\cref{lem:approx},
\begin{align}
 \Prob_X(E_3)
  &=\Prob_X\{M(V_y(n))>3\}+\Prob_X(\mathcal A_X)\notag\\
  &=D(\lambda_y)+\Prob_X(\mathcal A_X)+O(L^{-10}).
 \label{eq:terpartition}
\end{align}
This proves \eqref{eq:terlow}.

Partition $\mathcal Q_X$ into classes $\mathcal C$ of equal
projection. Discard each class with $\sum_{p\in\mathcal C}1/p<e^{-H^2}$.
By \eqref{eq:dom}, the probability that $n$ has a prime divisor
in a discarded class is at most
\[
 H2^{H^2}e^{-H^2}=H\exp(-(1-\log 2)H^2)=o(1).
\]
The second exceptional event is that none of the primes in
$\mathcal Q_X$ divides $n$. For $a\ge1$ put
$Z(a)=\sum_{p\in\mathcal Q_X}\ind_{p\mid a}$ and let $N=\lfloor X\rfloor$.
The first moment is
\[
 \E_X Z(n)=\frac1N\sum_{p\in\mathcal Q_X}\left\lfloor\frac Np\right\rfloor
 =S+O\!\left(\frac{\#\mathcal Q_X}N\right)=S+O(X^{-2/3}).
\]
For distinct primes $p,p'$ the product of the indicators equals
$\ind_{pp'\mid n}$. Replacing $\lfloor N/(pp')\rfloor/N$ by
$1/(pp')$ costs at most $1/N$ per pair. There are at most
$X^{2/3}$ ordered pairs, so the total error is $O(X^{-1/3})$.
Keeping the diagonal separate gives
\begin{align*}
 \E_X[Z(n)^2]
 &=\E_X Z(n)+2\sum_{\substack{p<p'\\p,p'\in\mathcal Q_X}}
                \Prob_X(pp'\mid n)\\
 &=S+S^2-\sum_{p\in\mathcal Q_X}p^{-2}+O(X^{-1/3}).
\end{align*}
Subtracting $(\E_X Z(n))^2$ and using $S\le X^{1/3}$ gives
$\operatorname{Var}_X Z(n)\le S+O(X^{-1/3})$.
Chebyshev's inequality and \cref{lem:terprime} yield
\[
 \Prob_X\{Z(n)=0\}\le
 \frac{\operatorname{Var}_X Z(n)}{(\E_X Z(n))^2}
 \ll \frac{1}{S}\ll \frac1B
\]
with absolute constants for sufficiently large $X$ depending on $B$.

After excluding these two events and the exceptions of
\cref{lem:teroverlap}, each remaining $n\in\mathcal A_X$ can be
written $n=vp$ with $p$ in a retained class and with the hypotheses
of \cref{lem:terreplace} satisfied. Let $\mathcal V$ collect all
cofactors $v$ so obtained. For each $v\in\mathcal V$ we have
$X/v\ge p>X^\delta$. Thus the number of possible original primes
is at most $\pi(X/v)\ll X/(v\delta L)$. Counting all such pairs
and dividing by $N$ gives, for absolute constants $C,C'>0$,
\begin{equation}\label{eq:tervsum}
 \Prob_X(\mathcal A_X)
 \le \frac{C}{B}+o_B(1)+\frac{C'}{\delta L}
        \sum_{v\in\mathcal V}\frac1v.
\end{equation}

For each $v\in\mathcal V$ fix one witnessing prime $p$ and write
$\mathcal C(v)$ for its class. For every $p'\in\mathcal C(v)$,
\cref{lem:terreplace} gives $M(vp')>3$. Moreover,
\[
 V_y(vp')=V_y(v)=V_y(vp),\qquad M(V_y(vp))\le3,
\]
because $p,p'>y$. Thus $vp'\in\mathcal A_X$, and $P^+(vp')\le X$
since $v\le X$ and $p'\le X^{1/3}$. Each integer $a=vp'$ occurs
at most $Z(a)$ times in this construction. Indeed each distinct
prime divisor $p'\in\mathcal Q_X$ determines $v=a/p'$ uniquely,
even when $p'\mid v$. Consequently
\begin{equation}\label{eq:terreplacements}
 e^{-H^2}\sum_{v\in\mathcal V}\frac1v
 \le\sum_{v\in\mathcal V}\sum_{p'\in\mathcal C(v)}\frac1{vp'}
 \le\sum_{\substack{a\in\mathcal A_X\\P^+(a)\le X}}\frac{Z(a)}a.
\end{equation}

Put $P_X=\prod_{p\le X}(1-1/p)$. The product $W_X$ includes the
prime two, so its law gives $\Prob(W_X=a)=P_X/a$ for every
$a$ with $P^+(a)\le X$. Also $V_y(W_X)=U_y$ and $M(W_X)=M(U_X)$
on the coupled space. Hence \eqref{eq:terincrement} gives
$\Prob(W_X\in\mathcal A_X)=J(\lambda)$. By independence of the
indicators $\ind_{p\mid W_X}$, with means $1/p$, we have
\[
 \E[Z(W_X)^2]=S^2+\sum_{p\in\mathcal Q_X}\frac1p
                  \left(1-\frac1p\right)\le S^2+S.
\]
Cauchy--Schwarz now bounds the last sum of \eqref{eq:terreplacements}
by
\begin{align*}
 P_X^{-1}\E\!\left[Z(W_X)\ind_{\mathcal A_X}(W_X)\right]
 &\le P_X^{-1}\sqrt{S^2+S}\sqrt{J(\lambda)}\\
 &\ll L(1+S)\sqrt{J(\lambda)},
\end{align*}
where $P_X^{-1}\ll L$ by \cite[Theorem~2.7(e)]{MVclassical}.
Combining \eqref{eq:tervsum} and \eqref{eq:terreplacements}
leaves a coefficient $\ll\delta^{-1}e^{H^2}(1+S)$ in front of
$\sqrt{J(\lambda)}$. By \cite[Theorem~2.7(d)]{MVclassical},
\[
 S\le \sum_{X^\delta<p\le X^{1/3}}\frac1p
   =\log(1/(3\delta))+O(1)=B w(\lambda)+O(1).
\]
Thus
\[
 \log\!\left(\delta^{-1}e^{H^2}(1+S)\right)
 =B w(\lambda)+H^2+\log(1+S)
 =(B+o_B(1))w(\lambda),
\]
since $H^2/w(\lambda)\le\log\log\lambda/(\log\lambda)^{1/3}\to0$.
Increasing $C_B$ to absorb the absolute constants in the estimates
and using \eqref{eq:terpartition} proves \eqref{eq:terup}.

For fixed $B$, the general decay condition with $A=2C_B$ makes
the last term of \eqref{eq:terup} tend to zero. Since
$\lambda_y\to\infty$, the two bounds give
\[
 d_3\le\liminf_{X\to\infty}\Prob_X(E_3)
 \le\limsup_{X\to\infty}\Prob_X(E_3)\le d_3+C/B.
\]
Let $B\to\infty$ and apply \cref{thm:nat}. The power bound suffices
because $\exp(Aw(t))t^{-a}=t^{-a+A/\log\log t}\to0$.
\end{proof}

\subsection{Counting intervals with a deviation}
We first count intervals on which the level probability deviates.
The ordinary moments follow by an exact identity at the three lowest
weights. A second difference of partial sums then handles the odd
blocks, allowing for a bounded change in the scale.

\begin{proof}[Proof of \cref{cor:scales}]
For $T$ sufficiently large set $b_T=\lceil\log(1000(2T+1))\rceil$.
If $m$ is an integer in $[T,2T]$ and $m\le t<m+1$, then
$t-\log(1000t)\ge m-b_T$. Write $\nabla D(k)=D(k+1)-D(k)$
for integer $k$. By monotonicity,
\[
 \sup_{m\le t<m+1}J(t)
 \le D(m+1)-D(m-b_T)=\sum_{i=0}^{b_T}\nabla D(m-i).
\]
For each fixed $i$ the sum over $m$ telescopes and is at most one,
since $0\le D\le1$. Thus
\begin{equation}\label{eq:terbudget}
 \sum_{T\le m\le2T}\sup_{m\le t<m+1}J(t)\le b_T+1.
\end{equation}

For a tolerance $\eta>0$, let $\mathcal B_\eta$ consist of integers
$m\ge2$ for which some $X$ with $\lambda\in[m,m+1)$ satisfies
$|\Prob_X(E_3)-d_3|>\eta$. Choose $B$ so large that $C/B<\eta/4$.
For sufficiently large $X$, \eqref{eq:terlow} and
$D(\lambda_y)\to d_3$ rule out a downward deviation by $\eta$.
Since $D(\lambda_y)\le d_3$ and $|o_B(1)|<\eta/4$ eventually,
an upward deviation forces, by \eqref{eq:terup},
\[
 \exp(C_B w(\lambda))\sqrt{J(\lambda)}>\eta/2,\qquad
 J(\lambda)>\frac{\eta^2}{4}\exp(-2C_B w(\lambda)).
\]
The function $w$ is increasing for $t>e^e$ and
$w(2T+1)\sim w(T)$. Applying \eqref{eq:terbudget} therefore gives
\begin{align}
 \#(\mathcal B_\eta\cap[T,2T])
 &\le \frac{4(b_T+1)}{\eta^2}
              \exp(2C_B w(2T+1))\notag\\
 &\le \exp(O_\eta(w(T))), \label{eq:terbad}
\end{align}
because $\log(b_T+1)=O(\log\log T)=o(w(T))$.

For the moment comparison put $T_4(n)=\max(M(n),4)$. The
unconditional truncated limit in the proof of \cref{thm:nat}
and \eqref{eq:law}, with $d_0=d_1=d_2=1$, give
\[
 \E_X T_4(n)^r
 =4^r+\sum_{k\ge4}\Delta_r(k)d_k+o(1)
 =L_r+\Delta_r(3)(1-d_3)+o(1).
\]
The pointwise identity
$T_4(n)^r-M(n)^r=\sum_{k=1}^3\Delta_r(k)\ind_{\{M(n)\le k\}}$
and the density zero of $\{M\le2\}$ yield
\begin{align*}
 A_r(X)
 &=\E_X T_4(n)^r-\sum_{k=1}^3\Delta_r(k)(1-\Prob_X(E_k))\\
 &=L_r+\Delta_r(3)(\Prob_X(E_3)-d_3)+o(1).
\end{align*}
As $\Delta_r(3)=4^r-3^r>0$, an ordinary deviation by more than
$\epsilon/9$ forces a level deviation by more than
$\epsilon/(18\Delta_r(3))$ for sufficiently large $X$.

To handle odd blocks put $x_j=2^j-1$ and
$\Sigma_r(j)=\sum_{n\le x_j}M(n)^r=x_j A_r(x_j)$ for $j\ge1$.
For $j\ge3$ the full block has sum $\Sigma_r(j)-\Sigma_r(j-1)$.
Its even terms have sum $\Sigma_r(j-1)-\Sigma_r(j-2)$ by $M(2n)=M(n)$.
Subtracting and dividing by the number $2^{j-2}$ of odd terms gives
\[
 O_r(j)=\frac{x_jA_r(x_j)-2x_{j-1}A_r(x_{j-1})
                      +x_{j-2}A_r(x_{j-2})}{2^{j-2}}.
\]
The numerator coefficients sum to $2^{j-2}$ and their absolute
values sum to $9\cdot2^{j-2}-4$. Consequently
\[
 |O_r(j)-L_r|\le9\max_{0\le i\le2}|A_r(x_{j-i})-L_r|.
\]
For $0\le i\le2$ and large $j$, $2^{j-3}\le x_{j-i}<2^j$, so
\[
 \log\log 2+\log(1-3/j)
 \le\log\log x_{j-i}-\log j\le\log\log 2.
\]
Both endpoints lie in $(-1,0)$ eventually. Thus if $\log j$
belongs to $[m,m+1)$, the corresponding ordinary scale has integer
part $m-1$ or $m$.

Take $\eta=\min(\epsilon,\epsilon/(18\Delta_r(3)))$.
For all sufficiently large $m\in\mathcal E_{r,\epsilon}$, either
$m$ or $m-1$ belongs to $\mathcal B_\eta$. Hence
\[
 \#(\mathcal E_{r,\epsilon}\cap[T,2T])
 \le2\#(\mathcal B_\eta\cap[T/2,2T])
 \le\exp(O_{r,\epsilon}(w(T)))
\]
by \eqref{eq:terbad} at $T/2$ and $T$. This proves
\eqref{eq:excscale} since $w(T)/\log T\to0$.

Finally, for fixed $s>0$ and sufficiently large integers $k$,
\[
 \sum_{\substack{m\in\mathcal E_{r,\epsilon}\\2^k\le m<2^{k+1}}}
 m^{-s}\le 2^{-ks} \exp(O_{r,\epsilon}(w(2^k)))
 \le 2^{-ks/2}.
\]
Summing over $k$ proves the series assertion. On a block
$m\le\log\log X<m+1$, the substitution $t=\log\log X$ gives
total weight $\int_m^{m+1}t^{-s}\,dt\le m^{-s}$. Likewise
\[
 \sum_{e^m\le j<e^{m+1}}\frac1{j(\log j)^s}
 \le m^{-s}\left(e^{-m}+\int_{e^m}^{e^{m+1}}\frac{du}{u}\right)
 \le 2m^{-s}.
\]
The initial bounded ranges contribute finite amounts. For the
unrestricted integral and sum the substitutions $t=\log\log X$
and $t=\log u$ in the corresponding integral test reduce divergence
to that of $\int_2^\infty t^{-s}\,dt$ for $0<s\le1$.
\end{proof}

The argument controls how often the increments of $D$ can be large.
It still permits isolated scales at which the factor
$\exp(C_Bw(\lambda))$ in \eqref{eq:terup} offsets the decay of
$\sqrt{J(\lambda)}$. This is why the exceptional-scale estimate
leaves the ordinary density of $E_3$ open.

%% file: sections/s12.tex
\section{Exact lengths in every digit base}\label{sec:everybase}
In base two, a solution of length $j$ gives solutions of every length
above $j$. In base $b$ a split increases the length by $b-1$, so the
inequality $M_b(n)\le j$ need not give a sum of length $j$.
For example, $M_4(5)=2$ because $5=1+4$ and $5\nmid4^a$.
Every power of four is $1$ or $-1$ modulo five, so the possible
three-term sums are congruent to $-3,-1,1,3$. None is zero, but
doubling $1+4$ gives a relation of length four.

We first keep
track of finitely many lengths and identify the one for which the
deletion argument needs further input. We then compare the entire
set of attainable lengths above a fixed threshold.

\subsection{The reduction to a ternary congruence}
Fix an integer $b\ge2$. For $j\ge1$ let $A_{b,j}$ be the set of
positive integers $n$ for which
\[
 b^{e_1}+\cdots+b^{e_j}\equiv0\pmod{n^{(b)}},
 \qquad e_1,\ldots,e_j\in\mathbb Z_{\ge0},
\]
has no solution. Length counts terms before carrying, including
repetitions. If $v\mid n$ then $v^{(b)}\mid n^{(b)}$, so a solution
at $n$ reduces to one at $v$. Thus $A_{b,j}$ is closed under taking
multiples. By \cref{sec:lift},
\[
 M_b(n)=\min\{j\ge1:n\notin A_{b,j}\},\qquad
 E_{b,k}:=\{n:M_b(n)>k\}=\bigcap_{1\le j\le k} A_{b,j}
 \quad(k\ge0),
\]
with $E_{b,0}=\N$. In the coupled model of \cref{sec:log} put
\[
 \Mcal_b=\lim_{Y\to\infty}M_b(W_Y),\qquad L_{b,r}=\E\Mcal_b^r
 \quad(r>0).
\]
The variables increase under divisibility. By \eqref{eq:tail} under
\eqref{eq:dom}, the probabilities of exceeding $z$ are bounded
uniformly in $Y$ by $C_b\exp(-c_b\sqrt{z\log(2z)})$. The same bound
holds for the limit by continuity from below. Hence $\Mcal_b$ is
finite almost surely and has all positive moments. Each indicator
$\ind_{A_{b,j}}(W_Y)$ likewise has an increasing limit.

\begin{theorem}[A single missing length]\label{th:everybase}
For every fixed $b\ge2$ the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every finite collection of the events $A_{b,j}$ with $j\ne3$
has a joint natural distribution equal to its limiting distribution
under $W_Y$. In particular, with $m_b=\min(b+2,6)$, the variable
$\max(M_b,m_b)$ converges in distribution and in every positive
moment to $\max(\Mcal_b,m_b)$.
\item For each $r>0$ the logarithmic mean and the lower limit of the
ordinary mean of $M_b^r$ both equal $L_{b,r}$. The following conditions
are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A_{b,3}$ has a natural density.
\item $\{n:M_b(n)>3\}$ has a natural density.
\item The ordinary mean of $M_b^r$ converges for some $r>0$.
\item The joint natural distribution exists for every finite
collection of lengths, $M_b$ converges in distribution to $\Mcal_b$,
and all its positive moments converge to those of $\Mcal_b$.
\end{enumerate}
\item Every $k\ge6$ has positive lower natural density as an exact
value of $M_b$. This is a positive natural density if
$k\ge7$, if $b\le3$, or if one of the equivalent conditions in
\textup{(ii)} holds.
\end{enumerate}
Here convergence on the integers always refers to $\Prob_X$ as
$X\to\infty$. Convergence of the distributions on the countable
sets in the theorem holds in total variation.
\end{theorem}

The distinction between lengths three and four comes from the order
exponent in \cref{lem:fourier}\textup{(ii)}. For $j\ge3$ this exponent
is $\theta_j=j/(2j-2)$. We need a supply of primes exceeding the
corresponding order threshold, but only in intervals whose endpoints
are powers of $X$. For $\eta>0$ and $0<\delta<1/3$ put
\[
 S_{b,j,\eta}(X,\delta)=
 \sum_{\substack{X^\delta<p\le X^{1/3}\\ p\nmid b,\
                    \ord_p(b)>p^{\theta_j+\eta}}}\frac1p .
\]

We use the notation of \cref{lem:multiple}. For a set of
multiples $A$, let $d=d(A)$. Its finite approximations
$\mathcal F_Y(A)$ have densities $\delta_Y(A)\uparrow d$.
For $N=\lfloor X\rfloor\ge Y$ that lemma gives
\begin{equation}\label{eq:allbasegap}
 \begin{gathered}
 \sum_{\substack{v\le X\\ v\in A\setminus\mathcal F_Y(A)}}\frac1v
 \ll\bigl(d-\delta_Y(A)\bigr)\log(2X),\\
 \Logdens A=\lim_{Y\to\infty}\Prob(W_Y\in A)=d,\qquad
 \liminf_{X\to\infty}\Prob_X(A)\ge d .
 \end{gathered}
\end{equation}
For the last inequality, fix $Y$ before letting $X$ grow. The
lower limit is at least $\delta_Y(A)$ by periodicity and inclusion,
and $Y$ can then tend to infinity.

We shall use the next bound twice. To prove convergence we
shall make the reciprocal sum $S$ large. To study failure of
convergence in \cref{sec:weakorder}, we need the estimate at a
single value of $X$ with no assumption on the growth of $S$.

\begin{lemma}[Deletion at one scale]\label[lemma]{lem:onescale}
Fix $b\ge2$, $j\ge3$, $\eta>0$ and $0<\delta<1/3$.
Let $A=A_{b,j}$, $d=d(A)$ and $S=S_{b,j,\eta}(X,\delta)$.
For $S\ge1$ and $1\le Y\le\lfloor X\rfloor$ we have
\[
 \Prob_X(A\setminus\mathcal F_Y(A))
 \le S^{-1}+C_{\rm del}\frac{d-\delta_Y(A)}{\delta}
       +o_{\eta,\delta}(1)
\]
with an absolute constant $C_{\rm del}$ and an error uniform in $Y$.
\end{lemma}
\begin{proof}
Let $N=\lfloor X\rfloor$. Denote the prime set defining
$S=S_{b,j,\eta}(X,\delta)$ by $\mathcal P_X$ and let
$J_X(n)=\sum_{p\in\mathcal P_X}\ind_{\{p\mid n\}}$.
Since $\Prob_X(d'\mid n)=1/d'+O(1/N)$ and
$\#\mathcal P_X\le X^{1/3}$,
\begin{align*}
 \E_X J_X&=S+O(X^{-2/3}),\\
 \E_X J_X^2
 &=\E_X J_X+2\sum_{\substack{p<q\\p,q\in\mathcal P_X}}\Prob_X(pq\mid n)\\
 &= S+S^2-\sum_{p\in\mathcal P_X}p^{-2}+O(X^{-1/3}).
\end{align*}
As $S\le X^{1/3}$, it follows that
$\E_X(J_X-S)^2\le S+O(X^{-1/3})$. In particular, whenever $S\ge1$,
\[
 \Prob_X(J_X=0)\le S^{-2}\E_X(J_X-S)^2
 \le S^{-1}+O(X^{-1/3}).
\]

Cover the prime range by the blocks $e^t<p\le e^{2t}$ starting at
$t=2^i\delta\log X$, $i\ge0$, with $t<(\log X)/3$.
In \cref{lem:gcd} take $a=\eta/2$, $C=2/\delta$ and $y=X$.
We have $y\le e^{Ct}$ and $V_y(n/p)=(n/p)^{(b)}$ for $n\le X$.
Summing the errors gives
$\ll_{\eta,\delta}\sum_{i\ge0}\exp(-c_{\eta,\delta}2^i\delta\log X)
=o_{\eta,\delta}(1)$. Off this exceptional set every selected
$p\mid n$ occurs once. Put $v=n/p$ and $m=v^{(b)}$. Since
$u_m=\ord_m(b)$ divides $\varphi(m)$, with $u_1=1$, we have
\[
 |\langle b^{u_m}\rangle\bmod p|
 =\frac{\ord_p(b)}{\gcd(\ord_p(b),u_m)}
 \ge\frac{\ord_p(b)}{\gcd(p-1,\varphi(m))}
 >p^{\theta_j+\eta/2}.
\]
If a length $j$ sum with exponents $e_i$ vanishes modulo $m$,
\cref{lem:fourier}\textup{(ii)} with cosets
$b^{e_i}\langle b^{u_m}\rangle$ supplies integers $a_i\ge0$ such that
\[
 \sum_{i=1}^j b^{e_i+a_i u_m}\equiv0\pmod p,\qquad
 \sum_{i=1}^j b^{e_i+a_i u_m}\equiv\sum_{i=1}^j b^{e_i}\equiv0\pmod m.
\]
As $p\nmid m$, this gives the same length at $mp=n^{(b)}$.
Thus $n\in A$ forces $v\in A$, and $n\notin \mathcal F_Y(A)$ forces
$v\notin \mathcal F_Y(A)$ because $v\mid n$.

For each possible $v$ we have $X/v\ge p>X^\delta$, so
$\pi(X/v)\ll X/(v\delta\log X)$. Counting all pairs $(v,p)$
gives, for $S\ge1$,
\begin{align}
 \Prob_X(A\setminus \mathcal F_Y(A))
 &\le S^{-1}+o_{\eta,\delta}(1)
   +\frac1N\sum_{\substack{v\le X^{1-\delta}\\v\in A\setminus \mathcal F_Y(A)}}
        \pi(X/v) \notag\\
 &\le S^{-1}+o_{\eta,\delta}(1)+C_{\rm del}\frac{d-\delta_Y(A)}{\delta},
 \label{eq:deleteallbases}
\end{align}
by \eqref{eq:allbasegap}, with an absolute $C_{\rm del}$.
Neither the count of primes nor the exceptional set from
\cref{lem:gcd} depended on $Y$. This proves uniformity.
\end{proof}

The next lemma specifies a sufficient supply of primes. Its
iterated limit lets us take the periodic cutoff large while
the range of prime factors is still fixed.

\begin{lemma}[Prime supply on moving intervals]\label[lemma]{lem:moving}
Suppose that some fixed $\eta>0$ satisfies
\begin{equation}\label{eq:moving}
 \lim_{\delta\downarrow0}\liminf_{X\to\infty}
         S_{b,j,\eta}(X,\delta)=+\infty .
\end{equation}
Then $A_{b,j}$ has natural density equal to
$\lim_Y\Prob(W_Y\in A_{b,j})$. For a fixed $\eta$, condition
\eqref{eq:moving} is equivalent to the existence of a fixed $C>1$
and $c>0$ such that every sufficiently large interval $(u,u^C]$
contains primes satisfying the order condition whose reciprocal
sum is at least $c$.
\end{lemma}
\begin{proof}
If \eqref{eq:moving} holds, choose $\delta$ for which the inner
lower limit exceeds one. Taking $X=u^{1/\delta}$ gives the assertion
with $C=1/(3\delta)$ and $c=1$. Conversely take
$J=\lfloor\log(1/(3\delta))/\log C\rfloor$ and put
$z_i=X^{\delta C^i}$ for $0\le i\le J$. Then
$z_{i+1}=z_i^C$ and $z_J\le X^{1/3}$. The intervals
$(z_i,z_{i+1}]$ for $0\le i<J$ are disjoint, so the lower limit
is at least $Jc$, which tends to infinity as $\delta\downarrow0$.

For the density assertion put $A=A_{b,j}$, $d=d(A)$ and
$S=S_{b,j,\eta}(X,\delta)$. Write $s_\delta=\liminf_{X\to\infty}S$
and take
$\delta$ so small that $s_\delta>1$. Then $S\ge1$ for every
sufficiently large $X$. Fix $Y$. Adding $\Prob_X(\mathcal F_Y(A))$
to the estimate of \cref{lem:onescale} and using periodicity gives
\[
 \limsup_{X\to\infty}\Prob_X(A)
 \le\delta_Y(A)+s_\delta^{-1}
    +C_{\rm del}\frac{d-\delta_Y(A)}{\delta}.
\]
At fixed $\delta$, letting $Y\to\infty$ gives the upper bound
$d+s_\delta^{-1}$. Now let $\delta\downarrow0$. The bound becomes
$d$ by \eqref{eq:moving}, and \eqref{eq:allbasegap} supplies
the matching lower bound and identifies $d$.
\end{proof}

We now apply deletion to each length separately. Periodic approximation
will then transfer finite collections of these events to the same
independent valuations. The use of a common model is essential when
a minimum is recovered from several length tests.

\begin{proof}[Proof of \cref{th:everybase}]
\emph{Lengths at least four.}
Here $\theta_j=1/2+1/(2j-2)\le2/3$. Fix
$0<\eta<677/1000-2/3$. Baker and Harman \cite[(7.1)]{BH},
in the form \cite[Lemma~19]{KP}, give $\gg\pi(x)$ primes $p\le x$
with a prime factor $q>p^{677/1000}$ of $p-1$. Discard the
finitely many $p\mid b$. If $q\nmid\ord_p(b)$, then
$q\ord_p(b)\mid p-1$, and
$\ord_p(b)\le(p-1)/q<p^{323/1000}$. Following
\cite[Lemma~20]{KP}, put $J=\lfloor x^{323/1000}\rfloor$.
Each such $p$ divides $P=\prod_{i=1}^J(b^i-1)$, and
\[
 \#\{p:p\mid P\}\le\frac{\log P}{\log 2}
 \le\frac{J(J+1)\log b}{2\log 2}
 \ll_b x^{646/1000}=o(\pi(x)).
\]
The remaining primes satisfy $\ord_p(b)\ge q>p^{\theta_j+\eta}$.
If $\Pi_b(z)$ counts primes up to $z$ satisfying this order condition
and $p\nmid b$, then $\Pi_b(z)\ge \upsilon_b z/\log z$ for large $z$, with
$\upsilon_b>0$. For $u=X^\delta$ and $v=X^{1/3}$ partial summation gives
\[
 S_{b,j,\eta}(X,\delta)
 =\frac{\Pi_b(v)}v-\frac{\Pi_b(u)}u+\int_u^v\frac{\Pi_b(z)}{z^2}\,dz
 \ge \upsilon_b\log\frac1{3\delta}-O(1/\log u).
\]
Thus \cref{lem:moving} gives the claimed individual densities.

\emph{The two shortest lengths.}
If $p\equiv-1\pmod{8b}$, then $p\nmid b$, $p\equiv7\pmod8$
and $(2/p)=1$. For odd primes $q\mid b$, quadratic reciprocity
gives
\[
 \left(\frac qp\right)=(-1)^{(q-1)/2}\left(\frac pq\right)
 =(-1)^{(q-1)/2}\left(\frac{-1}q\right)=1.
\]
Hence $b$ lies in the group of squares of odd order $(p-1)/2$.
One unit cannot vanish, and two powers summing to zero would give
$-1\in\langle b\rangle$ after division by one of them, impossible
since $-1$ has order two. All multiples of $p$ therefore belong to
both sets. By the prime number theorem for progressions
\cite[Section~11.3]{MVclassical} and partial summation,
$\sum_{p\equiv-1\bmod 8b}1/p=\infty$. The density of integers
avoiding these primes up to $z$ is, by the Chinese remainder theorem,
\[
 \prod_{\substack{p\le z\\p\equiv-1\bmod 8b}}(1-1/p)
 \le\exp\!\left(-\sum_{\substack{p\le z\\p\equiv-1\bmod 8b}}\frac1p\right)
 \longrightarrow0 .
\]
This proves $\dens A_{b,1}=\dens A_{b,2}=1$.

\emph{Finite collections.}
For sets of multiples $A_1,\ldots,A_\ell$ having natural densities,
\eqref{eq:allbasegap} and partial summation identify each density
with $d(A_i)$. Replace every $A_i$ by $\mathcal F_Y(A_i)$. The probability
of changing any answer under $\Prob_X$ has upper limit at most
\[
 \sum_{i=1}^\ell\bigl(d(A_i)-\delta_Y(A_i)\bigr).
\]
The same bound holds for the limiting indicators in the model,
since $\{W_Y\in \mathcal F_Y(A_i)\}\subseteq\bigcup_Z\{W_Z\in A_i\}$.
For fixed $Y$ the two periodic laws agree in the limit, by finite
inclusion--exclusion using the least common multiples of the
generators. Thus the upper limit of the discrepancy on any event
of the finite vector is at most twice the displayed sum. This tends
to zero as $Y\to\infty$. We can include any fixed divisibility
condition in this argument.

\emph{Recovering the minimum.}
A solution of length three gives length $b+2$ by one split and
length six by repetition. Thus $A_{b,m_b}\subseteq A_{b,3}$.
For every integer $k\ge m_b$ we obtain
\[
 \{\max(M_b,m_b)>k\}
 =E_{b,k}=\bigcap_{\substack{1\le j\le k\\j\ne3}} A_{b,j}.
\]
Below $m_b$ the tail equals one. Taking the increasing limits of
the finitely many indicators on the right gives the corresponding
model tail, since all indicators equal to one in the limit already
equal one at a common finite cutoff. Differences of successive tails
give convergence of the point masses. For a cutoff $K\ge m_b$ the
sum of the absolute errors at values $>K$ is at most
$\Prob_X(M_b>K)+\Prob(\Mcal_b>K)$, uniformly small by
\eqref{eq:tail}. For moments of order $r>0$ the error there is
at most $K^{-1}(\E_X M_b^{r+1}+\E\Mcal_b^{r+1})$, also tending
uniformly to zero. This proves \textup{(i)}. If \textup{(ii)(a)}
holds, the full intersection can be used at every level, proving
\textup{(d)}. Since $A_{b,3}\setminus E_{b,3}$ lies in the union
of the complements of $A_{b,1}$ and $A_{b,2}$, it has density zero.
Hence \textup{(a)} and \textup{(b)} are equivalent.

\emph{What one moment detects.}
Write $d_{b,k}=d(E_{b,k})=\Prob(\Mcal_b>k)$ and
$\Delta_r(k)=(k+1)^r-k^r$. For $r>0$ the increments are positive.
The identity $u^r=\sum_{0\le k<u}\Delta_r(k)$ for integers $u\ge1$
gives
\[
 L_{b,r}=\sum_{k\ge0}\Delta_r(k)d_{b,k},\qquad
 \E_X M_b^r=\sum_{k\ge0}\Delta_r(k)\Prob_X(E_{b,k}).
\]
For each finite truncation, \eqref{eq:allbasegap} gives convergence
of the logarithmic mean to the corresponding partial sum, and the
ordinary lower limit is at least that sum. To control the logarithmic
remainder from $k\ge K$, use
$0\le u^r-\min(u,K)^r\le u^{r+1}/K$. With
$H_s(t)=\sum_{n\le t}M_b(n)^s\ll_{b,s}t$ by \cref{thm:tail},
partial summation gives
\[
 \frac1{\log X}\sum_{n\le X}\frac{M_b(n)^s}{n}
 =\frac{1}{\log X}\left(\frac{H_s(X)}X+
             \int_1^X\frac{H_s(t)}{t^2}\,dt\right)\ll_{b,s}1
 \qquad(X\ge2).
\]
Taking $s=r+1$ bounds the remainder by $O_{b,r}(1/K)$. Thus the
logarithmic mean tends to $L_{b,r}$ and the ordinary lower limit
is at least $L_{b,r}$. If the latter were larger, some $\epsilon>0$
would give $H_r(t)/t\ge L_{b,r}+\epsilon$ for all large $t$,
contradicting the same identity with $s=r$.

Part \textup{(d)} gives \textup{(c)} by taking $r=1$. Assuming \textup{(c)},
choose $X_i\to\infty$ along which $\Prob_{X_i}(E_{b,3})$ tends to
its upper limit. Retain only $k<K$ in the ordinary expansion, where
$K>3$. Taking lower limits for the other finitely many terms gives
\[
 \Delta_r(3)\limsup_X\Prob_X(E_{b,3})
 \le L_{b,r}-\sum_{\substack{0\le k<K\\k\ne3}}\Delta_r(k)d_{b,k}.
\]
As $K\to\infty$ the right side tends to $\Delta_r(3)d_{b,3}$.
Division by $\Delta_r(3)>0$ and the reverse lower bound prove
\textup{(b)}, completing \textup{(ii)}.

\emph{Positive mass at an exact minimum.}
For $k\ge6$ let $D=(b^k-1)/(b-1)=1+b+\cdots+b^{k-1}$. Thus
$(D,b)=1$ and $M_b(D)\le k$. In any nonempty vanishing sum
modulo $D$, reduce the exponents modulo $k$ using $b^k\equiv1$.
Whenever $b$ copies of $b^i$ occur, replace them by one copy
of $b^{i+1}$, using $1$ for $i=k-1$. Each replacement decreases
the number of terms by $b-1$ and leaves at least one. At termination
the multiplicities $a_i$ satisfy
\[
 0<\sum_{i=0}^{k-1}a_i b^i\le b^k-1=(b-1)D,\qquad
 \sum_{i=0}^{k-1}a_i b^i\equiv0\pmod D,\qquad 0\le a_i<b.
\]
The sum is $lD$ with $1\le l\le b-1$. Its unique base-$b$
expansion has $a_i=l$ throughout. Thus the original length was at
least $\sum_i a_i=kl\ge k$, proving $M_b(D)=k$.

Take $y=e^T>D$ and condition on $W_y=D$, an event of probability
$D^{-1}\prod_{p\le y}(1-1/p)>0$. For $Z\ge y$ the remaining
product $R_Z=\prod_{y<p\le Z}p^{Z_p}$ is independent of this event.
Its conditional probability of being divisible by $d'$ is $1/d'$
if all prime factors of $d'$ lie in $(y,Z]$, and zero otherwise.
Hence \cref{lem:sixsteps} applies to $R_Z$ with fixed initial
factor $D$, since $V_y(R_Z)=1$. Except with conditional probability
$O_{b,D}(T^{-\nu})$, at each adjunction the subgroup size exceeds
$\sqrt p(\log p)^2$. By \cref{lem:sixcosets} the construction in
the proof of \cref{lem:onescale} then lifts the given $k$ exponents,
without splitting, from $D$ through to $(DR_Z)^{(b)}$.
For $T$ sufficiently large this yields
\[
 \Prob(W_Z\notin A_{b,k}\mid W_y=D)\ge\tfrac12
 \qquad(Z\ge y).
\]
Solubility decreases under divisibility. Continuity from above,
taking integral $Z$ tending to infinity, therefore gives
\[
 \Prob\left(\{\exists Z:D\mid W_Z\}\cap
        \bigcap_{Z\ge1}\{W_Z\notin A_{b,k}\}\right)
 \ge \tfrac12\Prob(W_y=D)>0.
\]
By the finite collection argument this is the natural density of
$\{n:D\mid n,\ n\notin A_{b,k}\}$. Every such $n$ satisfies
$k=M_b(D)\le M_b(n)\le k$. This proves positive lower density.
For $k>m_b$ both tails in $\{M_b=k\}=E_{b,k-1}\setminus E_{b,k}$
have natural densities by \textup{(i)}. For $k\ge6$ this includes
$k\ge7$ or $b\le3$. Under the equivalent conditions of \textup{(ii)}
the argument applies to every pair of tails.
\end{proof}

\subsection{Simultaneous comparison of infinitely many lengths}
A single set of successful lifts controls all lengths at least six.
This permits a comparison of entire sets without summing an error
over infinitely many coordinates. For $s=6,7$ let $\mathcal L_s(n)$ denote the set of all integers
$j\ge s$ for which the congruence defining $A_{b,j}$ is soluble.
Let $\mathcal L_s^\infty=\bigcap_{Y\ge1}\mathcal L_s(W_Y)$.
These random sets are viewed as sequences of indicators with the
product sigma algebra. For two random objects write $d_{\rm TV}$
for the supremum of the absolute difference of their probabilities
over all measurable events.

\begin{corollary}\label[corollary]{cor:vectorlengths}
For every fixed $b\ge2$ there exists $\gamma_b>0$ such that for every $A>0$,
\begin{align*}
 d_{\rm TV}(\mathcal L_6(n),\mathcal L_6^\infty)
       &\ll_b(\log X)^{-\gamma_b},\\
 d_{\rm TV}(\mathcal L_7(n),\mathcal L_7^\infty)
       &\ll_{b,A}(\log X)^{-A}.
\end{align*}
Here $n$ is uniform up to $X$. The same estimates hold respectively
for the laws of $\max(M_b(n),K_s(b))$ and
$\max(\Mcal_b,K_s(b))$, where
\[
 K_s(b)=\max_{1\le j<s}
 \min_{\substack{a\in\N,\ d\in\mathbb Z_{\ge0}\\aj+d(b-1)\ge s}}
 \bigl(aj+d(b-1)\bigr).
\]
In particular $K_6(b)\le10$ and $K_7(b)\le12$ uniformly in $b$.
\end{corollary}

\begin{proof}
Let $y=e^T$ and take $T$ large. Under any law satisfying
\eqref{eq:dom}, \cref{lem:sixsteps} with initial factor $1$
allows us to adjoin to $V_y(n)$ all primes $p>y$ dividing
$n^{(b)}$ in increasing order. Put $\epsilon_6(T)=T^{-\nu}$
and $\epsilon_7(T)=e^{-cT}$, with the constants of that lemma.
For each $s$ the corresponding exceptional probability is
$O_b(\epsilon_s(T))$. Outside it all adjoined primes occur simply
and the subgroups have size $>\sqrt p(\log p)^2$ for $s=6$, or
$>p^{12/25}$ for $s=7$. As $12/25-7/15=1/75>0$,
\cref{lem:sixcosets} gives the prescribed coset condition at
every $j\ge s$ in the respective cases. At a step $m\mapsto mp$
we may therefore lift the $j$ exponents of any solution at $m$,
and any solution at $mp$ reduces to one at $m$. Both inclusions
hold for the entire set at once. Induction gives
\[
 \Prob\{\mathcal L_s(n)\ne\mathcal L_s(V_y(n))\}
       \ll_b\epsilon_s(T).
\]
In the model, $V_y(W_Z)=W_y^{(b)}$ for $Z\ge y$. As
$\mathcal L_s(W_Z)$ decreases, its event of disagreement with
$\mathcal L_s(W_y)$ increases to that of disagreement of the
intersection with $\mathcal L_s(W_y)$. Indeed, any missing length
is lost at a finite cutoff. Thus the preceding bound also gives
$\Prob(\mathcal L_s^\infty\ne\mathcal L_s(W_y))\ll_b\epsilon_s(T)$.

For any measurable event, the difference of its indicators in a
coupling is bounded in absolute value by the indicator of unequal
outcomes. Moreover, applying the same measurable map to two laws
cannot increase their total variation, by taking inverse images.
Using these facts and $\mathcal L_s(W_y)=\mathcal L_s(W_y^{(b)})$
we obtain
\[
 d_{\rm TV}(\mathcal L_s(n),\mathcal L_s^\infty)
 \le d_{\rm TV}(V_y(n),W_y^{(b)})+O_b(\epsilon_s(T)).
\]
Put $L=\log X$. For $s=6$ take $T=L/(1000\log L)$.
By \cref{lem:approx} the right side is
$O_b(L^{-10}+(\log L/L)^\nu)=O_b(L^{-\min(1,\nu/2)})$.
For $s=7$ take $T=L/(D\log L)$ with $D$ chosen for exponent $A$
as in \cref{lem:approx}. Then $cT\ge A\log L$ for large $L$ and
the two errors are $O_{b,A}(L^{-A})$.

Finally, any length $j$ gives $aj+d(b-1)$ by repeating the sum
$a$ times and then splitting $d$ times. If $j=M_b(n)<s$, choose
the shortest such length at least $s$. It is at most $K_s(b)$.
If $j\ge s$, then $j=\min\mathcal L_s(n)$. Thus in both cases
\[
 \max(M_b(n),K_s(b))
     =\max\bigl(\min\mathcal L_s(n),K_s(b)\bigr).
\]
In the model the minima on the right increase and are bounded
by $\max(\Mcal_b,K_s(b))$ almost surely. They eventually stabilize
at an integer belonging to every one of the nested sets, necessarily
the minimum of their intersection. The identity therefore passes
to the limit, and applying the same map to both random sets gives
the two bounds for the minima. Taking $d=0$ and
$a=\lceil s/j\rceil$ shows $K_s(b)\le\max_{j<s}(s+j-1)=2s-2$.
\end{proof}

%% file: sections/s13.tex
\section{An obstruction in the prime divisors of the index}\label{sec:weakorder}
Length three is the only case left open by \cref{th:everybase}.
For that length \cref{lem:moving} uses primes with order larger
than $p^{3/4+\eta}$ for some fixed $\eta>0$. If the ordinary
limits fail, these primes have bounded reciprocal mass along a
sequence of scales. We show that on those same scales a positive
share of the reciprocal mass must then come from primes for which
the index has a divisor in a specified range.

\Cref{fig:bases} shows how the algebraic criterion for splitting
enters two different analytic arguments. We first treat one base
and defer uniform estimates for several bases to \cref{sec:joint}.
\input{diagrams/bases}

\subsection{An unconditional disjunction}
For $p\nmid b$ write $i_b(p)=(p-1)/\ord_p(b)$ for the index of
$\langle b\rangle$ in $\F_p^\times$. For $0<\alpha<1/4$ put
\[
 \mathcal R_\alpha(b)=
 \{p\nmid b:\text{ some prime }q\mid i_b(p)
                      \text{ satisfies }\log p<q\le p^\alpha\}.
\]
The letters $p,q$ denote primes. The next statement separates
the occurrence of these intermediate divisors from the case of a
large order. For $0<\alpha<\tau\le1/4$ define
\begin{equation}\label{eq:widthconstant}
 c(\alpha,\tau)=1-\log\frac{1}{2\tau}
                   -\frac12\left(\log\frac{\tau}{\alpha}\right)^2.
\end{equation}

\begin{theorem}[Index divisors or large order]\label{th:width}
Let $b\ge2$ be fixed and $N(x)=\pi(2x)-\pi(x)$. For
$0<\alpha<\tau\le1/4$ we have
\begin{align}
 \liminf_{x\to\infty}\frac{1}{N(x)}
 \#\{x<p\le2x:\ p\in\mathcal R_\alpha(b)
        \ \text{or}\ \ord_p(b)>p^{1-\tau}\}
 \ \ge\ c(\alpha,\tau).\label{eq:disjunction}
\end{align}
If the equivalent conditions of \cref{th:everybase}\textup{(ii)}
fail, there is a sequence $X_i\to\infty$ on which for every fixed
$0<\alpha<1/4$,
\begin{equation}\label{eq:forcedwidth}
 \liminf_{\delta\downarrow0}\liminf_{i\to\infty}
 \frac{1}{\log(1/(3\delta))}
 \sum_{\substack{X_i^\delta<p\le X_i^{1/3}\\
                 p\in\mathcal R_\alpha(b)}}\frac1p
 \ \ge\ c(\alpha,1/4).
\end{equation}
For $\alpha=1/8$ the lower bound is
$1-\log 2-(\log 2)^2/2>0.0666$.
\end{theorem}

\begin{proof}
\emph{Small prime powers.}
Take $x>b$ and put $L=\log x$. For a function $f$ on the
primes define its average over the interval by
\[
 \mathbb A_x f=\frac1{N(x)}\sum_{x<p\le2x} f(p).
\]
The prime number theorem gives $N(x)\sim x/L$. We first prove
that for any fixed $\epsilon>0$, outside $o(N(x))$ primes,
\begin{equation}\label{eq:smallpartwidth}
 \prod_{q\le\log p}q^{v_q(p-1)}\le x^\epsilon,\qquad
 q^2\nmid p-1\quad\text{for every prime }q>L .
\end{equation}
For the first assertion, the logarithm of the product is at most
\[
 B(p)=\sum_{q\le2L}\log q
       \sum_{\substack{a\ge1\\q^a\le2x}}\ind_{\{q^a\mid p-1\}} .
\]
For $2\le d\le x^{3/4}$, Brun--Titchmarsh \cite[Theorem~2]{MVlarge}
bounds the count $N_d(x)=\#\{x<p\le2x:p\equiv1\pmod d\}$ by
\begin{equation}\label{eq:dyadicBTindex}
 N_d(x)\le\frac{2x}{\varphi(d)\log(x/d)}
         \ll\frac{N(x)}{\varphi(d)} .
\end{equation}
Hence the terms with $q^a\le\sqrt x$ contribute to $\mathbb A_x B$
at most a constant times
\[
 \sum_{q\le2L}\log q\sum_{a\ge1}\frac1{q^{a-1}(q-1)}
 =\sum_{q\le2L}\frac{q\log q}{(q-1)^2}
 \ll\sum_{q\le2L}\frac{\log q}q\ll\log L.
\]
For the last estimate integrate the bound
$\sum_{q\le z}\log q\ll z$ by parts. For each $q$ let $a_0$ be
the first exponent with $q^{a_0}>\sqrt x$. Only integers
$p\equiv1\pmod{q^{a_0}}$ can contribute terms with $a\ge a_0$.
There are at most $x/q^{a_0}+1\le\sqrt x+1$ of them, each
contributing at most $v_q(p-1)\log q\le\log(2x)$. Their total
contribution to the mean is at most
\[
 \frac{\pi(2L)(\sqrt x+1)\log(2x)}{N(x)}
 \ll L^3/\sqrt x=o(1).
\]
Thus the proportion with $B(p)>\epsilon L$ is
$O(\log L/(\epsilon L))=o(1)$ by Markov's inequality.
For the second assertion, summing $\pi(z)\ll z/\log z$ on
$2^iL<q\le2^{i+1}L$ gives
$\sum_{q>L}q^{-2}\ll\sum_{i\ge0}2^{-i}/(L\log L)$.
Even counting all integers $p$, the exceptional number is at most
\[
 \sum_{L<q\le\sqrt{2x}}\left(\frac{x}{q^2}+1\right)
       \ll \frac{x}{L\log L}+\sqrt x=o(N(x)).
\]

\emph{Removing the largest factors of the index.}
We will use the following estimate several times. For $2\le u<v$,
\[
 \sum_{u<q\le v}\frac1{q-1}
 \ll \sum_{0\le i<\lceil\log(v/u)/\log 2\rceil}
          \frac{\pi(2^{i+1}u)}{2^iu}
 \ll \frac{1+\log(v/u)}{\log u}.
\]
By \eqref{eq:dyadicBTindex}, the proportion with any
$q\mid p-1$ in $(\sqrt x,\sqrt x L^2]$ is
$O(\log L/L)$, since $\sqrt x L^2\le x^{3/4}$ for large $x$.
If $q\mid i_b(p)$ with $q>\sqrt x L^2$, then
\[
 \ord_p(b)=\frac{p-1}{i_b(p)}\le\frac{p-1}q<\frac{2\sqrt x}{L^2}.
\]
Consequently each such $p$ divides
$P=\prod_{m=1}^{J}(b^m-1)$ for $J=\lfloor2\sqrt x/L^2\rfloor$.
Since $p>x$, the number is at most
\[
 \frac{\log P}{\log x}
 \le \frac{J(J+1)\log b}{2L}\ll_b x/L^5=o(N(x)).
\]
Outside all these exceptional sets, no prime factor of $i_b(p)$
exceeds $\sqrt x$.

\emph{The two possibilities for failure.}
Choose $\alpha<\sigma<\tau$ and $0<\epsilon<\tau-\sigma$.
Suppose $p\notin\mathcal R_\alpha(b)$ and
$\ord_p(b)\le p^{1-\tau}$. Write $i_b(p)=i_0 i_1$ with $i_0$
the part supported on $q\le\log p$. Outside the exceptions,
$i_0\le x^\epsilon$ by \eqref{eq:smallpartwidth}. Thus
\[
 i_1=\frac{p-1}{\ord_p(b)i_0}
 \ge (1-1/p)p^\tau x^{-\epsilon}
 \ge\tfrac12 x^{\tau-\epsilon}>x^\sigma
\]
for all sufficiently large $x$. The integer $i_1$ is squarefree by
\eqref{eq:smallpartwidth}, and each prime factor is $>p^\alpha$
by the exclusion of $\mathcal R_\alpha(b)$. All such factors
therefore lie in $(x^\alpha,\sqrt x]$. If none exceeds $x^\sigma$,
there must be at least two distinct factors, since $i_1>x^\sigma$.
Define
\[
 U(p)=\sum_{x^\sigma<q\le\sqrt x}\ind_{\{q\mid p-1\}},\qquad
 V(p)=\sum_{x^\alpha<q\le x^\sigma}\ind_{\{q\mid p-1\}} .
\]
As $i_1\mid p-1$, the proportion on which both alternatives fail
is at most $\mathbb A_x U+\mathbb A_x\binom V2+o(1)$.

\emph{Averages over prime and semiprime moduli.}
Let $Q=\sqrt x/L^{12}$ and $I(x)=\int_x^{2x}dt/\log t$.
We use Bombieri--Vinogradov \cite[Section~1, p.~3]{BV} in the form
\begin{equation}\label{eq:bvindices}
 \sum_{d\le Q}\left|N_d(x)-\frac{I(x)}{\varphi(d)}\right|
 \ll x/L^3 .
\end{equation}
To see the conversion, let
$\psi_d(t)=\sum_{q^a\le t,\ q^a\equiv1\bmod d}\log q$,
where $a\ge1$, and let $\vartheta_d(t)$ retain only $a=1$.
The cited theorem with upper endpoint $2x$ and exponent $5$ gives
\[
 \sum_{d\le Q}\sup_{x\le t\le2x}
 \left|\psi_d(t)-\frac{t}{\varphi(d)}\right|
 \ll xL^{-5}+\sqrt x\,Q(\log(2xQ))^6\ll xL^{-5}.
\]
Each prime $q\le\sqrt{2x}$ contributes at most $\log(2x)$
through all its higher powers. Thus replacing $\psi_d$ by
$\vartheta_d$ costs $O(Q\sqrt x\log(2x))$ in this estimate.
For $R_d(t)=\vartheta_d(t)-t/\varphi(d)$, partial summation gives
\[
 N_d(x)-\frac{I(x)}{\varphi(d)}
 =\frac{R_d(2x)}{\log(2x)}-\frac{R_d(x)}{\log x}
    +\int_x^{2x}\frac{R_d(t)}{t(\log t)^2}\,dt .
\]
Taking absolute values and summing proves \eqref{eq:bvindices}.

For $U$ the interval $(Q,\sqrt x]$ costs $O(\log L/L)$ in the
mean by \eqref{eq:dyadicBTindex} and the reciprocal sum estimate
above. The same error permits restoring that interval in the main
term. For the pairs in $\binom V2$ each modulus $q_1q_2$ occurs
only once by unique factorization. Since $2\sigma<1/2$, even
when $\tau=1/4$, we have $q_1q_2\le x^{2\sigma}<Q$ eventually.
Consequently \eqref{eq:bvindices} gives
\begin{align*}
 \mathbb A_x U
 &=\frac1{N(x)}\sum_{x^\sigma<q\le\sqrt x}N_q(x)
 =\frac{I(x)}{N(x)}\sum_{x^\sigma<q\le\sqrt x}\frac1{q-1}
    +O(\log L/L),\\
 \mathbb A_x\binom V2
 &=\frac1{N(x)}\sum_{x^\alpha<q_1<q_2\le x^\sigma}N_{q_1q_2}(x)\\
 &=\frac{I(x)}{2N(x)}
 \left\{\left(\sum_{x^\alpha<q\le x^\sigma}\frac1{q-1}\right)^2
       -\sum_{x^\alpha<q\le x^\sigma}\frac1{(q-1)^2}\right\}
       +O(L^{-2}).
\end{align*}
The diagonal is $O(x^{-\alpha})$ by comparison with the sum over
integers. For fixed $0<a<d$ Mertens' theorem gives
\[
 \sum_{x^a<q\le x^d}\frac1{q-1}
 =\sum_{x^a<q\le x^d}\frac1q+O(x^{-a})
 =\log(d/a)+o(1).
\]
Since $I(x)/N(x)\to1$, the proportion of failures has upper limit
at most $\log(1/(2\sigma))+\tfrac12(\log(\sigma/\alpha))^2$.
Taking the complement and then $\sigma\uparrow\tau$ proves
\eqref{eq:disjunction}.

\emph{A single sequence for all widths.}
Suppose now that $A=A_{b,3}$ has no natural density. Use the
notation $\mathcal F_Y(A),\delta_Y(A),d$ for this $A$ from \cref{lem:onescale}.
By \eqref{eq:allbasegap}, $\liminf_X\Prob_X(A)\ge d$, so some
$\epsilon_0>0$ and $X_i\to\infty$ satisfy
$\Prob_{X_i}(A)\ge d+\epsilon_0$ for every $i$. Fix
$\eta>0$ and $0<\delta<1/3$. We claim
\begin{equation}\label{eq:boundedSwidth}
 \limsup_i S_{b,3,\eta}(X_i,\delta)\le\max(1,\epsilon_0^{-1}).
\end{equation}
If the upper limit $s$ exceeds one, pass to a subsequence tending
to $s$, allowing $s=\infty$. For each fixed $Y$, subtract the
probability of $\mathcal F_Y(A)$ and use \eqref{eq:deleteallbases} to get
\[
 d+\epsilon_0-\delta_Y(A)\le s^{-1}+C_{\rm del}(d-\delta_Y(A))/\delta.
\]
Sending $Y\to\infty$ gives $\epsilon_0\le1/s$. The resulting bound
is independent of $\eta,\delta$ and of the chosen subsequence.

Take $\alpha<\tau<1/4$, $\eta=1/4-\tau$,
$u=X_i^\delta$ and $v=X_i^{1/3}$. Let $\Pi_{\alpha,\tau}(z)$ count the primes in
$(z,2z]$ satisfying the disjunction in \eqref{eq:disjunction}.
For fixed $\epsilon>0$, once $i$ is sufficiently large,
$\Pi_{\alpha,\tau}(z)\ge(c(\alpha,\tau)-\epsilon)N(z)$ for \emph{all} $z\ge u$.
To pass from these counts to reciprocal sums, note that
$z<p\le2z$ is equivalent to $p/2\le z<p$. Thus a prime
contributes only if $u<p\le v$, and in that case its contribution
is bounded by
\[
 \int_u^{v/2}\ind_{\{p/2\le z<p\}}\,\frac{dz}{z^2}
 \le\int_{p/2}^p\frac{dz}{z^2}=\frac2p-\frac1p=\frac1p.
\]
The primes satisfying both alternatives may be counted twice
in the sum of their separate upper bounds. Since
$1-\tau=\theta_3+\eta$, interchanging the finite sum and the
integral gives
\begin{align*}
 \sum_{\substack{u<p\le v\\p\in\mathcal R_\alpha(b)}}\frac1p
   + S_{b,3,\eta}(X_i,\delta)
 &\ge\int_u^{v/2} \Pi_{\alpha,\tau}(z)\frac{dz}{z^2}\\
 &\ge (c(\alpha,\tau)-\epsilon)\int_u^{v/2} N(z)\frac{dz}{z^2}.
\end{align*}
The prime number theorem, uniformly for $z\ge u$, gives for fixed
$\delta$
\[
 \int_u^{v/2}N(z)\frac{dz}{z^2}
 =(1+o(1))\log\frac{\log(v/2)}{\log u}
 =\log\frac1{3\delta}+o(1).
\]
Divide by $\log(1/(3\delta))$, take the lower limit over $i$ and
use \eqref{eq:boundedSwidth}. The resulting lower bound for the
normalized reciprocal sum is
\[
 c(\alpha,\tau)-\epsilon
 -\frac{\max(1,\epsilon_0^{-1})}{\log(1/(3\delta))}.
\]
Let $\delta\downarrow0$, then $\epsilon\downarrow0$ and
$\tau\uparrow1/4$. This proves \eqref{eq:forcedwidth}. The
sequence depended only on the deviation of $\Prob_X(A)$ from $d$.
\end{proof}

\subsection{Prime levels for a single base}
To turn the disjunction into a lower bound for the frequency of
large orders, it suffices to bound the union of the events
$q\mid i_b(p)$. We first describe the number field attached to one
such event. The algebraic calculation will also be used when the
base varies. Only the estimate for the number of splitting primes
requires a zero-free hypothesis.

\begin{lemma}[Splitting at one prime level]\label[lemma]{lem:kummercounter}
Let $q$ be prime, let $\zeta_q$ be a primitive $q$th root of unity,
and suppose $b\ge2$ is an integer that is not a $q$th power.
Put $K=K_{b,q}=\mathbb Q(\zeta_q,b^{1/q})$ and write $n_K$ and
$\Delta_K$ for its degree over $\mathbb Q$ and its discriminant.
Then
\[
 n_K=q(q-1),\qquad
 \frac{\log|\Delta_K|}{n_K}\le
 \frac{q-2}{q-1}\log q+\frac{\log(q^q b^{q-1})}{q}
 \le2\log q+\log b .
\]
For $p\nmid bq$, the prime $p$ splits completely in $K$ if and
only if $q\mid i_b(p)$. Suppose in addition that the Dedekind zeta
function of $K$ has no zeros in $\Re s>1-\alpha$, with
$0<\alpha\le1/2$. For $x\ge3$ we then have, with an absolute
implied constant,
\begin{align*}
 &\#\{x<p\le2x:p\nmid b,\ q\mid i_b(p)\}\\
 &\qquad\ll\frac{x}{q(q-1)\log x}
       +x^{1-\alpha}\left(\frac{2\log q+\log b}{\alpha}+\log(2x)\right).
\end{align*}
\end{lemma}

\begin{proof}
Write $F=\mathbb Q(\zeta_q)$ and $\beta=b^{1/q}$. The degree of
$F$ is $q-1$ by Eisenstein at $q$ applied to
$\Phi_q(t+1)=((t+1)^q-1)/t$. There is a prime $r\mid b$ with
$q\nmid v_r(b)$ by the hypothesis on $b$. If $\beta\in F$, taking
norms in $\beta^q=b$ would give
\[
 q\,v_r(\mathrm N_{F/\mathbb Q}\beta)=(q-1)v_r(b),
\]
impossible modulo $q$. Now $K/F$ is Galois, since it contains all
the roots $\zeta_q^a\beta$, $0\le a<q$, of $t^q-b$. The map
$\sigma\mapsto\sigma(\beta)/\beta$ injects its Galois group into
$\langle\zeta_q\rangle$ and is a homomorphism since $\sigma$
fixes $\zeta_q$. This nontrivial subgroup has order $q$, proving
$n_K=q(q-1)$. The same roots generate $K$ over $\mathbb Q$, since
their ratios include $\zeta_q$, so $K/\mathbb Q$ is Galois as well.

For the discriminant, the powers of $\zeta_q$ up to degree $q-2$
form a basis of the order $\mathbb Z[\zeta_q]$. Its absolute
discriminant is
\[
 \left|\mathrm N_{F/\mathbb Q}\Phi_q'(\zeta_q)\right|
 =\frac{q^{q-1}}{|\mathrm N_{F/\mathbb Q}(\zeta_q-1)|}
 =q^{q-2},
\]
since $\Phi_q(1)=q$. Thus $|\Delta_F|$ divides $q^{q-2}$.
Over the ring of integers of $F$, the basis
$1,\beta,\ldots,\beta^{q-1}$ of the order generated by $\beta$
has discriminant $\pm q^q b^{q-1}$, obtained by multiplying
$q(\zeta_q^a\beta)^{q-1}$ over $0\le a<q$. The relative field
discriminant $\mathfrak d_{K/F}$ divides the ideal generated by
this element. Indeed, locally the trace determinant of a suborder
differs from the full trace determinant by the square of the
change-of-basis determinant. The tower formula gives
\[
 |\Delta_K|
 =|\Delta_F|^q\,\mathrm N_{F/\mathbb Q}\mathfrak d_{K/F}
 \le q^{q(q-2)}(q^q b^{q-1})^{q-1}.
\]
Taking logarithms and dividing by $q(q-1)$ proves the bound.
The divisibilities also show that all $p\nmid bq$ are unramified.

For such $p$ the reductions of the roots of $t^q-b$ are distinct
since its discriminant is a unit at $p$. At a prime above $p$ the
Frobenius automorphism acts on their reductions by $z\mapsto z^p$.
It fixes all roots precisely when their reductions all belong to
$\F_p$. The roots generate $K$, and at an unramified prime the
decomposition group is generated by Frobenius. Thus complete
splitting is equivalent to $t^q-b$ having $q$ roots in $\F_p$.
By taking ratios and then multiplying one root by all $q$th roots
of unity, this is equivalent to $q\mid p-1$ and
$b\in(\F_p^\times)^q$. For a generator $g$ write $b=g^a$ in
$\F_p^\times$. Then $i_b(p)=\gcd(a,p-1)$, and when $q\mid p-1$
the congruence $qz\equiv a\bmod(p-1)$ is soluble exactly when
$q\mid a$. This proves the equivalence.

Under the additional hypothesis, apply Frei, Sofos and Widmer
\cite[Theorem~1.1]{FSW} to $K/\mathbb Q$ with parameter $\alpha$
and the identity conjugacy class, of relative size $1/n_K$.
Writing $\operatorname{Li}(z)=\int_2^z dt/\log t$, the number of
unramified completely split primes up to $2x$ is
\[
 \frac{\operatorname{Li}(2x)}{n_K}
 +O\!\left(\frac{(2x)^{1-\alpha}}{n_K}
       \log\bigl(|\Delta_K|^{1/\alpha}(2x)^{n_K}\bigr)\right).
\]
In our count $p=q$ is impossible since $i_b(p)\mid p-1$.
We can therefore use this cumulative count as an upper bound.
The stated estimate follows from the discriminant bound and
$\operatorname{Li}(2x)\ll x/\log x$.
\end{proof}

The threshold below is the value of $\alpha$ at which
$c(\alpha,1/4)$ changes sign. The dyadic criterion itself requires
only a strict inequality. A sufficiently wide zero-free region is
one way to obtain that inequality.

\begin{corollary}\label[corollary]{cor:weakorder}
Fix an integer $b\ge2$ and define
\[
 \alpha_*=\tfrac14\exp\!\bigl(-\sqrt{2(1-\log 2)}\bigr)
          =0.11421324\ldots .
\]
Fix $\alpha_*<\alpha<1/4$. If
\begin{equation}\label{eq:unionsplit}
 \limsup_{x\to\infty}
 \frac{\#((x,2x]\cap\mathcal R_\alpha(b))}{N(x)}
       <c(\alpha,1/4),
\end{equation}
then all the natural limits of \cref{th:everybase}\textup{(ii)}
exist. A sufficient condition is the uniform upper bound
\begin{equation}\label{eq:weakcount}
 \#\{x<p\le2x:\ p\nmid b,\ q\mid i_b(p)\}
       \ll_{b,\alpha}\frac{x}{q(q-1)\log x}+x^{1-\alpha}\log x
\end{equation}
for primes $\log x<q\le x^\alpha/(\log x)^4$. In turn it suffices
that for every sufficiently large prime $q$ the Dedekind zeta
function of $\mathbb Q(\zeta_q,b^{1/q})$ have no zeros in
$\Re s>1-\alpha$. In particular the boundary $177/200$ suffices.
\end{corollary}

\begin{proof}
Since $\log(1/(4\alpha))>0$, we have
\[
 c(\alpha,1/4)>0
 \iff\log(1/(4\alpha))<\sqrt{2(1-\log2)}
 \iff \alpha>\alpha_* .
\]
Call the upper limit in \eqref{eq:unionsplit} $r_\alpha$.
By continuity choose $\alpha<\tau<1/4$ with
$c(\alpha,\tau)>r_\alpha$. Put $\eta=1/4-\tau>0$. Subtracting
the count of $\mathcal R_\alpha(b)$ from the union in
\eqref{eq:disjunction} gives
\[
 \liminf_{x\to\infty}
 \frac{\#\{x<p\le2x:p\nmid b,\ \ord_p(b)>p^{3/4+\eta}\}}{N(x)}
 \ge c(\alpha,\tau)-r_\alpha>0.
\]
Take $\kappa=(c(\alpha,\tau)-r_\alpha)/2$. For fixed
$0<\delta<1/3$ and all large $X$, the count in the numerator
is at least $\kappa N(x)$ throughout
$X^\delta\le x\le X^{1/3}/2$. Integrating against $dx/x^2$
as in the proof of \cref{th:width} gives
\[
 \liminf_{X\to\infty}S_{b,3,\eta}(X,\delta)
 \ge \kappa\log(1/(3\delta)).
\]
This proves \eqref{eq:moving}. By \cref{lem:moving} the set
$A_{b,3}$ has a natural density, so \cref{th:everybase}\textup{(ii)}
applies.

Suppose next that \eqref{eq:weakcount} holds. For $x<p\le2x$,
a prime witnessing $p\in\mathcal R_\alpha(b)$ lies in
$(L,(2x)^\alpha]$ where $L=\log x$. Put $Q_0=x^\alpha/L^4$.
Counting a prime once for each witness up to $Q_0$ gives
\begin{align*}
 &\sum_{L<q\le Q_0}\#\{x<p\le2x:p\nmid b,\ q\mid i_b(p)\}\\
 &\ll_{b,\alpha}\frac{x}{L}\sum_{m>\lfloor L\rfloor}
           \left(\frac1{m-1}-\frac1m\right)
     +Q_0x^{1-\alpha}L\\
 &\ll_{b,\alpha}\frac{x}{L\lfloor L\rfloor}
                    +\frac{x}{L^3}=o(N(x)).
\end{align*}
For $Q_0<q\le(2x)^\alpha$ use $q\mid p-1$ and
\eqref{eq:dyadicBTindex}. Dividing by $N(x)$, this range costs
\[
 \ll\sum_{Q_0<q\le(2x)^\alpha}\frac1{q-1}
 \ll\frac{1+\log(2^\alpha L^4)}{\log Q_0}
 \ll_\alpha\frac{\log L}{L}=o(1).
\]
Thus $r_\alpha=0<c(\alpha,1/4)$.

Finally suppose the zero-free hypothesis holds for all sufficiently
large prime $q$. Since $b$ is fixed, for all large $x$ and
$L<q\le Q_0$ the hypothesis holds and
$q>\log b/\log 2\ge v_r(b)$ for every prime $r\mid b$.
Hence $b$ is not a $q$th power. Applying \cref{lem:kummercounter}
and using $\log q\le\alpha\log x$ gives
\[
 \frac{2\log q+\log b}{\alpha}+\log(2x)\ll_{b,\alpha}\log x,
\]
which yields \eqref{eq:weakcount} with a constant independent of $q$.
The choice $\alpha=23/200>\alpha_*$ gives $1-\alpha=177/200$.
\end{proof}

For instance, whenever \eqref{eq:weakcount} holds, the proof gives
$r_\alpha=0$. Two choices of parameters in \eqref{eq:widthconstant}
then give
\begin{align*}
 c(23/200,249/1000)
 &=1-\log(500/249)-\tfrac12\log^2(249/115)>0.0044,\\
 c(1/8,53/250)
 &=1-\log(125/53)-\tfrac12\log^2(212/125)>0.0024.
\end{align*}
These are lower bounds for the limiting lower proportions of
orders above $p^{0.751}$ and $p^{0.788}$, respectively. All
numerical comparisons of logarithms here and in \cref{th:width}
can be checked by putting $z=(u-1)/(u+1)$ for $1<u\le3$ and using
\[
 0<\log u-2\sum_{j=0}^{12}\frac{z^{2j+1}}{2j+1}
 \le\frac{2z^{27}}{27(1-z^2)} .
\]
This follows by integrating the geometric series for $2/(1-z^2)$.
These proportions do not give the quantitative estimate
\eqref{eq:quant}. Establishing \eqref{eq:unionsplit} unconditionally
for a fixed base, even $b=2$, would require further control of the
union of splitting events.

%% file: diagrams/bases.tex
\startmap
\node[block] (a) at (0,0) {\maphead{\mapref{Lemma}{lem:moving}}\\[2pt]Deleting a prime};
\node[block] (b) at (1,0) {\maphead{\mapref{Lemma}{lem:kummercounter}}\\[2pt]Splitting at a prime level};
\node[finite] (c) at (2,0) {\maphead{\maploc{ERH for (\ref*{eq:digfields})}{eq:digfields}}\\[2pt]Prime levels for each base};
\node[block] (d) at (0,1) {\maphead{\mapref{Theorem}{th:everybase}}\\[2pt]Reduction to length three};
\node[block] (e) at (1,1) {\maphead{\mapref{Theorem}{th:width}}\\[2pt]Necessary index mass};
\node[block] (f) at (2,1) {\maphead{\mapref{Lemma}{lem:jointorders}}\\[2pt]Orders in varying bases};
\node[finite] (g) at (0,2) {\maphead{\maploc{Zero-free half-plane}{cor:weakorder}}\\[2pt]Fixed base, $\Re s>177/200$};
\node[goal] (h) at (1,2) {\maphead{\mapref{Corollary}{cor:weakorder}}\\[2pt]Fixed-base convergence};
\node[goal] (i) at (2,2) {\maphead{\mapref{Theorem}{th:joint}}\\[2pt]Joint laws of lengths};
\draw[proofedge] (a) -- (d);
\draw[proofedge] (d) -- (e);
\draw[proofedge] (e) -- (h);
\draw[proofedge] (g) -- (h);
\draw[proofedge] (c) -- (f);
\draw[proofedge] (f) -- (i);
\draw[proofedge] (b.east) -- (1.5,0) -- (1.5,2) -- (h.east);
\draw[proofedge] (1.5,.5) -| ([xshift=-10mm]f.north);
\finishmap{The role of prime levels. The splitting criterion is algebraic. On the left, a zero-free half-plane supplies an upper estimate for one base. On the right, ERH gives an estimate uniform in the bases.}{fig:bases}

%% file: sections/s14.tex
\section{Joint laws for all lengths from three onwards}\label{sec:joint}

For every $j\ge3$ we have $j/(2j-2)\le3/4$. Thus a subgroup of
order greater than $p^{3/4}$ meets the criterion in
\cref{lem:fourier}\textup{(ii)} at every such length. One exceptional
set of primes suffices to compare all these lengths. For several bases
we retain the dependence induced by using the same modulus.

Our analytic hypothesis in this section is that the Dedekind zeta
functions of the fields
\begin{equation}\label{eq:digfields}
 K_{b,q}=\mathbb Q(\zeta_q,b^{1/q}),\qquad q\text{ prime},
\end{equation}
have no zeros in $\Re s>1/2$. Here $\zeta_q$ is a primitive $q$th root
of unity and $b$ runs over the bases in question. We refer to this
hypothesis as ERH for \eqref{eq:digfields}. For each fixed finite family,
it suffices to assume it for all sufficiently large $q$. The extended
Riemann hypothesis for all number fields is announced in
\cite[Theorem~1.1]{ERH}. The report \cite{MIT} records successful checks
of the formal statements and distinguishes these from the question of
their correspondence with the analytic assertions. All results below
that use the zero-free half-plane are stated conditionally.

\subsection{The random sets and their minima}
Fix a nonempty finite set $\mathcal B$ of integer bases $b\ge2$.
For $m\in\N$ let $\mathcal L_{b,3}(m)$ consist of the integers $j\ge3$
for which $m^{(b)}$ divides a sum of $j$ nonnegative powers of $b$,
allowing repetitions. As in \cref{cor:vectorlengths}, we use the
sigma algebra generated by the individual membership tests.
Define
\[
 \mathcal L_{b,3}^\infty=\bigcap_{Y\ge1}\mathcal L_{b,3}(W_Y),\qquad
 \mathbf L(m)=(\mathcal L_{b,3}(m))_{b\in\mathcal B},\qquad
 \mathbf L^\infty=(\mathcal L_{b,3}^\infty)_{b\in\mathcal B},
\]
where $W_Y=\prod_{p\le Y}p^{Z_p}$ uses the same $Z_p$ for all bases.
The intersection can be taken over integer $Y$, since $W_Y$ changes
only at primes. For a vector $\mathbf S=(S_b)_{b\in\mathcal B}$ of
nonempty sets of lengths put $h_{\mathcal B}(\mathbf S)=\max_b\min S_b$.

Omitting lengths one and two changes some minima. To quantify the
loss put $\kappa_2=3$ and $\kappa_b=4$ for $b\ge3$. We have
\begin{equation}\label{eq:mask}
 \max(\kappa_b,M_b(m))=
       \max(\kappa_b,\min\mathcal L_{b,3}(m)).
\end{equation}
Indeed, if $M_b(m)\ge3$, the minimum on the right equals $M_b(m)$ by
the elementary reductions in \cref{sec:lift}. Otherwise repeat a
one-term solution three times or a two-term solution twice.
In base two we can turn two terms into three by first making one
exponent positive modulo the order and then splitting that power.
For $b\ge3$ the threshold four is needed in general. Modulo $b+1$
every power is $1$ or $-1$. The sum $1+b$ vanishes, whereas a sum of
three powers is congruent to one of $\pm1,\pm3$, all nonzero modulo
$b+1\ge4$.

If $m\mid m'$, then $m^{(b)}\mid (m')^{(b)}$, so every set decreases
under divisibility. In the model its minimum is nondecreasing and,
by \eqref{eq:mask}, is bounded by $\max(4,\Mcal_b)$ almost surely.
Thus the minimum eventually equals a finite integer. This integer
belongs to every set by nesting, and no smaller length belongs to
the intersection. Consequently \eqref{eq:mask} holds in the limit
with $\Mcal_b$ and $\mathcal L_{b,3}^\infty$.
The argument so far concerns only minima. Below we prove that the
entire vector of sets eventually stabilizes under ERH.

\begin{theorem}[Joint distribution of lengths]\label{th:joint}
Let $n$ be uniform up to $X$, put $L=\log X$, $\ell=\log L$ and
$\rho_b=\log(2+\log b)$, and suppose $X$ is sufficiently large.
Assume ERH for \eqref{eq:digfields}. Uniformly for finite
$\mathcal B$, possibly depending on $X$,
\begin{equation}\label{eq:joint}
 d_{\rm TV}(\mathbf L(n),\mathbf L^\infty)
 \ll \min\left(1,\frac1L\sum_{b\in\mathcal B}(\ell+\rho_b)\right).
\end{equation}
For fixed $\mathcal B$ and $r\ge0$,
\begin{equation}\label{eq:jointwt}
 \sup_{|f(\mathbf S)|\le(1+h_{\mathcal B}(\mathbf S))^r}
 \left|\E_X f(\mathbf L(n))-\E f(\mathbf L^\infty)\right|
 \ll_{\mathcal B,r}\frac{\ell}{L}.
\end{equation}
The supremum runs over measurable tests, which may depend on $X$.
Both estimates remain valid if we append the coordinates
$\max(\kappa_b,M_b(n))$ and their limits $\max(\kappa_b,\Mcal_b)$.
In \eqref{eq:jointwt} the polynomial bound may then use the largest
of the appended coordinates in place of $h_{\mathcal B}$.
\end{theorem}

Two estimates enter the proof. The first bounds the reciprocal mass
of primes for which a lift might fail. The second compares the laws
of the small prime powers before any base factors are removed.
We shall apply this comparison on multiples of a specified prime.
This restriction will let us multiply the two savings.

\subsection{Large orders uniformly in the base}
The preceding section concerned a positive proportion of favorable
primes. We now need a summable estimate on the unfavorable primes.
For a fixed $b$ put
\[
 \mathcal D_b(t)=\{p>e^t:p\nmid b,\ \ord_p(b)\le p^{7/8}\}.
\]

\begin{lemma}\label[lemma]{lem:jointorders}
Assume ERH for \eqref{eq:digfields} at the base $b$. For $t$ larger
than an absolute constant and $\rho_b\le t/100$ we have, uniformly in $b$,
\begin{equation}\label{eq:digorder}
 \sum_{p\in\mathcal D_b(t)}\frac1p\ll\frac{\log t+\rho_b}{t}.
\end{equation}
\end{lemma}
\begin{proof}
Work in $x<p\le2x$ with $w=\log x\ge t$. Put
\[
 D=w^2(2+\log b)^2,\quad H=w+\log b,\quad
 U=\frac{\sqrt x}{w^2H},\quad V=\sqrt x\,w^2H .
\]
Since $H\le w(2+\log b)$, we have
\[
 \log D=2\log w+2\rho_b\le w/20,\qquad
 \log(w^2H)\le3\log w+\rho_b\le w/10
\]
for sufficiently large $t$. Hence $D\le x^{1/20}$ and
$x^{2/5}\le U<V\le x^{3/5}$. For $p\in\mathcal D_b(t)$ in this
interval the index satisfies
\[
 i_b(p)=\frac{p-1}{\ord_p(b)}\ge \tfrac12p^{1/8}\ge x^{1/9}.
\]
We separate the case when all prime divisors of the index are at most
$D$ and then consider three possible ranges of a larger prime divisor.

\emph{Small prime powers.}
Write $N(x)=\pi(2x)-\pi(x)\asymp x/w$ and
$T_D(p)=\sum_{q\le D}v_q(p-1)\log q$. For $q^a\le\sqrt x$,
Brun--Titchmarsh \cite[Theorem~2]{MVlarge} gives
\[
 \#\{x<p\le2x:q^a\mid p-1\}
 \le\frac{2x}{\varphi(q^a)\log(x/q^a)}
 \le\frac{4x}{w\varphi(q^a)}.
\]
Since $\sum_{a\ge1}1/\varphi(q^a)=q/(q-1)^2\le4/q$, these powers
contribute to the mean of $T_D$ at most
\[
 \frac{4x}{wN(x)}\sum_{q\le D}\frac{q\log q}{(q-1)^2}
 \ll\log D
\]
by Mertens' estimate. For each $q$ let $a_q$ be the first exponent
with $q^{a_q}>\sqrt x$. At most $x/q^{a_q}+1\le\sqrt x+1$
integers in the interval are $1$ modulo this power. For each of them
the total weight at $q$ is at most $\log(2x)$. The extra contribution
to the mean is therefore
\[
 \le\frac{D(\sqrt x+1)\log(2x)}{N(x)}
 \ll\frac{Dw^2}{\sqrt x}\ll1.
\]
If every prime dividing the index is at most $D$, then
$T_D(p)\ge\log i_b(p)\ge w/9$. Markov's inequality bounds the
proportion of such exceptional primes by $O((\log w+\rho_b)/w)$.

\emph{A prime divisor $D<q\le U$.}
For each prime $r\mid b$ we have $0<v_r(b)\le\log b/\log 2<D$.
Thus $b$ cannot be a $q$th power. The algebraic calculation in
\cref{lem:kummercounter} gives, for $K=K_{b,q}$,
\[
 n_K=[K:\mathbb Q]=q(q-1),\qquad
 \frac{\log|\Delta_K|}{n_K}
 \le\frac{q-2}{q-1}\log q+\frac{\log(q^q b^{q-1})}{q}
 \le2\log q+\log b.
\]
For $p\nmid b$ in our interval we have $p>q$, so $q\mid i_b(p)$
is equivalent to complete splitting in $K$.

For clarity, the estimate needed here also follows directly from
the prime ideal theorem. Let $\mathrm N\mathfrak p$ be the absolute
norm of a nonzero prime ideal of $K$ and put
\[
 \psi_K(z)=\sum_{\substack{\mathfrak p,\ a\ge1\\
                            (\mathrm N\mathfrak p)^a\le z}}
                       \log\mathrm N\mathfrak p.
\]
Under our hypothesis, \cite[Theorem~1.1]{GM} with auxiliary parameter
$T=z$ gives, for $z\ge5$,
\[
 \psi_K(z)\ll z+\sqrt z\log z
                    \bigl(\log|\Delta_K|+n_K\log z\bigr)
\]
with an absolute constant. Every completely split $p$ contributes
$n_K\log p$ from the first powers of the prime ideals above it.
Thus the count for one $q$ is bounded by
\[
 \frac{\psi_K(2x)}{n_Kw}
 \ll \frac{x}{q(q-1)w}
       +\sqrt x\left(\frac{\log|\Delta_K|}{n_K}+w\right)
 \ll \frac{x}{q(q-1)w}+\sqrt x\,H .
\]
Summing over $q$ and using $1/(j(j-1))=1/(j-1)-1/j$ gives a total
\[
 \ll\frac{x}{w\lfloor D\rfloor}+U\sqrt x\,H\ll x/w^2.
\]
This is the only use of ERH. In particular the smallest level required
tends to infinity with $t$.

\emph{A prime divisor $U<q\le V$.}
Here $p\equiv1\pmod q$ and $\log(x/q)\ge2w/5$. The preceding
Brun--Titchmarsh bound with this lower bound on the logarithm gives
a proportion $\ll\sum_{U<q\le V}1/(q-1)$. On an interval
$(u,2u]$ with $u\ge U$, this sum is at most $2\pi(2u)/u\ll1/w$.
At most $1+\log(V/U)/\log 2$ intervals suffice. As
$\log(V/U)=2\log(w^2H)\le6\log w+2\rho_b$, the proportion is
$O((\log w+\rho_b)/w)$.

\emph{A prime divisor $q>V$.}
The order of $b$ modulo $p$ is now at most $(p-1)/q<2x/V$.
Putting $J=\lfloor2x/V\rfloor$, each such $p$ divides the positive
integer $\prod_{j=1}^J(b^j-1)$. The number of distinct such primes
is at most
\[
 \frac1w\sum_{j=1}^J\log(b^j-1)
 \le\frac{J(J+1)\log b}{2w}
 \ll\frac{x\log b}{w^5H^2}\ll\frac{x}{w^2}.
\]

Multiplying the resulting proportion by $N(x)/x\ll1/w$ bounds
the reciprocal sum on $(x,2x]$ by $O((\log w+\rho_b)/w^2)$.
The function $g(w)=(\log w+\rho_b)/w^2$ decreases for $w\ge t$.
For $x=2^ie^t$ we may therefore sum by
\[
 \sum_{i\ge0}g(t+i\log2)
 \le g(t)+\frac1{\log2}\int_t^\infty g(w)\,dw
 =g(t)+\frac{\log t+1+\rho_b}{t\log2}.
\]
This proves \eqref{eq:digorder}.
\end{proof}

\subsection{The distribution of the full smooth part}
Before comparing two consecutive cutoffs we need an estimate that is
uniform in the ratio of their logarithms to $\log X$. We retain all
prime powers up to the cutoff by writing
\[
 \widehat V_y(m)=\prod_{\substack{p^a\parallel m\\a\ge1,\ p\le y}}p^a.
\]
In particular $\widehat V_y(m)^{(b)}=V_y(m)$ for every $b$. The following
sieve argument gives an error free of any factor growing with $y$.

\begin{lemma}\label[lemma]{lem:jointcut}
For $X\ge1$, $y\ge e^4$ and $u=\log X/\log y$ there is an absolute
$c>0$ such that
\begin{equation}\label{eq:sievecut}
 \sum_{v\ge1}|\Prob_X(\widehat V_y(n)=v)-\Prob(W_y=v)|\ll e^{-cu}.
\end{equation}
\end{lemma}
\begin{proof}
The left side is at most two, so we may assume $u\ge200$.
Write $P(v)$ and $Q(v)$ for the two probabilities in the order
displayed. To control the tails, let $V$ have either law and put
$\lambda=1/\log y$. For each $p\le y$,
\[
 p^{\lambda v_p(V)}
 =1+\sum_{a\ge1}(p^{a\lambda}-p^{(a-1)\lambda})\ind_{\{p^a\mid V\}} .
\]
Multiplying these identities produces nonnegative coefficients.
Both laws satisfy \eqref{eq:dom}, so the expectation of each joint
indicator is at most the reciprocal of the product of the prime powers.
Hence
\begin{align*}
 \E V^\lambda
 &\le\prod_{p\le y}
 \left(1+\sum_{a\ge1}\frac{p^{a\lambda}-p^{(a-1)\lambda}}{p^a}\right)
 =\prod_{p\le y}\left(1+\frac{p^\lambda-1}{p(1-p^{\lambda-1})}\right)\\
 &\le\exp\left(\frac{e\lambda}{1-2^{-3/4}}
                 \sum_{p\le y}\frac{\log p}{p}\right)\ll1 .
\end{align*}
Here $\lambda\le1/4$, $p^\lambda-1\le e\lambda\log p$, and we used
Mertens' estimates \cite[Section~2.2]{MVclassical}. It follows that
$\Prob(V>X^{1/4})\ll X^{-\lambda/4}=e^{-u/4}$.

Now fix a $y$-smooth $v\le X^{1/4}$. Given $v\mid n$, equality
$\widehat V_y(n)=v$ means that no $p\le y$ divides $n/v$, including primes
already dividing $v$. Partition the primes $p\le y$ into the nonempty
sets
\[
 I_j=\{p:y^{2^{-j-1}}<p\le y^{2^{-j}}\},\qquad j\ge0 .
\]
For each such $j$ set $s_j=2(\lfloor u/100\rfloor+j)$ and let
$\nu_j(m)$ count the primes in $I_j$ dividing $m$. Define
\[
 B_j(m)=\sum_{i=0}^{s_j}(-1)^i\binom{\nu_j(m)}{i}.
\]
For integral $a\ge1$, the alternating sum up to $s$ of $\binom ai$
is $(-1)^s\binom{a-1}s$, by Pascal's identity. Taking $s=s_j$
and $s_j+1$ thus gives
\[
 0\le B_j(m)-\ind_{\{\nu_j(m)=0\}}
       \le\binom{\nu_j(m)}{s_j+1}.
\]
The upper bounds are nonnegative, so their product majorizes the
joint indicator.

Expanding $\prod_j B_j(m)$ selects squarefree divisors $d\mid m$
using at most $s_j$ primes from each $I_j$. Each $d$ occurs once
with coefficient $\varepsilon_d=\pm1$, since its prime factors
determine every choice. Moreover
\[
 \log d\le\log y\sum_{j\ge0}s_j2^{-j}
 =(4\lfloor u/100\rfloor+4)\log y\le\tfrac14\log X.
\]
Let $\mathcal D$ be the set of possible $d$. With $N=\lfloor X\rfloor$
we obtain
\[
 P(v)\le\sum_{d\in\mathcal D}\varepsilon_d
               \frac{\lfloor N/(vd)\rfloor}{N}
 \le\frac1v\sum_{d\in\mathcal D}\frac{\varepsilon_d}{d}
                      +\frac{X^{1/4}}{N}.
\]
In the model $\Prob(v\mid W_y)=1/v$ and, given $v\mid W_y$,
the quotient $W_y/v$ has the original law. Indeed
$\Prob(Z_p\ge a+j\mid Z_p\ge a)=p^{-j}$ and the separate
conditioning events preserve independence. Thus the main term on
the right is $v^{-1}\prod_j\E B_j(W_y)$, while
\[
 Q(v)=v^{-1}\prod_j a_j,\qquad
 a_j=\prod_{p\in I_j}(1-1/p).
\]

To compare the products, note that $\sum_{p\in I_j}1/p\le C$ for
an absolute $C$. For lower endpoint at least two this follows from
Mertens' estimate on $(z,z^2]$, and otherwise the upper endpoint is
less than four. Thus $a_j\ge e^{-2C}$ by
$\log(1-1/p)\ge-2/p$. The expected binomial coefficient counts
subsets of distinct prime divisors. With $s=s_j+1$ this gives
\[
 0\le \E B_j(W_y)-a_j
 \le\sum_{\substack{S\subseteq I_j\\|S|=s}}\prod_{p\in S}\frac1p
 \le\frac{C^s}{s!}.
\]
The last bound follows by expanding the $s$th power of the reciprocal
sum and retaining the $s!$ orderings of each subset. Since the indices
$s_j+1$ are distinct and at least $2\lfloor u/100\rfloor+1$,
\[
 1\le\prod_j\frac{\E B_j(W_y)}{a_j}
 \le\exp\left(e^{2C}\sum_{s\ge2\lfloor u/100\rfloor+1}
                     \frac{C^s}{s!}\right)=1+O(e^{-cu}).
\]
Indeed $C^s/s!\le(eC/s)^s\le2^{-s}$ for $s\ge2eC$.
With $x_+=\max(x,0)$ this gives $(P(v)-Q(v))_+\ll e^{-cu}Q(v)+X^{-3/4}$.
The positive parts of these differences sum to
$O(e^{-cu}+X^{-1/2})$ including the tail, and $X^{-1/2}\le e^{-2u}$.
Doubling this bound gives \eqref{eq:sievecut}, since the two
probability masses are equal.
\end{proof}

\subsection{A common exceptional event}
We next isolate precisely which primes can affect the vector of
lengths. For $t\ge1$ write $y=e^{2t}$ and define $\mathcal E_t$ to
be the set of $y$-smooth integers $v$ having a prime divisor
$e^t<p\le y$ for which
\[
 p^2\mid v\qquad\text{or}\qquad
 \gcd(p-1,\varphi(v/p))>p^{1/32}.
\]

\begin{lemma}\label[lemma]{lem:jointblock}
Under any probability law on $y$-smooth integers satisfying
\eqref{eq:dom}, $\Prob(v\in\mathcal E_t)\ll e^{-ct}$ for an
absolute $c>0$. If $v\notin\mathcal E_t$ and
$\mathbf L(v)\ne\mathbf L(\widehat V_{e^t}(v))$, then some prime divisor of
$v$ belongs to $\bigcup_{b\in\mathcal B}\mathcal D_b(t)$.
\end{lemma}
\begin{proof}
Apply \cref{lem:gcd} with $a=1/32$, $C=2$ and an auxiliary base
equal to a prime greater than $y$. Then $V_y(v/p)=v/p$ and the
implied constant is independent of the auxiliary base, since only
\eqref{eq:dom} and smoothness enter that estimate.

Suppose $v\notin\mathcal E_t$ and none of the indicated primes
divides $v$. Adjoin the prime divisors of $v$ above $e^t$ in
increasing order, starting from $\widehat V_{e^t}(v)$. Each occurs once.
For a given $b$, a prime $p\mid b$ has no effect after deletion.
Otherwise let $m$ denote the preceding modulus after deletion of
the factors supported on $b$. Then $m\mid v/p$ and $p\nmid m$.
By Euler's theorem and the prime-power formula for $\varphi$,
\[
 u_m=\ord_m(b)\mid\varphi(m)\mid\varphi(v/p),\qquad
 \gcd(\ord_p(b),u_m)\mid\gcd(p-1,\varphi(v/p)).
\]
Use $u_1=1$ as before. The subgroup $H_p=\langle b^{u_m}\rangle$
in $\F_p^\times$ satisfies
\[
 |H_p|=\frac{\ord_p(b)}{\gcd(\ord_p(b),u_m)}
       >p^{7/8-1/32}=p^{27/32}>p^{3/4}.
\]
If $\sum_{i=1}^j b^{e_i}\equiv0\pmod m$ with $j\ge3$,
\cref{lem:fourier}\textup{(ii)} supplies $t_i\ge0$ with
$\sum_i b^{e_i}(b^{u_m})^{t_i}\equiv0\pmod p$. The new sum
is unchanged modulo $m$, hence vanishes modulo $mp$ and still has
exactly $j$ terms. This is the exponent shift of \cref{lem:lift}
before any carrying. Conversely every solution modulo $mp$ reduces
to one modulo $m$. The same subgroup bound therefore preserves all
the lengths in every coordinate at each step.
\end{proof}

\subsection{Comparing the increments}
The laws of the smooth parts can differ on many integers. Only a
discrepancy at an integer that changes the vector can contribute
to the difference of two increments. We first restrict this difference
to multiples of the individual exceptional primes.

\begin{proof}[Proof of \cref{th:joint}]
For \eqref{eq:joint} take $|f|\le1$ and allow $\mathcal B$ to vary.
For \eqref{eq:jointwt} use the stated polynomial majorant with
$\mathcal B$ fixed. All constants below are absolute in the first case
and may depend on $\mathcal B,r$ in the second. The constant $c>0$
may decrease from line to line. For $t$ large with
$t\ge100\max_b\rho_b$, put $y=e^{2t}$ and
\[
 I_t(v)=f(\mathbf L(v))-f(\mathbf L(\widehat V_{e^t}(v))),\qquad
 A(t)=\sum_{b\in\mathcal B}\frac{\log t+\rho_b}{t}.
\]
Write $P_{X,y}(v)=\Prob_X(\widehat V_y(n)=v)$, $Q_y(v)=\Prob(W_y=v)$,
and $\Delta_t(v)=P_{X,y}(v)-Q_y(v)$. Both laws satisfy
\eqref{eq:dom}. Since $\widehat V_{e^t}(\widehat V_y(n))=\widehat V_{e^t}(n)$ and
$\widehat V_{e^t}(W_y)=W_{e^t}$, the difference of the two expected
increments is $\sum_v I_t(v)\Delta_t(v)$.

\emph{Second moments and the exceptional event.}
For the bounded tests $|I_t|\le2$. For the weighted tests we have
\[
 |I_t(v)|\le 2(5+\max_{b\in\mathcal B} M_b(v))^r
\]
by \eqref{eq:mask} and divisibility. The proof of \cref{thm:tail}
under \eqref{eq:dom} thus gives in both cases
\[
 \sum_v |I_t(v)|^2(P_{X,y}(v)+Q_y(v))\ll1.
\]
In the weighted case take $e^t>\max(p_0,\max_b b)$, where $p_0$
is from \cref{lem:fourier}. Enlarge $\mathcal E_t$ by including
integers having a divisor $e^t<p\le y$ with $\ord_p(b)\le p^{9/20}$
for at least one base. By \cref{lem:small} this adds probability
$O_{\mathcal B}(e^{-t/10})$ in either law. Denote the resulting
event by $\mathcal E'_t$, taking $\mathcal E'_t=\mathcal E_t$ for
the bounded tests. By \cref{lem:jointblock} and Cauchy--Schwarz,
\begin{align*}
 &\sum_{v\in\mathcal E'_t}|I_t(v)|(P_{X,y}(v)+Q_y(v))\\
 &\qquad\ll (P_{X,y}(\mathcal E'_t)+Q_y(\mathcal E'_t))^{1/2}
 \ll e^{-ct}.
\end{align*}
Here we use the same notation for the masses of points and of sets.

\emph{Conditioning on a prime divisor.}
Let $\mathcal P_t$ consist of the primes up to $y$ in
$\bigcup_b\mathcal D_b(t)$, omitting in the weighted case all primes
just used to enlarge the event. Outside $\mathcal E'_t$, a nonzero
$I_t(v)$ requires $p\mid v$ for some $p\in\mathcal P_t$.
For $p\in\mathcal P_t$ and $p\le X$ put
$a_p=\lfloor X/p\rfloor/\lfloor X\rfloor$. We have the identities
\[
 P_{X,y}(pw)=a_p P_{X/p,y}(w),\qquad Q_y(pw)=p^{-1}Q_y(w).
\]
Indeed $\widehat V_y(pm)=p\widehat V_y(m)$, and division by $p$ sends the uniform
law on multiples of $p$ up to $X$ to the uniform law up to $X/p$.
The model identity follows from the geometric law. If $p>X$ the
integer mass is zero and the second identity still holds.

For every such $p$ we claim that
\begin{equation}\label{eq:jointsecond}
 \sum_{w\ge1}|I_t(pw)|^2(P_{X,y}(pw)+Q_y(pw))\ll1/p.
\end{equation}
For bounded tests this follows from $a_p\le1/p$. In the weighted
case all $b$ satisfy $\ord_p(b)>p^{9/20}>p^{2/5}$. Applying
\cref{lem:fourier}\textup{(i)} to $K_0$ copies of $\langle b\rangle$
gives $M_b(p)\le K_0$. For positive integers $d,m$, take positive
multiples of $d,m$ attaining their respective minima and write
them as sums of powers. Their product is a multiple of $dm$ and is
a sum of $M_b(d)M_b(m)$ powers. Carrying gives
\[
 M_b(dm)\le M_b(d)M_b(m),\qquad
 |I_t(pw)|^2\le4(5+K_0\max_b M_b(w))^{2r}.
\]
The last majorant has bounded expectation under $Q_y$ and, when
$p\le X$, under $P_{X/p,y}$ by \cref{thm:tail}.
Multiplication by the respective masses proves \eqref{eq:jointsecond}.
In particular Cauchy--Schwarz gives a first moment of order $O(1/p)$
on these multiples under either law separately.

\emph{Saving from the quotient law.}
If $2t\le L/2$, every $p\in\mathcal P_t$ satisfies $p\le\sqrt X$.
Then $|a_p-1/p|\le1/\lfloor X\rfloor$ and
$\log(X/p)/\log y\ge L/(4t)$. The two identities above and
\cref{lem:jointcut} imply
\begin{align*}
 \sum_{w\ge1}|\Delta_t(pw)|
 &\le |a_p-1/p|+\frac1p\sum_{w\ge1}|P_{X/p,y}(w)-Q_y(w)|\\
 &\ll X^{-1}+p^{-1}e^{-cL/t}\ll p^{-1}e^{-cL/t}.
\end{align*}
In the last step $p/X\le e^{-L/2}$. Using
$|\Delta_t|\le P_{X,y}+Q_y$ in the second moment, we obtain
\[
 \begin{aligned}
 &\sum_{w\ge1}|I_t(pw)\Delta_t(pw)|\\
 &\quad\le\left(\sum_w |I_t(pw)|^2|\Delta_t(pw)|\right)^{1/2}
    \left(\sum_w |\Delta_t(pw)|\right)^{1/2}
 \ll p^{-1}e^{-cL/t}.
 \end{aligned}
\]
By \eqref{eq:digorder}, $\sum_{p\in\mathcal P_t}1/p\ll A(t)$.
Summing over these primes and adding the exceptional event yields
\begin{equation}\label{eq:increments}
 \left|\sum_v I_t(v)\Delta_t(v)\right|
 \ll e^{-ct}+ e^{-cL/t} A(t)\qquad (2t\le L/2).
\end{equation}

\emph{The remaining cutoffs.}
For unrestricted $t$ above our starting threshold,
\eqref{eq:jointsecond} and the separate first moment bounds give
\[
 \sum_v |I_t(v)|(P_{X,y}(v)+Q_y(v))\ll e^{-ct}+A(t).
\]
For $T$ above the same threshold,
\[
 \sum_{j\ge0} A(2^jT)
 =\sum_b\frac{2(\log T+\rho_b)+2\log2}{T}\ll A(T),
 \qquad
 \sum_{j\ge0}e^{-c2^jT}\ll e^{-cT}.
\]
In the model the probability of a change in each block is itself
$\ll e^{-ct}+A(t)$ by \cref{lem:jointblock}, \eqref{eq:dom}
and \eqref{eq:digorder}. For each finite family the sum over
$t=2^jT$ converges. Almost surely only finitely many blocks have
a change, and nesting prevents changes between equal endpoint sets.
Thus the eventual value is $\mathbf L^\infty$. In the integer law
the full vector is reached once the cutoff exceeds $X$. Telescoping
the two absolute increment bounds and using monotone convergence
for the sums of their absolute values gives
\begin{align*}
 &\E_X|f(\mathbf L(n))-f(\mathbf L(\widehat V_{e^T}(n)))|\\
 &\qquad+\E|f(\mathbf L^\infty)-f(\mathbf L(W_{e^T}))|
 \ll e^{-cT}+A(T).
\end{align*}
This argument applies even to a discontinuous measurable test because
the vectors themselves eventually agree.

\emph{Summing the increments.}
Set $\rho_*=\max_b\rho_b$ and $t_0=\max(\sqrt L,100\rho_*)$.
For fixed bases all thresholds above hold for sufficiently large
$X$. If $t_0>L/8$ and $L$ is large, then $\rho_*/L>1/800$, so
\eqref{eq:joint} follows by increasing the absolute constant.
Otherwise take $t_i=2^i t_0$ and let $J$ be the first index with
$T=t_J>L/8$. Then $T\le L/4$, so \eqref{eq:increments} applies
for $0\le i<J$. At the initial cutoff $y_0=e^{t_0}$,
Cauchy--Schwarz and \eqref{eq:sievecut} give
\[
 \left|\sum_v f(\mathbf L(v))(P_{X,y_0}(v)-Q_{y_0}(v))\right|
 \ll\left(\sum_v|P_{X,y_0}(v)-Q_{y_0}(v)|\right)^{1/2}
 \ll e^{-cL/t_0},
\]
using the same second moment bound as for $I_t$.
If $t_0=\sqrt L$ this is $O(e^{-c\sqrt L})$, and otherwise it
is $O(\rho_*/L)$ by boundedness of $z e^{-cz}$ on $z>0$.

Finally put $D_X=L^{-1}\sum_b(\ell+\rho_b)$. We have $A(T)\le8D_X$
and $A(t_i)\le (L/t_i)D_X$. Since $4\le L/T<8$,
\[
 \sum_{i<J}(L/t_i)e^{-cL/t_i}
 \le 8\sum_{j\ge1}2^j e^{-4c2^j}\ll1 .
\]
The other errors sum to $O(e^{-ct_0})$, which is $O(D_X)$.
Combining the initial comparison, \eqref{eq:increments} and the
tail bound gives $O(D_X)$. Indicator tests and the trivial bound
one give \eqref{eq:joint}. For fixed bases $D_X\ll_{\mathcal B}\ell/L$,
proving \eqref{eq:jointwt}. By \eqref{eq:mask} the appended coordinates
are measurable functions of the vector and their maximum is at most
$\max(4,h_{\mathcal B})$. Composing a test with this map costs at
most a factor $5^r$ in the weighted bound.
\end{proof}

\subsection{The range of bases and the masses of individual vectors}
The term $\rho_b$ in the uniform bound reflects an obstruction from
bases congruent to one at many small primes. Such a base forces each
selected prime to divide every soluble length. In the independent
model their product can exceed the entire range of integers sampled.

\begin{corollary}[Exact range of bases]\label[corollary]{cor:rangebases}
Under ERH for \eqref{eq:digfields}, for any function $B(X)\ge2$,
\[
 \sup_{\substack{b\in\N\\2\le b\le B(X)}}
 d_{\rm TV}\bigl(\mathcal L_{b,3}(n),\mathcal L_{b,3}^\infty\bigr)
 \longrightarrow0
 \quad\Longleftrightarrow\quad
 \log(2+\log B(X))=o(\log X).
\]
Necessity is unconditional.
\end{corollary}
\begin{proof}
Sufficiency follows from \eqref{eq:joint} with $\mathcal B=\{b\}$,
since $\rho_b\le\log(2+\log B(X))$ and $\ell/L\to0$.
If the right side fails, there are $\epsilon>0$ and a sequence
$X\to\infty$ along which $2+\log B(X)\ge X^\epsilon$.
Take $a=\epsilon/4$, $z=X^a$ and
\[
 b=1+\prod_{p\le z}p .
\]
For large $X$ in the sequence, Chebyshev's estimate gives
$\log b\le\log2+\sum_{p\le z}\log p\ll z=X^a$.
Since $X^a=o(X^{2a})$ and $X^{2a}\le\log B(X)$,
$b$ is admissible. Whenever $p\le z$ and $Z_p\ge1$, we have
$p\mid W_z^{(b)}$ because $b\equiv1\pmod p$. For every $j$ in
$\mathcal L_{b,3}^\infty$ a representation at $W_z$ then gives
\[
 0\equiv b^{e_1}+\cdots+b^{e_j}\equiv j\pmod p .
\]

Choose an integer $d>2/a$, let $\sigma_i=1/2+i/(2d)$ for
$0\le i\le d$, and let $G_i$ be the event that $Z_p\ge1$ for
some prime in $(z^{\sigma_{i-1}},z^{\sigma_i}]$, $1\le i\le d$.
By the Mertens product formula \cite[Section~2.2]{MVclassical},
\[
 \Prob(G_i^c)
 =\frac{\prod_{p\le z^{\sigma_i}}(1-1/p)}
        {\prod_{p\le z^{\sigma_{i-1}}}(1-1/p)}
 \longrightarrow\frac{\sigma_{i-1}}{\sigma_i}.
\]
The intervals are disjoint, hence
$\Prob(\bigcap_i G_i)\to\prod_{i=1}^d(1-\sigma_{i-1}/\sigma_i)>0$.
On this intersection select one prime per interval. Their product
divides every limiting length and exceeds $z^{d/2}=X^{ad/2}>X$.

For $3\le n\le X$, the sum of $n$ copies of $b^0$ vanishes modulo
$n^{(b)}$. For $n=1,2$ four copies suffice. Thus for $X\ge4$ the
event of having no length in $[3,X]$ has probability zero on the
integers and probability bounded away from zero in the model along
the sequence. Taking this event in the definition of total variation
proves necessity.
\end{proof}

For a fixed family the same argument that controls changes after a
cutoff can be used conditionally. Prescribing all small valuations
fixes a given vector. The cost of this prescription yields a lower
bound for the mass that survives all subsequent prime adjunctions.

\begin{corollary}[Atoms]\label[corollary]{cor:digatoms}
For fixed $\mathcal B$ under ERH for \eqref{eq:digfields}, the limiting
law is supported on the countable set of vectors $\mathbf L(m)$,
$m\ge1$. For every $m\ge1$,
\[
 \dens\{n:\mathbf L(n)=\mathbf L(m)\}
 =\Prob(\mathbf L^\infty=\mathbf L(m))
 \gg_{\mathcal B}\frac1{m\log(2m)} .
\]
In particular, for each fixed base $b$ and every $k\ge3$,
$\dens\{n:M_b(n)=k\}\gg_b 1/(kb^k)$.
\end{corollary}
\begin{proof}
The stabilization proved in \cref{th:joint} gives
$\mathbf L^\infty=\mathbf L(W_Y)$ for some finite random cutoff $Y$,
which proves the support assertion. A singleton vector is measurable
as a countable intersection of membership and nonmembership events.
Thus \eqref{eq:joint} gives the density identity.

Fix $m$, take $T=C_{\mathcal B}\log(2m)$ with $C_{\mathcal B}\ge32$
to be chosen, and condition on $W_{e^T}=m$. Every prime factor of
$m$ is below the cutoff. The probability of this event is
\[
 \prod_{p\le e^T}(1-1/p)p^{-v_p(m)}
 =\frac1m\prod_{p\le e^T}(1-1/p)
 \asymp\frac1{mT}
\]
by Mertens' product formula. The remaining valuations are independent
with their original laws. For $t=2^iT$, $i\ge0$, put
$v=\prod_{e^T<p\le e^{2t}}p^{Z_p}$. This integer is coprime to
$m$ and satisfies \eqref{eq:dom} under the conditioning.
Outside the event in \cref{lem:jointblock}, every prime $p\mid v$
in $(e^t,e^{2t}]$ occurs once and satisfies
\begin{align*}
 \gcd(p-1,\varphi(mv/p))
 &=\gcd(p-1,\varphi(m)\varphi(v/p))\\
 &\le \varphi(m)\gcd(p-1,\varphi(v/p))
 \le m p^{1/32}\le p^{2/32},
\end{align*}
since $p>e^T\ge(2m)^{32}$. For $p\nmid b$ outside $\mathcal D_b(t)$
the subgroup in the proof of \cref{lem:jointblock} now has size
greater than $p^{7/8-2/32}=p^{13/16}>p^{3/4}$. Thus the same
exponent shifts preserve every length even with the fixed factor $m$.

Choose $C_{\mathcal B}$ so that $T$ satisfies the hypotheses of
\cref{lem:jointorders} for every $m\ge1$. The conditional probability
of a change in any later block is bounded by
\[
 \ll\sum_{i\ge0}\left(e^{-c2^iT}
       +\sum_{b\in\mathcal B}\frac{\log(2^iT)+\rho_b}{2^iT}\right)
 \ll_{\mathcal B}\frac{\log T}{T}.
\]
Increasing $C_{\mathcal B}$ makes this bound less than $1/2$ uniformly
in $m$. Multiplying the probability of the initial prescription by
$1/2$ proves the claimed lower bound.

Finally take $\mathcal B=\{b\}$ and $m=(b^k-1)/(b-1)$.
The repunit calculation in the proof of \cref{th:everybase} works
also for $3\le k<6$. Indeed, reduction of exponents modulo $k$
and carrying cyclically preserve divisibility by $m$ because
$b^k\equiv1\pmod m$. The resulting nonzero integer is at most
$b^k-1=(b-1)m$. It must therefore be $im$ for some $1\le i<b$,
with all $k$ digits equal to $i$. This takes at least $k$ terms,
and $m$ itself attains $k$. Thus $\min\mathcal L_{b,3}(m)=k$.
On the integers,
$M_b(n)=k$ is equivalent to $\min\mathcal L_{b,3}(n)=k$
outside the set admitting a length one or two. This set has density
zero by the proof of \cref{th:everybase}\textup{(i)}. The minimum
event has a density by \eqref{eq:joint} and contains the event
$\mathbf L(n)=\mathbf L(m)$. Since $m\le b^k$ and
$\log(2m)\le\log2+k\log b\ll_b k$, we obtain the desired bound.
\end{proof}

%% file: sections/s15.tex
\section{Conclusions}\label{sec:conclusions}

The three questions in \cite[Conjecture~4.1]{ILM} have different
answers. The odd dyadic means are bounded. They decrease from the
seventh to the eighth block and increase from the eighth to the
ninth. The existence of a common limit for the odd and ordinary
means is equivalent to the existence of the natural density of
$E_3$. Unconditionally, their lower limits agree and exceed $3.24078$.
The same argument identifies the two lower limits for each positive
moment, with a common value $L_r$ depending on $r$.

Two small weights play distinct roles. The possible failure of
convergence is confined to the separation of weights three and four.
Once \eqref{eq:quant} is assumed, the largest correction to the
limiting mean comes from weight two. In particular, approach from
below and fluctuations between successive blocks are compatible.
Neither the expansion nor the exceptional-scale estimate proves
eventual monotonicity.

For a general base $b$, the corresponding question is the solubility
of the three-term congruence in \cref{th:everybase}. If convergence
fails, \cref{th:width} gives a sequence along which the index divisors
in \eqref{eq:forcedwidth} carry a prescribed reciprocal mass. The
fixed-base criterion in \cref{cor:weakorder} rules this out under
a hypothesis on prime levels. The stronger hypothesis in
\cref{th:joint} controls simultaneous tests of infinitely many
lengths. Neither hypothesis is used in the reduction to length three.

\subsection{An open question at length three}
The bound in \cref{cor:scales} permits, for example, exceptional
indices $m=2^j$ for infinitely many $j$, since at most two of these
indices lie in any interval $[T,2T]$. To exclude such a sequence
by the comparison in \cref{thm:ternary}, one could instead estimate
the probability of a change in the independent model at each scale.

\begin{question}\label[question]{q:increment}
With $D$ and $J$ as in \cref{sec:ternary}, is there an $a>0$ such that
\[
 J(t)=D(t)-D(t-\log(1000t))\ll t^{-a}
 \qquad(t\longrightarrow\infty)?
\]
\end{question}

For any fixed $B$, a positive answer would give
\[
 e^{C_Bw(t)}\sqrt{J(t)}
 \ll t^{-a/2+C_B/\log\log t}\longrightarrow0 .
\]
One could then take $X\to\infty$ in \eqref{eq:terlow} and
\eqref{eq:terup}, followed by $B\to\infty$, to obtain
$\dens E_3=d_3$. The question asks for more than monotonicity
and boundedness of $D$. For example, set $t_j=\exp(j^2)$ and
$D_0(t)=\tfrac12\sum_{j\ge1,\ t_j\le t}j^{-2}$. This increasing
function has values in $[0,1]$, yet for every $a>0$,
\[
 t_j^a\bigl(D_0(t_j)-D_0(t_j-\log(1000t_j))\bigr)
 \ge\frac{\exp(aj^2)}{2j^2}\longrightarrow\infty .
\]
A bound for $J$ must use further information about how the
three-term congruences change when new prime factors are imposed.

%% file: sections/s16.tex
\section*{Code and reproducibility}
The accompanying software, \emph{Exact finite checks for ``How small
can the digit sum of a multiple be?''}, version 1.0.0, uses Python 3.9
or later and the standard library. Running \texttt{python3 verify.py}
in the extracted directory reproduces the finite calculations of
\cref{sec:finite} and the numerical bounds in \cref{sec:weakorder}.
For the $224$ odd inputs in the three blocks the program compares modular sumsets with
a shortest-path calculation. It evaluates the inclusion--exclusion
bound both by direct enumeration and by combining equal least common
multiples. Exact rational bounds certify the numerical comparisons.
The archive includes the reference tables and checksums.
It is available on Zenodo at DOI \href{https://doi.org/10.5281/zenodo.25146718}{10.5281/zenodo.25146718}. The
analytic estimates and the reductions to finite calculations are
proved in the text.

\section*{Use of artificial intelligence}
OpenAI ChatGPT and Codex assisted with the development and checking
of arguments, literature searches, preparation and testing of the
software, and drafting and revision of the manuscript.